\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,array}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{xcolor}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,fit,calc}
\hypersetup{pdftitle={Faster Algorithms for Multi-Choice Integer Programming},
 pdfsubject={An additive bit bound and a reduction to min-plus convolution},
 pdfkeywords={integer programming, multi-choice integer programming, exact algorithms, bit complexity}}
\setlist{itemsep=3pt,topsep=5pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Oh}{\widetilde O}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\lat}{\operatorname{lat}}
\newcommand{\norm}[1]{\lVert#1\rVert_\infty}

\newcommand{\Q}{\mathbb Q}
\newcommand{\relint}{\operatorname{relint}}
\title{Faster Algorithms for Multi-Choice Integer Programming}
\author{Lin Chen, Zhihua Huang, Yuchen Mao, Guochuan Zhang\thanks{\{chenlin198662,huangzhihua,maoyc,zgc\}@zju.edu.cn. Zhejiang University.}}
\date{\today}
\begin{document}
\maketitle
\begin{abstract}
We study multi-choice integer programming with prescribed group sums.
The input consists of $n$ groups of options, each option having an
integer column and an integer cost. We select $t_g$ options from
each group $g$, allowing repetitions, to minimize the total cost
subject to $d$ linking equations. The group sums $t_g$ and the target are given in binary. Let $N$ bound the absolute entries of the linking matrix,
$L$ be the binary input length and $b$ bound the bit length of the
costs. For fixed $d$ and $\varepsilon>0$ we give a deterministic
algorithm that returns optimal multiplicities or proves infeasibility
using
\[
 {\widetilde O}_{d,\varepsilon}\bigl(L+N^{3d+\varepsilon}b^2\bigr)
\]
bit operations, so the number of groups, the group sums and the target
enter only through $L$. The algorithm views group $g$ as $t_g$ copies
that each choose one option and first reduces to an equivalent
instance with $O_d(N^{2d})$ options and all sums equal to one. It then
combines an LP relaxation with an exact table giving the least
admissible cost and one attaining choice for each required vector
correction, and it recurses on windows of lattice points around
candidate targets. A reduction to witnessed
$(\min,+)$-convolution with exponent $1\le\rho\le2$ gives
${\widetilde O}_{d,\varepsilon}(L+N^{(1+\rho)d+\varepsilon}\operatorname{poly}(b))$,
and recent convolution algorithms then yield a deterministic
${\widetilde O}_d(L+N^{2.99986\,d}b^2)$ bound and a bounded-error randomized
${\widetilde O}_d(L+N^{2.9602\,d}\operatorname{poly}(b))$ bound.
If a factor polynomial in $L$ is allowed, storing interchangeable
copies in batches gives a deterministic
${\widetilde O}_{d,\varepsilon}(L+N^{2d+\varepsilon}L^2b^2)$ bound
without convolution.
\end{abstract}

\section*{AI Statement}
The proofs were initially developed during a discussion on n-fold integer programming between the authors and GPT-6.2 Astra, simplified and derandomized by GPT-6.3 Astra.  Claude Opus 5.5 and  GPT-6.3 Astra were used together to draft the paper. The authors take full responsibility for the entire content, technical claims, and integrity of the paper.

\newpage
\begingroup
\makeatletter
\renewcommand*\l@section[2]{%
  \ifnum \c@tocdepth >\z@
    \addpenalty\@secpenalty
    \addvspace{0.4em \@plus.2pt}%
    \setlength\@tempdima{1.5em}%
    \begingroup
      \parindent\z@ \rightskip\@pnumwidth
      \parfillskip-\@pnumwidth
      \leavevmode\bfseries
      \advance\leftskip\@tempdima
      \hskip-\leftskip
      #1\nobreak\hfil
      \nobreak\hb@xt@\@pnumwidth{\hss #2}\par
    \endgroup
  \fi}
\makeatother
\setlength{\parskip}{0pt}
\setcounter{tocdepth}{2}
\tableofcontents
\endgroup
\newpage

\section{Problem, result and scope}\label{sec:intro}
Scheduling on a fixed number of unrelated machines and multiple
knapsack with a fixed number of bins (Section~\ref{sec:applications})
both ask how often each of many job or item types uses each of a few
options, subject to a small number $d$ of linear equations that couple
the types. Rohwedder's Multi-Choice Integer
Program~\cite[Theorem~2]{rohw} captures this setting, with one group
of options per type. In the algorithms of~\cite{rohw,gupta,jkpt} for
prescribed group sums, the number of groups enters a factor raised to
a power that depends on $d$. We show that for fixed $d$ the number of groups and the
encoding lengths of their sums enter only through an additive
input-length term, up to logarithmic factors (Theorem~\ref{thm:direct}), and that fast
$(\min,+)$-convolution lowers the remaining exponent below $3d$
(Theorem~\ref{thm:main} and Corollary~\ref{cor:rates}).
With a factor polynomial in the input length, the exponent becomes
$2d+\varepsilon$ without convolution (Theorem~\ref{thm:typed}).

Formally, each group $g\in\{1,\ldots,n\}$
has a nonempty finite set of options $S_g$ and a prescribed sum
$t_g\in\Z_{\ge0}$. Option $s\in S_g$ has a column $v_g(s)\in\Z^d$
and a cost $c_g(s)\in\Z$, and the variable $x_{gs}$ counts how often
we select this option. Given a target $t\in\Z^d$, we solve
\begin{equation}\label{eq:problem}
\begin{aligned}
 \min\quad &\sum_{g=1}^n\sum_{s\in S_g} c_g(s)x_{gs}\\
 \text{subject to}\quad
 &\sum_{g=1}^n\sum_{s\in S_g} v_g(s)x_{gs}=t,\\
 &\sum_{s\in S_g}x_{gs}=t_g \qquad (1\le g\le n),\\
 &x_{gs}\in\Z_{\ge0} \qquad (1\le g\le n,\ s\in S_g).
\end{aligned}
\end{equation}
The $d$ linking equations, written $Ax=t$ where $A$ has columns
$v_g(s)$, couple the groups, while within each group we select $t_g$
options, allowing repetitions. When every $t_g=1$, we select exactly
one option per group. Negating the costs gives the maximization convention
of~\cite{rohw}.

The option sets are listed explicitly, and all numerical data,
including the prescribed sums and the target, are encoded in binary. With an
empty maximum taken as zero, put
\[
 N=\max_{g,s}\norm{v_g(s)},\qquad M=\sum_g|S_g|,\qquad V=N^d.
\]
Let $L\ge2$ be the total input length including the group boundaries,
and let $b\ge1$ satisfy $|c_g(s)|<2^b$ for every option. The group sums $t_g$
and the target $t$ may have arbitrary bit length. The output lists the
$M$ multiplicities in binary, so its length can be far smaller than
$\sum_g t_g$.

Running times count bit operations. Integer multiplication, exact
division and greatest-common-divisor computation have their usual
near-linear bit costs~\cite[Chapter~1]{brent}. The notation
$\Oh_{d,\varepsilon}$ suppresses powers of $\log(L+N+b)$ and a
multiplicative constant depending on $d$ and $\varepsilon$.

\emph{Trivial cases.} If $t_g=0$, all variables in group $g$ are set
to zero and the group is discarded. If no groups remain or $N=0$, the
algorithm rejects when $t\ne0$ and otherwise selects a cheapest option
$t_g$ times in each remaining group $g$. These steps take $\Oh_d(L)$
bit operations.

Henceforth assume $n\ge1$ and let $N$ be any upper bound on the
column norms with $N\ge N_0(d,\varepsilon)$. For smaller positive
values we may raise the bound to this constant without changing
the input, which changes the bounds in \eqref{eq:direct},
\eqref{eq:main} and \eqref{eq:typed} by at most a constant factor.

\begin{theorem}[Multi-choice integer programming with prescribed group sums]\label{thm:direct}
For fixed $d\ge1$ and $\varepsilon>0$, there is a deterministic
algorithm for~\eqref{eq:problem} with arbitrary binary-encoded group
sums $t_g$ using
\begin{equation}\label{eq:direct}
 \Oh_{d,\varepsilon}\bigl(L+N^{3d+\varepsilon}b^2\bigr)
\end{equation}
bit operations. The algorithm reports infeasibility or returns an
optimal integer vector $(x_{gs})$, including reconstruction and
verification in the original input.
\end{theorem}

\paragraph{Convolution assumption.}\label{par:conv-assumption}
For arrays $F,G$ of total length $m$ indexed from zero, the primitive
computes
\[
 (F\oplus G)[k]=\min_{i+j=k}(F[i]+G[j])
\]
and an attaining pair at each finite output. Entries are integers or
$+\infty$. Let $B\ge\lceil\log_2(m+2)\rceil$ bound
the bit length of every finite entry. Fix $1\le\rho\le2$ and $\kappa_{\mathrm{c}}\ge1$,
and assume a worst-case bit bound $\Oh(m^\rho B^{\kappa_{\mathrm{c}}})$,
either deterministically or with probability of any error in the whole
output at most $1/3$. To recover witnesses from an algorithm that
returns only values, replace the finite entries by $mF[i]+i$ and $mG[j]$,
respectively. Euclidean division by $m$ then recovers the value and the
first index, even for negative costs~\cite[Lemma~3.5]{zhouknap}, and
this encoding also makes the minimizing pair unique at each finite output.

The primitive is used only in Section~\ref{sec:convolution}, when the
exact cost tables are built (Lemma~\ref{lem:physical-c}), and $\rho$
and $\kappa_{\mathrm{c}}$ enter the analysis only through this step.

\begin{theorem}[Reduction to $(\min,+)$-convolution]\label{thm:main}
Under the convolution assumption, for every fixed $d\ge1$ and
$\varepsilon>0$, problem~\eqref{eq:problem} with binary-encoded
group sums can be solved in
\begin{equation}\label{eq:main}
 \Oh_{d,\varepsilon,\rho,\kappa_{\mathrm{c}}}\bigl(
 L+N^{(1+\rho)d+\varepsilon} b^{1+\kappa_{\mathrm{c}}}\bigr)
\end{equation}
bit operations, with the output guarantees of Theorem~\ref{thm:direct}.
It is deterministic for a deterministic primitive. In the randomized
case the worst-case time bound holds with error probability at most
$1/3$.
\end{theorem}

\begin{corollary}[Faster convolution]\label{cor:rates}
With the output guarantees of Theorem~\ref{thm:direct}, for every fixed
$d\ge1$ problem~\eqref{eq:problem} can be solved in
\begin{align*}
 &\Oh_d(L+N^{2.99986\,d} b^2)
        &&\text{bit operations deterministically, and in}\\
 &\Oh_d(L+N^{2.9602\,d}\operatorname{poly}(b))
        &&\text{bit operations with error probability at most $1/3$}.
\end{align*}
\end{corollary}
The deterministic bound uses a deterministic real $(\min,+)$-product
and the randomized bound uses an integer convolution algorithm.
Section~\ref{sec:rates} gives both instantiations and their bit
dependence.

\paragraph{A factor polynomial in the input length.}
Allowing a polynomial factor in $L$ gives an exponent of
$2d+\varepsilon$ in $N$ without convolution. Let
$s_{\max}=\max_g|S_g|$ be the largest group size, with $s_{\max}=0$
if there are no groups.

\begin{theorem}[Exponent $2d$ with a factor polynomial in $L$]\label{thm:typed}
For every fixed $d\ge1$ and $\varepsilon>0$,
problem~\eqref{eq:problem} can be solved deterministically, with the
output guarantees of Theorem~\ref{thm:direct}, in
\begin{equation}\label{eq:typed}
 \Oh_{d,\varepsilon}\bigl(L+N^{2d+\varepsilon}
   \min\{N^d,Ms_{\max}\}\,b^2\bigr)
\end{equation}
bit operations. Since $Ms_{\max}\le L^2$, this is
$\Oh_{d,\varepsilon}(L+N^{2d+\varepsilon}L^2b^2)$. The algorithm uses no
convolution primitive.
\end{theorem}
Section~\ref{sec:typed} runs the direct algorithm on batches of
identical copies. If every group has $O_d(1)$ options, as for the
job and item types of Section~\ref{sec:applications}, then
$Ms_{\max}=O_d(L)$.

\subsection{Overview of the algorithm}\label{sec:overview}
This subsection sketches the main ideas, and
Figure~\ref{fig:pipeline} follows one run of the algorithm.
Throughout, $h=\lceil N^\sigma\rceil$ for a small fixed rational
$\sigma>0$ and $\ell=\lceil\log_2 N\rceil$.
Section~\ref{sec:algorithm} gives the complete procedure with pointers
to the proofs, and Appendix~\ref{app:index} lists the main notation.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  box/.style={draw,rounded corners=2pt,align=center,font=\footnotesize,
              inner sep=3pt,text width=#1},
  out/.style={box=#1,fill=black!6},
  arr/.style={-{Stealth[length=1.8mm]},semithick},
  lab/.style={font=\scriptsize,fill=white,inner sep=1pt}]
\node[box=1.0cm] (in) at (0.6,0) {Input};
\node[box=2.6cm] (ker) at (3.0,0) {Kernel of $O_d(V^2)$ options (\S\ref{sec:kernel})};
\node[box=2.8cm] (sq) at (8.3,0) {Is cost $<\Theta$ attainable? (\S\ref{sec:algcorrect})};
\node[box=3.6cm] (entry) at (13.3,0) {Fix $S_0$ and the phase array (\S\ref{sec:g-prep}--\ref{sec:g-arrays})};
\node[box=4.4cm] (rc) at (6.2,-2.2) {Classify incoming\\records (\S\ref{s:passes})};
\node[box=4.4cm] (src) at (6.2,-3.5) {Group LARGE records by cell and counter (\S\ref{sec:c-overlap})};
\node[box=4.4cm] (mark) at (6.2,-4.9) {Reset references, build the marked table and classify again (\S\ref{s:passes})};
\node[box=4.4cm] (lc) at (6.2,-6.35) {Run local completion at a LARGE maximizer (\S\ref{sec:local})};
\node[box=4.4cm] (end) at (6.2,-8.05) {Update $E$. Keep active descriptors and add one for each proper restriction (\S\ref{s:passes}).};
\node[draw,dashed,rounded corners=3pt,inner sep=5pt,fit=(rc)(src)(mark)(lc)(end)] (pass) {};
\node[font=\scriptsize,anchor=north east] at (pass.south east) {one pass (\S\ref{s:passes})};
\node[out=2.1cm] (succ) at (2.0,-6.35) {Return improvement};
\node[box=4.0cm] (small) at (12.6,-3.03) {On the final product $P_*$ pack the positive terminal records (\S\ref{sec:g-transfer}). Each child array has size at most $W_P/4$ (\S\ref{sec:g-contraction}).};
\node[box=4.0cm] (graph) at (12.6,-6.35) {After a coordinate lift the child arrays have total size at most $\ell^{O(1)}W_P$ (\S\ref{sec:c-grapharrays})};
\draw[arr] (in) -- (ker);
\draw[arr] (ker) -- node[lab,align=center] {repeat for\\ $\Oh(\min\{b,p\})$\\ thresholds} (sq);
\draw[arr] (sq) -- (entry);
\draw[arr] (entry.south) -- ++(0,-0.6) -| (rc.north);
\draw[arr] (rc) -- (src);
\draw[arr] (src) -- (mark);
\draw[arr] (mark) -- (lc);
\draw[arr] (lc) -- (end);
\draw[arr] (lc.west) -- (succ.east);
\draw[arr] (end.west) -- (0.15,-8.05) |- node[lab,pos=0.25,rotate=90] {next pass, updated $E$} (rc.west);
\draw[arr] (end.east) -- (9.05,-8.05) -- (9.05,-4.90) -| node[lab,pos=.25,below] {after the last pass} (small.south);
\draw[white,line width=2.6pt] (8.96,-6.35) -- (9.14,-6.35);
\draw[arr] (lc.east) -- node[lab,above] {lift} (graph.west);
\draw[semithick] (graph.east) -- (15.0,-6.35) -- (15.0,-3.03);
\draw[arr] (small.east) -- (15.0,-3.03) -- node[lab,rotate=90] {recurse} (15.0,-0.55);
\end{tikzpicture}
\caption{One cost-threshold query. Each pass uses one product $P$
on the copies outside $E$. A descriptor is active if it has a LARGE
incoming record. At each source we maximize the reduced-cost budget
over LARGE records after the reset, skipping local completion if none
remain. All marks enter $E$ in the continuing phase at the end of the
pass. One terminal scan at the final $E_*$ covers SMALL exits from
either classification. Each lift keeps its own table-only set.
Only a bounded number of lifts occur along any path
(Proposition~\ref{f:rankledger}). A phase of rank zero skips the
passes and uses an exact cost table directly.}
\label{fig:pipeline}
\end{figure}

\paragraph{Copies and cost-threshold queries.}
Imagine replacing group $g$ by $t_g$ identical \emph{copies} of its
option set, each required to select one option. Since writing down
all these copies can take exponential time, Section~\ref{sec:kernel}
instead solves the LP relaxation on the original groups. It represents
copies making the same choice in batches, leaving at most $d$ copies
with fractional LP solutions. For each possible change in the vector
sum, we then keep the cheapest switches from sufficiently many distinct
copies. The resulting instance, called the \emph{kernel}, has
$p=O_d(V^2)$ options.

Given an integer $\Theta$, a \emph{cost-threshold query} asks for a
kernel assignment of cost strictly less than $\Theta$, or a proof
that none exists. Such an assignment is called an \emph{improvement}
or \emph{improving assignment}, and a successful query returns one.
By Lemma~\ref{lem:witnessopt}, $\Oh(\min\{b,p\})$ queries suffice to
find an optimum.

\paragraph{A running example.}
Let $d=1$ and take two copies with option sets $\{0,2\}$ and
$\{0,2,3\}$ and target $5$. All options have cost zero except
the first copy's option $2$, which costs one. Either copy can
supply $2$, but only the second can supply the remaining $3$.

\paragraph{Three roles of a copy.}
The algorithm combines an LP relaxation with an exact cost table.
In a representation of an assignment each copy has one
of three roles (Figure~\ref{fig:roles}).
\begin{itemize}
\item An \emph{ordinary copy} uses an option from its current option
set in the LP.
\item For an \emph{exceptional copy} $i\in G$, the LP uses a
reference option $b_i$, and the table accounts for the differences in
vector and cost between the selected option and $b_i$.
\item For a \emph{table-only copy} $i\in E$, the table accounts for
the entire choice and the current LP has no variable for this copy.
\end{itemize}
The ordinary choices and the references on $G$ form the
\emph{padded solution}.
The algorithm knows $E$, but one table entry can represent different
sets $G$. In the example, take zero references, $E=\varnothing$ and
no marks. At LP target $3$ the table must supply $2$, and choosing $2$
on either copy uses one exception. Every cheapest correction costs zero
and consumes the second copy, the only one able to supply the remaining
$3$. Using the first copy for the correction instead costs one but
leaves completion possible. Thus the LP value at $3$ and the minimum
correction cost are both zero, while the integer optimum costs one.

\paragraph{Phases, arrays and LARGE and SMALL records.}
A query proceeds recursively in \emph{phases}. A \emph{record} pairs
a working target $y$ with a budget for the padded cost, and it has
positive slack if its budget exceeds the LP value at $y$.
To choose where to recurse, we use geometric cost caps
\eqref{eq:s-allowance}. A positive record can guide the recursion
even if no integer assignment realizes it. We build exact cost tables
only at marked sources and in phases of rank zero, the two places
where the algorithm can return an improvement.

We group nearby positive records around a representative record,
the \emph{anchor}, and start a phase there.
The phase fixes a convex body $S_0$ of displacements around the
anchor's target, and the \emph{phase array} consists of the $W_P$
lattice points in a neighbourhood of this target measured using $S_0$
(Figure~\ref{fig:geometry}). These points index the targets that the phase
may test.

In positive rank $r$, the phase fixes $r$ lattice directions $v_j$,
and each pass uses the full product $P$ on the copies outside $E$.
For each target $y$ we compute $M_P(y)$, the largest of the $r$
pairwise means of the LP values at $y+v_j$ and $y-v_j$, and
a record $(y,A)$ is LARGE if $M_P(y)<A$ and SMALL otherwise
(Definition~\ref{def:large}). We apply this same test before and after
changing the references, and only LARGE records proceed at either step.

If the passes end without an improvement, one terminal scan on the
final product $P_*$ outside $E_*$ covers all SMALL exits. This works
because appending the deleted choices to both endpoints adds the same
cost to each, so the surviving padding still costs strictly less
than the endpoint bound on $P_*$ (Section~\ref{sec:g-transfer}).
The resulting child arrays
are each at most a quarter of the size of the parent's array
(Section~\ref{sec:g-contraction}). This size reduction alone does
not bound the total work, since there may be many children. However, the
children start at anchors of a packing whose private bodies are
disjoint, so their arrays have total size $O(W_P)$ by
\eqref{eq:g-alloc}. The sum of the $(1+\sigma)$-powers of their sizes
is at most $W_P^{1+\sigma}/4$ (Section~\ref{sec:g-contraction}).

\paragraph{Sources and passes.}
The table-only set $E$ stays fixed during a \emph{pass} and can
only grow between passes. Each \emph{descriptor} $a$ fixes a price
$\pi_a$, minimizing references $b_i^a$ outside $E$, a reduced-cost
allowance $B_a$ and a counter $j_a$ of sublattice restrictions.
We recompute its incoming records and call it \emph{active} if at
least one is LARGE. Grouping the LARGE records by grid cell and
counter then gives polylogarithmically many centres called \emph{sources}
(Proposition~\ref{c:sources}).

The completeness proof follows one improving assignment, called
the \emph{tracked assignment}. At every incoming scan, each ordinary
choice has reduced cost at most $3B_a/(2\tau)$ at $\pi_a$.
When a restriction takes effect, the proof makes any surviving
ordinary copies above this cutoff exceptional before the next scan
(Section~\ref{s:native}). The incoming scan uses the full product.

At a source the references switch to options used by an optimal
source LP solution. These have zero reduced cost at the source's dual
price, which all records at the source share
(Section~\ref{sec:c-records}). The switch changes the tracked
assignment's padding only on exceptional copies, and we \emph{mark}
copies whose switch might cause a large displacement or cost increase.
The tracked assignment always satisfies the table's bound on the
total number of exceptions (Proposition~\ref{prop:horizon}), and at a
source the table also allows at most $h/4$ marked exceptions.
If the tracked assignment passes this count test, its new padding
stays within the windows and below the root cap
(Sections~\ref{sec:c-protect} and~\ref{s:root}). The marked scan
requires the new target $y$ to agree with the reference total
modulo a lattice $\Gamma$ generated by cheap differences at the source
price \eqref{eq:c-congruence}. The cutoff on ordinary choices ensures
this congruence for the tracked assignment (Lemma~\ref{c:sourcecert}).
Its actual correction is admissible, so the padded cost is below
$\Theta-d_{\mathrm{act}}(y)$, where $d_{\mathrm{act}}(y)$ is the
least admissible correction cost. We impose this residual budget
along with the root and source caps.

As in the example, the minimizing witness may use a different
exception set, so it cannot tell us which other representations fail
the count test. The algorithm therefore keeps a branch with
the old references for every active descriptor, and all marked copies
enter $E$ in the continuing phase at the end of the pass. Each failure
moves more than $h/4$ exceptions of the tracked assignment into $E$,
and each such copy can be charged only once.

After the reset we again test whether $M_P(y)<A$. A passing
assignment whose new record is SMALL goes to terminal transfer,
even if another record at this source leads to a restriction or
a lift. If any LARGE records remain, we run local completion at
one with maximum reduced-cost budget $B_*$ (Section~\ref{sec:local}).
There we build a reserve of copies for rounding (Section~\ref{sec:f-reserves}),
keeping it disjoint from the copies used by the selected table witness.

An \emph{improvement} answers the query, while the other two outcomes
must cover all passing assignments with LARGE records after the reset.
A \emph{sublattice restriction} produces a proper sublattice
$\Gamma'=\Phi\Lambda$ of $\Gamma$ of the same rank and gives a new
descriptor with the source price, the new references, allowance
$B_*$ and counter increased by one.
A \emph{coordinate lift} adds one
integer coordinate and sends the records to child phases. The arrays
of these children have total size at most a polylogarithmic multiple
$\ell^{O(1)}$ of the parent's array, but only a bounded number
of coordinate lifts occur along any path in the
recursion (Proposition~\ref{f:rankledger}).

Each continuation of the tracked assignment either charges a failure
or increases the counter. A restriction that raises the counter to $j$
produces an image of index at least $2^j$
(Lemma~\ref{c:schedule}), so the index bound limits the number of
passes (Proposition~\ref{prop:horizon}).

\paragraph{Where the exponent comes from.}
For any fixed $\lambda>0$, the arrays of one cost-threshold query have total
size $\Oh(N^\lambda V)$ and total squared size $\Oh(N^\lambda V^2)$
(Proposition~\ref{prop:moments}). Recall that $V=N^d$ is, up to a
constant factor, the number of lattice points in a box of side $N$. In
the direct algorithm a single LP at an array point can read all
$O_d(V^2)$ kernel options, and over nearly $V$ points this gives the
$V^3=N^{3d}$ term. Building the exact cost tables also costs up to
$V^3$ on this scale (Proposition~\ref{prop:strict}).

To go below $3d$ we must reduce both costs. Even a linear-time
convolution algorithm would leave the cost of the per-target LPs.
Section~\ref{sec:convolution} shows that a phase with a search window
of $W$ lattice points meets $\Oh(W)$ cells of a perturbed LP
subdivision, up to fixed scale factors. Moving to an adjacent cell
changes the minimizing options of $O(1)$ copies, since the
working rank is bounded, and a local
traversal updates both the LP and the convolution inputs.
At fixed $E$, one traversal of the full product supplies endpoint
values for every descriptor and reset, and one more traversal at $E_*$
supplies the terminal budgets (Proposition~\ref{prop:localwindows}).
The geometric work is therefore quadratic in $V$ up to $N^\lambda$ and polylogarithmic
factors, and the cost tables contribute $V\cdot V^\rho$. Table~\ref{tab:bottlenecks} at the start of
Section~\ref{sec:convolution} lists the four sources of the $V^3$ term
and the replacement for each. If a factor polynomial in $L$ is
allowed, we can batch identical copies in the LPs and in the tables.
The number of distinct increments per group is then bounded by
$\Oh(hMs_{\max})$, giving Theorem~\ref{thm:typed}
(Section~\ref{sec:typed}).

\subsection{Organization of the proofs}
The direct algorithm uses the kernel of Section~\ref{sec:kernel},
the reserve construction of Section~\ref{sec:structure} and the phase
geometry of Section~\ref{sec:geometry}. Sections~\ref{sec:local}
and~\ref{sec:scheduler} give the local computation and show how
one assignment survives successive passes.

For Theorem~\ref{thm:direct}, Proposition~\ref{prop:correct} proves
correctness of a query. Proposition~\ref{prop:moments} bounds the
total array size, Proposition~\ref{prop:strict} bounds the work per
query and Lemma~\ref{lem:witnessopt} bounds the number of queries.
The proof concludes in Section~\ref{sec:optimize}.
Theorem~\ref{thm:main} uses the same argument with
Propositions~\ref{prop:correct-c} and~\ref{prop:strict-c} for the
faster implementation. Section~\ref{sec:conv-work} completes its proof
and Section~\ref{sec:rates} derives Corollary~\ref{cor:rates}.
Section~\ref{sec:typed} proves Theorem~\ref{thm:typed}, and
Section~\ref{sec:applications} applies the results to scheduling
and multiple knapsack.

The appendices give the implementation of the input reduction and
LP solver (Appendix~\ref{app:input}), the integer fibre test and
additive results (Appendix~\ref{app:additive}), the dynamic program
for the exact cost table (Appendix~\ref{sec:physical}) and the bit
precision of local LPs (Appendix~\ref{sec:localLP}).
Appendix~\ref{app:index} indexes the main terms and symbols.

\subsection{Related work}
We compare with work on block-structured programs, multiple-choice
knapsack and integer programs with independent bounded variables.
Where both a published paper and a full version are listed, we use the
section and result numbers of the linked full version.

\paragraph{Multi-choice and block-structured programs.}
The groups in \eqref{eq:problem} partition the variables into blocks
with prescribed sums, as in Rohwedder's Multi-Choice Integer
Program~\cite[Theorem~2]{rohw}. This is also a combinatorial
$n$-fold program with a possibly different
linking matrix for each block. Knop, Kouteck\'y and Mnich~\cite{kkm}
studied the repeated-block form. For general block structure,
Eisenbrand, Hunkenschr\"oder and Klein~\cite{ehk} developed
Steinitz-based bounds. Cslovjecsek et al.~\cite{blocklp} combined
proximity with parametric search, and for fixed structural parameters
their arithmetic operation count is near-linear in the number of
variables.

In Theorems~\ref{thm:direct} and~\ref{thm:main} the number of groups
and the encoding lengths of their prescribed sums enter only through
the additive input term $L$, up to logarithmic factors.
In the bounds of Rohwedder~\cite{rohw}, Gupta et al.~\cite{gupta}
and Jansen et al.~\cite{jkpt} for combinatorial $n$-fold programs
with prescribed block sums, the number of blocks enters a factor
raised to a power depending on the number $d$ of linking equations.
Jansen, Ohnesorge and Schumacher~\cite{jos-multiple-knapsack} also
allow an objective term depending on the aggregate vector under an
oracle assumption.

\paragraph{Multiple-choice knapsack.}
With $t_g=1$ for every group, one resource and a capacity inequality,
we obtain multiple-choice knapsack~\cite{sz}. Let $w\ge1$ bound
the range of weights in each group. Pawlewicz~\cite[Theorem~1]{paw}
gives an $O(M+w^4)$ algorithm for groups sorted by weight. For a single capacity,
Zhou~\cite[Corollary~4.22]{zhouconv} gives a randomized
$\Oh(M+w^3\sqrt{\min\{n,w\}})$ time bound. To apply his result,
shift each group's minimum weight to one and adjust the capacity by
the sum of the shifts, so that all weights lie in $[1,w+1]$.
Vaughn~\cite[Theorem~13]{vaughn} gives a randomized algorithm using
$\Oh(M+w^2\min\{n,w\})$ arithmetic and comparison operations.

For integer profits, Corollary~\ref{cor:rates} gives a deterministic
$\Oh(L+w^{2.99986}b^2)$ bit bound and a randomized
$\Oh(L+w^{2.9602}\operatorname{poly}(b))$ bit bound.
Here we subtract the group minima from the weights and their sum
from the capacity. A negative residual capacity means infeasibility,
and otherwise a single group with two options encodes the unused
capacity, as in Section~\ref{sec:applications}.

\paragraph{Independent bounded variables.}
Chen, Mao and Zhang~\cite{cmz,ip} use additive structure for
feasibility and optimization with a fixed number of equations.
For bounded integer programming their algorithm~\cite[Theorem~1.1]{ip}
uses one LP solve, $O_d(M)$ arithmetic operations on the input data,
and $O_{d,\varepsilon}(N^{2d+\varepsilon}\log^2(c_{\max}+2))$
additional word-RAM operations, where $M$ counts variables and
$c_{\max}$ bounds absolute costs. For bounded knapsack,
Zhou~\cite{zhouknap} combines witnessed min-plus convolution with the
geometry of solutions within a given budget. Chen, Mao and Zhang~\cite{fasterip} extend this
approach to bounded integer programming in fixed dimension.
For bounded integer programming with $m$ equations, Jansen and
Schumacher~\cite[Theorem~1]{js} give a bound of
$2^{O_\eta(m\log^2 m)}\Delta^{(1+\eta)m}\operatorname{poly}(I)$ for
every fixed $0<\eta\le1$, where $\Delta$ bounds the absolute matrix entries
and $I$ is the input length. With a linear objective this is the
special case of \eqref{eq:problem} with $d=m$ in which each variable,
after shifting its lower bound to zero, becomes a group with the
options $0$ and its column. Their $n$-fold
bound~\cite[Theorem~2]{js} applies to \eqref{eq:problem} with $d$
linking rows and one local row per group, with an exponent of $N$
quadratic in $d$.

Applying these bounded-variable results directly to the option
counts would add one equation per group. Instead, we first reduce the
problem to one choice per copy and keep each copy's options together
in the LP, the reserves used to repair a fractional solution and
the cost tables. We extend the local traversal
of~\cite[Section~2.2]{fasterip} to products of simplices. When the
minimizing option of a copy changes, the traversal also updates the
vector and cost differences for its exceptional choices.

\section{\texorpdfstring{An exact reduction to a kernel of $O_d(V^2)$ options}{An exact reduction to a kernel}}\label{sec:kernel}
For the analysis, replace each group $g$ by $t_g$ copies of its option
set, each required to select exactly one option. This section
constructs an equivalent instance with $O_d(V^2)$ options, the kernel,
without explicitly expanding the group sums: the algorithm stores copies in batches
and lists individual copies only when they enter the kernel.

\paragraph{From counts to copies.}
Within each group the algorithm keeps a cheapest option for each distinct column,
retaining its input index. This loses nothing, since all uses of a
discarded option can be transferred to its representative without
increasing the cost.
With $S_g$ now denoting the remaining option sets, solve the relaxation
\begin{equation}\label{eq:lp}
 \min\left\{\sum_{g,s}c_g(s)x_{gs}\ \middle|\
    \sum_{s\in S_g}x_{gs}=t_g\ (1\le g\le n),\quad
    \sum_{g,s}v_g(s)x_{gs}=t,\quad x\ge0\right\}.
\end{equation}
The algorithm rejects if it is infeasible. Otherwise Lemma~\ref{lem:initiallp} gives an optimal
basic feasible solution $x^*$ and a supporting dual price $\pi^*$ in $\Oh_d(L)$
bit operations. The price is a dual multiplier for the linking equations, and
every option with $x^*_{gs}>0$ minimizes the adjusted cost
$c_g(s)-v_g(s)\cdot\pi^*$ within its group.

Index the copies by $i$. In the expanded LP, the variables of each
copy form a row of nonnegative entries summing to one. We call the
copy \emph{integral} in a given solution if this row is a unit vector,
and \emph{fractional} otherwise. Adding the rows in each group
recovers its counts, preserving both the objective and the vector sum.
Every feasible integer count vector can be realized by integral copies,
and every feasible fractional count vector also lifts to the expanded
LP, for example by dividing the counts of group $g$ equally among its
$t_g$ copies. For $x^*$, however, we need a lift that remains a vertex and
leaves few copies fractional.

\begin{lemma}[A basic feasible solution with few fractional copies]\label{lem:lift}
An optimal basic feasible solution $x^*$ of \eqref{eq:lp} lifts to
an optimal basic feasible solution of the expanded LP with at most
$d$ fractional copies. In each group the integral copies form at most
$d+1$ batches, one per selected option. The same dual price supports
the lifted solution.
\end{lemma}
\begin{proof}
Let $k_g=|\supp x_g^*|$. The group equations and the $d$ linking
equations give $\sum_g k_g\le n+d$, and $k_g\ge1$ because all remaining
group sums are positive. Put
\[
 m_{gs}=\lfloor x^*_{gs}\rfloor,\qquad
 r_g=t_g-\sum_s m_{gs}=\sum_s(x^*_{gs}-m_{gs}).
\]
Each $r_g$ is an integer strictly less than $k_g$, and thus
\[
 \sum_g r_g\le\sum_g(k_g-1)\le d .
\]
For each $m_{gs}>0$ we assign one batch of $m_{gs}$ integral copies to $s$.
To fill the remaining rows, lay the residual masses $x^*_{gs}-m_{gs}$ end to end in input order,
covering the interval $[0,r_g)$, and let the $k$th remaining row take
from each option the length of its overlap with $[k-1,k)$. Equivalently,
fill the rows greedily, giving each cell the smaller of the remaining
row and column masses. All these rows are fractional since each column
mass is below one.

Any convex decomposition of the lift projects to one of the vertex
$x^*$, so all components have the same group counts. The integral
rows are fixed, leaving the same margins for the greedy filling.
Each greedy cell attains the maximum allowed by the remaining margins,
so induction fixes every cell in every component and the lift is a
vertex. Projection gives optimality, and the same price supports the
lift because every positive entry minimizes adjusted cost.
\end{proof}

\paragraph{Proximity in the expanded instance.}
For an integral copy, take its LP choice as its \emph{baseline}, and
for a fractional copy, take any option with positive mass in its row.
Write $v_i$ and $c_i$ for the column and cost functions inherited
by copy $i$ from its input group.

We adapt the Steinitz proximity argument of Eisenbrand and
Weismantel~\cite{ew} and the signed correction of Chen, Mao and
Zhang~\cite[Lemma~3.3]{ip}. For related proximity bounds in block
programs see~\cite[Section~4]{blocklp}. At a fractional copy, however,
the baseline column can differ from the mean LP column.

\begin{lemma}[Proximity to the LP optimum]\label{lem:proximity}
If \eqref{eq:problem} is feasible, some optimal assignment of the
expanded instance differs from the LP baselines at fewer than
\[
 K_0=(d+1)(4dN+1)^d
\]
integral copies. The fractional copies contribute at most $d$
additional changes.
\end{lemma}
\begin{proof}
Among integer optima choose one that changes the fewest integral
copies. For each such copy $i$ let $u_i$ be the change from its
baseline column. There is no nonempty zero-sum subcollection of these
displacements. Indeed, on such a subcollection the price terms would
cancel, so the total cost increase from the baselines would be
nonnegative since they minimize adjusted cost at $\pi^*$. Restoring
these baselines would then preserve the target and either lower the cost or reduce the
number of changed integral copies.

Append one marked vector for each fractional copy, equal to its
selected column minus its mean column in the LP solution. The resulting
list sums to zero and each vector has infinity norm at most $2N$.
The Steinitz lemma, with the constant $d$ valid for every norm
\cite{gs}, therefore orders the list with all partial sums in
$[-2dN,2dN]^d$. Translate this box to $[0,4dN]^d$, and for each prefix,
including the empty one, let $z$ be its translated sum and $j$ its
number of marked vectors. The map to $(\lfloor z\rfloor,j)$, with
coordinatewise floors, is injective. Indeed, distinct prefixes with the
same image would differ by a nonempty block of unmarked vectors, whose
sum is integral and lies in $(-1,1)^d$ and hence is zero, a
contradiction. With $m$ changed integral copies and $f\le d$
fractional copies, counting the prefixes gives
\[
 m+f+1\le(f+1)(4dN+1)^d\le K_0 .\qedhere
\]
\end{proof}

The next pruning rule combines the scalar candidate reduction of
Pawlewicz~\cite[Lemmas~7--8]{paw} with the grouping by signed
vector in~\cite[Lemma~3.4]{ip}. We count distinct copies that can
realize each displacement and retain fractional copies separately.

\begin{lemma}[Cheapest switches at distinct copies]\label{lem:kernel}
Problem~\eqref{eq:problem} reduces to an equivalent instance with one
choice per copy, $p=O_d(V^2)$ retained options and at most $p$ copies.
The columns retain their original values and the kernel target has
norm at most $pN$. The restriction of the solution
from Lemma~\ref{lem:lift} remains basic and optimal with the same
supporting dual price. An optimal assignment recovers optimal
counts for the original groups.
\end{lemma}
\begin{proof}
At each integral copy, a \emph{candidate switch} replaces its
baseline with another option. Its displacement is the difference
of their columns and its cost change is the difference of their
costs, in each case subtracting the baseline. For each nonzero
displacement $u\in[-2N,2N]^d$, we retain the $K_0$ cheapest switches
realizing $u$, or all of them if fewer exist. They belong to distinct
copies because we kept only one option per column within each group.
All options at fractional copies are kept, and at integral copies with
a retained switch the baseline is kept as well. All other copies are
fixed at their baselines. Let $F$ index the fixed copies with
options $f_i$, and let $I$ index the surviving copies. The kernel
keeps the original columns on $I$ and has target
\begin{equation}\label{eq:kernel-target}
 t_{\mathrm{orig}}=t-\sum_{i\in F}v_i(f_i).
\end{equation}

Consider an optimum from Lemma~\ref{lem:proximity}. If it uses a
discarded switch with displacement $u$, at least one of the $K_0$
copies with a retained switch realizing $u$ is unchanged. Using that
switch instead and restoring the first copy to its baseline preserves
the target and cannot increase the cost, while the number of changed
integral copies stays the same and the number of discarded switches used drops
by one. Repeating this exchange gives an optimum using only retained
options.
Conversely, restoring the fixed copies and summing the choices in
each group lifts any kernel assignment to feasible counts, and the only
cost offset is the sum of the fixed copies' costs.

There are $(4N+1)^d=O_d(V)$ displacement types, each with at most
$K_0=O_d(V)$ switches, and the fractional copies have at most
$d(2N+1)^d=O_d(V)$ options in total. Adding the surviving baselines
changes the bound by at most a constant factor.

The lifted solution uses only retained options on the surviving
copies. Thus $t_{\mathrm{orig}}$ is the sum of at most $p$ mean LP
columns of norm at most $N$, giving the target bound. Every feasible
kernel LP solution extends by the fixed choices, so optimality and
extremality pass to the kernel. Indeed, any nontrivial convex
decomposition would also extend. The same price still supports
each retained choice of positive mass.
\end{proof}

\paragraph{Implementing the selection without expansion.}
In group $g$, identify the $m_{gs}>0$ copies with baseline $s$ by
$(g,s,j)$ for $1\le j\le m_{gs}$. For each alternative $a\ne s$
the algorithm generates one run of identical switches described by
\[
 \bigl(v_g(a)-v_g(s),\ c_g(a)-c_g(s),\ \min\{m_{gs},K_0\}\bigr).
\]
The last entry is the run length, truncated because at most $K_0$
switches from a run can survive. Since $k_g\le d+1$, there are at
most $(d+1)M$ runs. For each displacement, the runs are sorted by cost
change, with a fixed order on tied batches, and the first $K_0$
switches are taken, or all if fewer exist. Whenever $j$ switches are needed from
a run, the first $j$ copies of its batch are used.

Different displacements share the same copy identifiers. For example,
if two alternatives of a batch retain three and five switches,
the first three copies receive both alternatives and two more
copies are needed. Collecting all switches with the same identifier
implements the distinct-copy selection of Lemma~\ref{lem:kernel}.
The number of surviving integral copies of the batch is the maximum
prefix length taken from it, or zero if no switch survives. Subtracting
this maximum from $m_{gs}$ gives the fixed count at $s$. Finally, the
at most $d$ fractional copies receive separate identifiers and keep all their
options.

\paragraph{Kernel data.}
The algorithm evaluates the sum in \eqref{eq:kernel-target} by multiplying
each fixed count by its column. Since $\norm{t_{\mathrm{orig}}}\le pN$,
the kernel target has $O_d(\log N)$ bits per coordinate.
The greedy filling uses the common denominator of $x^*$, so every
retained mass lies in $[0,1]$ and takes $O_d(\log N)$ bits.
The supporting dual price takes $O_d(b+\log N)$ bits by
Lemma~\ref{lem:initiallp}. The kernel keeps the original costs, so its
objective sums have $O(b+\log(p+2))$ bits, while the possibly much
longer fixed cost is computed once and added back after optimizing the kernel.

Lemma~\ref{lem:offers} implements the selection and reconstruction
in $\Oh_d(L+pb)$ bit operations. From now through
Section~\ref{sec:convolution}, a \emph{kernel option} of copy $i$
means an option of $i$ in the kernel, before any further local
restriction.
Copies and options are renumbered consecutively, with a separate map to
input groups and options kept for reconstruction. Solving the kernel
requires no access to discarded switches or fixed copies.

\section{Additive structure and the rank bound}\label{sec:structure}
Section~\ref{sec:f-roles} explains how the three copy roles split
an assignment between the LP and the exact cost table. We then
construct auxiliary coordinates
for within-copy differences (Lemma~\ref{f:chart}) and a small
\emph{reserve} of copies whose attainable sums fill a translate of a
full-lattice box (Theorem~\ref{f:reserve}). Finally,
Proposition~\ref{f:rankledger} bounds the working rank and the number
of coordinate lifts.

We build on the subset-sum construction of Chen, Mao and
Zhang~\cite[Sections~3, 6 and~8]{cmz}. Since a sum may use only
one option per copy, we reserve whole copies, and a failed attempt
deletes those copies. The working coordinates and references stay
fixed through deletions, while the auxiliary labels, their lattice
and the box are rebuilt for each new attempt.

Let $r$ denote the current working rank. For fixed rational
$0<\sigma\le1$, put
\[
 h=\lceil N^\sigma\rceil,\qquad \ell=\lceil\log_2 N\rceil,\qquad
 R=1+\lceil d(1+1/\sigma)\rceil .
\]
Proposition~\ref{f:rankledger} proves $r<R$. Constants written $F(d)$
depend only on $d$, while $F(d,\sigma)$ and $O_{d,\sigma}(1)$ may also
depend on $\sigma$ through the rank bound, the additive exponent
in \eqref{eq:f-alpha} and the fixed margins of
Section~\ref{sec:parameters}. For $\sigma=u/v$ with positive integers
$u,v$, the algorithm computes $h$ as the least integer with $h^v\ge N^u$.
All option sets are finite and explicitly listed, and all arithmetic
is exact and rational. Each construction states its implementation cost,
and Section~\ref{sec:ledger} sums these costs separately from the
correctness proofs.

\subsection{The three roles of a copy and the matching identity}\label{sec:f-roles}
This subsection fixes how an assignment is shared between the current
LP and the exact cost table. We split the assignment into a padded
solution, seen by the LP, and a correction, supplied by the table.
The matching identity \eqref{eq:f-matching} links their contributions
to the target $t_{\mathrm{orig}}$ in the original coordinates
(see \eqref{eq:kernel-target} and Section~\ref{sec:strictcorrect}).
It holds throughout the recursion, including steps in which the
algorithm computes only geometric bounds.

Each kernel copy $i$ has an option set $S_i\subseteq[-N,N]^d\cap\Z^d$.
An option $a$ has cost $c_i(a)\in\Z$ and original vector
$v_i^{\mathrm{orig}}(a)$, abbreviated to $a$ in vector expressions.
A representation assigns one option $a_i$ and one role to each copy.
The algorithm fixes a set $E$ of \emph{table-only copies}. Each
$i\in E$ contributes its full choice to the correction and
has no factor in the current LP.

Copy indices range over $I$, so $i\notin E$ means $i\in I\setminus E$.
Every $i\notin E$ has an option set $P_i\subseteq S_i$ and a
reference option $b_i\in P_i$, and we write $P=(P_i)_{i\notin E}$ for
the \emph{full phase product} on these remaining copies. The incoming
and marked scans in a pass share this LP product (Section~\ref{s:roles}).
An \emph{ordinary copy} uses its selected option $a_i\in P_i$ in
the LP. An \emph{exceptional copy} uses $b_i$ in the LP, and its correction
accounts for the change from $b_i$ to $a_i$. Every kernel option $a_i\in S_i$
is eligible as an exceptional choice, subject to the count bounds
and record tests, so an option in $P_i$ can have either
role. Write $G$ for the set of exceptional copies in this representation.
A copy in $G$ is consumed even when $a_i=b_i$, and it cannot serve as
an ordinary or reserve copy.

\paragraph{Three coordinate systems.}
Sections~\ref{sec:structure}--\ref{sec:scheduler} use three
coordinate systems. The LP uses integer working vectors $v_i(a)$ for
$a\in P_i$, while the exact cost table uses original vectors, so an
exceptional option outside $P_i$ needs no working vector.
The additive arguments in Lemma~\ref{f:chart} add temporary
auxiliary coordinates $u_i(a)$ for differences from the reference.
On each current option the maps act as follows.
\[
 \underbrace{u_i(a)}_{\text{auxiliary coordinates}}
 \ \xrightarrow{\ \Phi\ }\
 \underbrace{v_i(a)-v_i(b_i)}_{\text{working coordinates}}
 \ \xrightarrow{\ D_{\mathrm{orig}}\ }\
 \underbrace{v_i^{\mathrm{orig}}(a)-v_i^{\mathrm{orig}}(b_i)}_{\text{original coordinates}}.
\]
The integer homomorphism $\Phi$ of Lemma~\ref{f:chart} serves
the reserves, rounding and the fibre test. The rational linear map
$D_{\mathrm{orig}}$ decodes working differences into original coordinates,
so that
$D_{\mathrm{orig}}(v_i(a)-v_i(a'))=v_i^{\mathrm{orig}}(a)-v_i^{\mathrm{orig}}(a')$
for all $a,a'\in P_i$. The LP value function, records, phase array
and short sums are all expressed in working coordinates.

\paragraph{Matching the target.}
A bare $a_i$ or $b_i$ denotes the original vector, while inside
$v_i(\cdot)$ it names the option. The \emph{padded solution} uses $b_i$ on $G$
and $a_i$ on the ordinary copies, and omits $E$. Write $y$ for its
working total. For the reference totals
$y_b=\sum_{i\notin E}v_i(b_i)$ and $a_b=\sum_{i\notin E}b_i$ we have
\[
 y-y_b=\sum_{i\notin E\cup G}\bigl(v_i(a_i)-v_i(b_i)\bigr).
\]
In the padded solution only ordinary copies depart from their
references, and decoding these departures gives the original total of the
padding as $a_b+D_{\mathrm{orig}}(y-y_b)$. Hence the kernel equation
$\sum_i a_i=t_{\mathrm{orig}}$ holds exactly when the correction
equals the remaining vector, the \emph{key} or \emph{table index} $k(y)$,
\begin{align}
 k(y)&=t_{\mathrm{orig}}-a_b-D_{\mathrm{orig}}(y-y_b),\label{eq:f-key}\\
 \sum_{i\in E}a_i+\sum_{i\in G}(a_i-b_i)&=k(y).\label{eq:f-matching}
\end{align}
The corresponding cost identity is
\[
 \underbrace{\sum_i c_i(a_i)}_{\text{actual cost}}
 =\underbrace{\sum_{i\notin E\cup G}c_i(a_i)+\sum_{i\in G}c_i(b_i)}_{\text{padded cost}}
  +\underbrace{\sum_{i\in E}c_i(a_i)+\sum_{i\in G}(c_i(a_i)-c_i(b_i))}_{\text{table contribution}} .
\]

\begin{figure}[t]
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
Role of copy $i$ & Selected option & Current LP & Vector and cost in the table\\
\midrule
Table-only, $i\in E$ & $a_i\in S_i$ & no factor & $a_i$,\quad $c_i(a_i)$\\
Exceptional, $i\in G$ & $a_i\in S_i$ & $b_i$ & $a_i-b_i$,\quad $c_i(a_i)-c_i(b_i)$\\
Ordinary, $i\notin E\cup G$ & $a_i\in P_i$ & $a_i$ & none\\
\bottomrule
\end{tabular}
\caption{Each copy has exactly one role. Ordinary choices contribute
through the padded total $y$ in \eqref{eq:f-key}. An exceptional
choice consumes its copy even when $a_i=b_i$. Equal vector sums can
involve different copies, as in the example of Section~\ref{sec:overview}.}
\label{fig:roles}
\end{figure}

\paragraph{Scans and exact cost tables.}
A \emph{scan} uses the phase array to compute records for a fixed
table-only set $E$, product and budget rule
(Sections~\ref{s:roles} and~\ref{s:passes}). Incoming scans, lifts
and terminal transfer use geometric caps alone, whereas the marked scan at
a source builds an exact cost table, as does the direct test at rank zero.

For either table the choices contributing to \eqref{eq:f-matching}
must satisfy
\[
 |G|\le K,\qquad |G\cap\mathcal H|\le\lfloor h/4\rfloor .
\]
Here $K$ bounds the total number of exceptions
(Section~\ref{sec:parameters}) and $\mathcal H$ is the set of
copies marked at the source
(Definition~\ref{def:hit}). At rank zero take $\mathcal H=\varnothing$.
A marked exceptional copy counts toward both bounds even if $a_i=b_i$,
while each copy in $E$ contributes its full cost but adds zero to both counts.
By processing the marked copies first, the table can enforce both
bounds with one running count (Appendix~\ref{sec:physical}).

An \emph{admissible choice} selects one kernel option on each copy
in $E$ and, for each remaining copy, either skips the copy or selects
one kernel option there as exceptional. The choices must sum to the
given index and satisfy both count bounds. At every reachable
index the table stores the least contribution and one attaining choice.
We write $d_{\mathrm{act}}(y)$ for this minimum at $k(y)$, with value
$+\infty$ if the key is outside the table or no admissible choice exists.

\paragraph{The residual cost budget.}
If an assignment's tuple is admissible at $k(y)$, its table
contribution is at least $d_{\mathrm{act}}(y)$. An assignment of
cost below $\Theta$ with such a tuple therefore has padded cost
below $\Theta-d_{\mathrm{act}}(y)$. Even when the padded cost is
negative, the LP value $f_P(y)$ of \eqref{eq:g-value} bounds it from
below, so the actual cost is at least $d_{\mathrm{act}}(y)+f_P(y)$.

The completeness proof follows one improving assignment as its
roles change (Figure~\ref{fig:roles}). A record $(y,A)$
\emph{represents} this assignment if its current padding belongs to
$P$, has total $y$ and costs strictly less than $A$. At a marked scan
we also require an admissible correction and the target congruence
\eqref{eq:c-congruence}.
This correction may cost more than the table minimum and may use an
exception set different from the witness's $G_*$.

The cheapest correction is not always usable. In the example of
Section~\ref{sec:overview} every cheapest correction at $y=3$ consumes
the second copy, which the optimum needs for the ordinary choice $3$.
To complete a witness we instead fix its own choices on $E$ and $G_*$.
If this fails, the structural alternatives in Section~\ref{sec:local}
still cover every passing representation with a LARGE reset record
(compare~\cite[Appendix~C]{ip} for the binary case).

\subsection{Tools from integer geometry and additive combinatorics}\label{sec:f-tools}
This subsection fixes sumset notation, recalls two additive results
and introduces the determinant measure that the rank argument tracks.
For a finite set $Z$, the $k$-fold sumset $kZ$ allows repetitions,
whereas the set of attainable sums $\sum_{i\in J}u_i(P_i)$ is
a Minkowski sum with one choice per copy in $J$.

We use two results from Appendix~\ref{app:additive}.
The second part of Theorem~\ref{f:additive} fills a box by adding
dense generating sets, and Corollary~\ref{f:vectorlabels} bounds the growth
of short sumsets and constructs integer coordinates for them.
To apply the corollary we need a bound on lattice determinants.

For a finite set $U$ of integer vectors of rank $r$ containing zero, let
$\Gamma=\lat U$ and put
\begin{equation}\label{eq:f-index}
 \Psi(U)=\max_{u_1,\ldots,u_r\in U\ \mathrm{independent}}
 \bigl[\Gamma:\textstyle\sum_{j=1}^r\Z u_j\bigr],
 \qquad \Psi(\{0\})=1 .
\end{equation}
This is the largest absolute determinant of $r$ columns of $U$ in
a basis of $\Gamma$, and it is invariant under injective linear changes
of coordinates. We use the maximum only in the analysis.

\begin{lemma}[Restriction of the difference set]\label{f:mass}
For $0\in U'\subseteq U$, we have $1\le\Psi(U')\le\Psi(U)$,
even if the rank drops.
\end{lemma}
\begin{proof}
Extend a tuple attaining $\Psi(U')$ to a basis of the parent span
by columns of $U$, and let $L'$ and $L$ be the lattices generated by the
original and extended tuples, respectively. Since the added columns are
independent modulo the span of $U'$, we have $L\cap\lat U'=L'$.
Thus $(\lat U')/L'$ embeds in $\Gamma/L$, proving the bound.
\end{proof}

\subsection{Auxiliary coordinates and full-lattice boxes}\label{sec:f-chart}
We give each within-copy difference an integer label so that two short
sums are equal exactly when their label sums agree. A single sweep
lists all departures from one reference per copy, and these departures
suffice to label all pair differences and to construct a box in the
full label lattice.

In Sections~\ref{sec:f-chart}--\ref{sec:f-bad} we write $I$ for the
copies passed to the structural construction, and we call $I$ and any
subset $J\subseteq I$ remaining after deletions a \emph{pool}.
Fix actual references $b_i\in P_i$ for the duration of one structural
construction, including all its copy deletions. With
$d_i(a)=v_i(a)-v_i(b_i)$ we form the signed generators
\begin{equation}\label{eq:anchored-generators}
 A_i=\{\pm d_i(a):a\in P_i\},\qquad
 A_J=\{0\}\cup\bigcup_{i\in J}A_i,\qquad m_J=|hA_J|
 \quad(J\subseteq I).
\end{equation}
For comparison let $U_J$ consist of zero and all differences
$v_i(a)-v_i(a')$ within option sets of $J$. For every $J$,
\[
 A_J\subseteq U_J\subseteq A_J+A_J,\qquad
 \lat A_J=\lat U_J ,
\]
because $b_i$ is an available option and every difference is
$d_i(a)-d_i(a')$. Within this fixed construction, the auxiliary
coordinates, growth tests and deletions use $A_J$ and $m_J$. The
permanent geometric invariants and the rank argument of
Section~\ref{sec:f-rank} instead use $U_J$, which does not depend on
the references.

An option set is \emph{active} if it is not a singleton. Put
\[
 p_{\mathrm{act}}=1+\sum_{i\in I:\,|P_i|\ge2}|P_i|.
\]
The structural procedure receives the nonsingleton option sets
with their copy identifiers. A singleton contributes zero in
centred coordinates and its unique ordinary choice stays implicit,
while its kernel options remain available for exceptional and table-only
choices. We list the copies and options providing the nonzero signed
generators $\pm d_i(a)$ in $O(p_{\mathrm{act}})$ short operations.

The old coordinates are the working coordinates in force when the
structural construction starts. A later coordinate lift
(Section~\ref{sec:c-fibre}) keeps them and adds one integer row, and the
decoder $\Phi$ of Lemma~\ref{f:chart} maps auxiliary labels
back into the old coordinates.

In Sections~\ref{sec:f-chart}--\ref{sec:f-bad} assume that the
incoming full product has difference set $U$ satisfying
\begin{equation}\label{eq:f-incoming}
 \rank U<R,\qquad \Psi(U)\le d!(2N)^d,\qquad |hU|\le(4hN+1)^d.
\end{equation}
Section~\ref{sec:f-rank} proves these bounds inductively. Since
$A_J\subseteq U$ for every pool $J$, Lemma~\ref{f:mass} gives the
same determinant bound for $A_J$, so Corollary~\ref{f:vectorlabels}
applies to every pool, and $\log(m_J+2)=O_{d,\sigma}(\log h)$.

\begin{lemma}[Common auxiliary coordinates and their decoder]\label{f:chart}
Let $\Gamma_{\mathrm{old}}$ be the lattice generated by the old departures
$d_i(a)=v_i(a)-v_i(b_i)$ of the current pool, $i\in I$, $a\in P_i$.
One can construct labels $u(w)\in\Z^e$ for $w\in U_I$, a box
$\mathcal C=\prod_{j=1}^e[-n_j,n_j]$ with integer half-widths $n_j\ge1$
and an integer homomorphism $\Phi:\Z^e\to\Gamma_{\mathrm{old}}$ such that
\[
 \lat u(A_I)=\Z^e,\qquad u(U_I)\subseteq\mathcal C,\qquad
 |h\mathcal C\cap\Z^e|\le F(d,\sigma)m_I,\qquad
 \Phi u(w)=w\ \ (w\in U_I),
\]
and $\Phi\Z^e=\Gamma_{\mathrm{old}}$. Two sums of at most $h$ elements of
$U_I$ are equal exactly when their label sums are equal. The real rank
of $\Phi$ is that of the old differences, and every
$z\in\mathcal C\cap\Z^e$ satisfies
$\|\Phi z\|_1\le2F(e)\max_{w\in A_I}\|w\|_1$, with $F(e)$ from
Lemma~\ref{f:boxing}. We store only $u_i(a)=u(d_i(a))$ for the
nonsingleton copies. These labels determine all the others by
\[
 u(0)=0,\qquad u\bigl(v_i(a)-v_i(a')\bigr)=u_i(a)-u_i(a').
\]
\end{lemma}
\begin{proof}
\emph{Labels.} Applying Corollary~\ref{f:vectorlabels} to $A_I$ gives
labels that generate $\Z^e$ with $e\le F(d,\sigma)$, satisfy
$|h\mathcal C\cap\Z^e|\le F(d,\sigma)m_I$ and preserve equalities of
sums of up to $2h$ generators on each side.
In particular $u(-w)=-u(w)$, and a within-copy difference
$d_i(a)-d_i(a')$ therefore has a well-defined label
$u_i(a)-u_i(a')\in2\conv u(A_I)\subseteq\mathcal C$, independent
of the endpoints and consistent with the labels on $A_I$.

\emph{Decoder and short sums.} Each old coordinate $w\mapsto w_k$
preserves these same equalities, so the corollary expresses it as
a rational linear form in $u(w)$. Together the forms give a matrix
$\Phi$ with $\Phi u(w)=w$ on $A_I$, hence also on $U_I$.
As the labels generate $\Z^e$, we have
$\Phi\Z^e=\lat A_I=\Gamma_{\mathrm{old}}$, which proves integrality
and the rank assertion. Equal sums of at most $h$ differences in
$U_I$ have equal label sums, since each side uses at most $2h$
generators, and applying $\Phi$ proves the converse.

\emph{Norm bound and computation.} The inclusion
$\mathcal C\subseteq 2F(e)\conv u(A_I)$ gives
$\Phi\mathcal C\subseteq 2F(e)\conv A_I$, proving the norm bound.
To compute $\Phi$, we choose $w_1,\ldots,w_e\in A_I$ whose labels
form an invertible matrix $B=[u(w_1)\ \cdots\ u(w_e)]$, set
$\Phi=[w_1\ \cdots\ w_e]B^{-1}$ and verify $\Phi u_i(a)=d_i(a)$
in one sweep over the active options.
\end{proof}

For every remaining pool $J$, the pair identity gives
$\lat u(A_J)=\lat u(U_J)$. We keep the box $\mathcal C$ and lattice
$\Lambda=\lat u(A_I)$ fixed within each attempt to build a reserve
and rebuild them for the surviving pool after a deletion. Since $e$
is bounded in terms of $d,\sigma$, comparison of the integer side
lengths gives, for each fixed $\nu>0$,
\begin{equation}\label{eq:f-box}
 |\nu h\mathcal C\cap\Lambda|\le F(d,\sigma,\nu)m_I .
\end{equation}

\subsection{Reserves that fill a full-lattice box}\label{sec:f-reserves}
This subsection shows that one attempt either finds a reserve or
a sumset-reducing deletion (Theorem~\ref{f:reserve}).
In Lemma~\ref{c:success} a basic LP solution has at most $e$ fractional
copies, and the error from rounding them, together with the LP's continuous
slack vector, is a lattice point in a known box. A \emph{reserve} can
absorb any such correction by selecting one option from each of its
copies. Section~\ref{sec:c-archive} removes the copies of the chosen
exceptional set $G_*$ before constructing the reserve.

\paragraph{Testing the unused copies.}
By Corollary~\ref{f:vectorlabels} a fixed integer $C_{\mathrm{dbl}}\ge3$
depending only on $d,\sigma$ gives, for every $J\subseteq I$,
\[
 |tA_J|\le C_{\mathrm{dbl}}|sA_J|
 \qquad (\lceil\sqrt h\rceil\le s\le t\le\min\{2s,h\}).
\]
Set $\eta_{\mathrm{b}}=1/(2(C_{\mathrm{dbl}}+1))$.

\begin{definition}[Sumset-reducing deletions]\label{def:goodbad}
For a pool $I$ of positive rank, a \emph{sumset-reducing deletion}
is an explicit set $D\subseteq I$ of at most $q_{\mathrm{res}}$ copies
such that $m_{I\setminus D}<(1-\eta_{\mathrm{b}})m_I$, where
Theorem~\ref{f:reserve} fixes $q_{\mathrm{res}}$.
\end{definition}

If the unused pool $J=I\setminus D$ satisfies
$m_J\ge(1-\eta_{\mathrm{b}})m_I$, its labels still generate
$\Lambda=\lat u(A_I)$. Indeed, suppose instead that some $w\in A_I$ has
$u(w)\notin\lat u(A_J)$. Then $hA_J$ and $w+(h-1)A_J$ are disjoint
subsets of $hA_I$, since their label sums lie in distinct cosets
and Lemma~\ref{f:chart} preserves equalities. For $h\ge3$, which
holds for large $N$, we may take $s=h-1$ and $t=h$ in the doubling
bound, and this gives
\[
 m_I\ge m_J+|(h-1)A_J|\ge(1+1/C_{\mathrm{dbl}})m_J,
\]
contradicting the test.

We use the greedy growth lemma of Conlon, Fox and
Pham~\cite[Lemma~2.41]{cfp} in the lattice form of
\cite[Lemma~2.E]{cmz}.

\begin{lemma}[Greedy support growth]\label{f:greedy}
If finite nonempty sets $S,U$ in a torsion-free lattice satisfy
$|jU|\ge2|S|$, some $u\in U$ has $|(S+u)\setminus S|\ge|S|/(2j)$.
\end{lemma}
\begin{proof}
The function $a\mapsto|(S+a)\setminus S|$ is subadditive, so if all the
asserted increments were smaller, every $a\in jU$ would have
$|S\cap(S+a)|>|S|/2$. Summing over $a\in jU$ then contradicts
$\sum_a|S\cap(S+a)|\le|S|^2$.
\end{proof}

\begin{theorem}[A reserve or a sumset-reducing deletion]\label{f:reserve}
There are positive integers $C,k$ depending only on $d$ and $\sigma$
with the following property for sufficiently large $h$. Put
$q_{\mathrm{res}}=kCh$. Let the pool $I$ have positive rank,
with the coordinates, lattice $\Lambda=\Z^e$ and box $\mathcal C$ of
Lemma~\ref{f:chart}. One \emph{attempt} chooses a set $D\subseteq I$ of at
most $q_{\mathrm{res}}$ copies and tests $J=I\setminus D$. Either $D$ is a
sumset-reducing deletion, or $\mathcal R=D$ is a reserve with an
attainable sum $a_{\mathcal R}$ such that
\begin{equation}\label{eq:f-reserve}
 a_{\mathcal R}+(2h\mathcal C\cap\Lambda)\subseteq\sum_{i\in\mathcal R}u_i(P_i).
\end{equation}
Every filled point has a witness selecting one actual option from each
reserve copy, and the differences of the remaining copies generate
$\Lambda$, that is, $\lat u(A_J)=\Lambda$.
\end{theorem}
\begin{proof}
\emph{Greedy additions.}
The attempt builds $k$ disjoint blocks of copies in $I$, one at a time,
with integers $C$ and $k$ fixed below. Each block starts with
$S=\{0\}$ and keeps a subset of the attainable sums. At each of $Ch$
steps we choose an unused copy $i$ and an option $a$ with $u=u_i(a)\ne0$
maximizing $|(S+u)\setminus S|$, reserve $i$ and update
\[
 S\gets S\cup(S+u),
\]
where the two sets use $b_i$ and $a$, respectively. Since
$|S\cap(S+u)|=|S\cap(S-u)|$, this choice also maximizes the
increment over all signed generators of unused copies.

If no unused copy provides a nonzero generator, the attempt stops
early. Let $D$ be the set of copies used and $J=I\setminus D$, so
that $|D|\le kCh$, and compute $m_J=|hA_J|$.
If $m_J<(1-\eta_{\mathrm{b}})m_I$, then $D$ is a
sumset-reducing deletion. Otherwise the attempt succeeds, and we show
that $\mathcal R=D$ has the asserted properties.

\emph{Growth of one block.}
Suppose the attempt succeeds. By the test above, $Y=u(A_J)$ generates
$\Lambda$, so $J$ has a nonzero generator and the attempt could not
have stopped early. Because all copies of $J$ remained available,
throughout each block the greedy increment dominates the increment
from every $u\in Y$. We use $J$ only to analyse the $Ch$ steps.

We start at $j=\lceil\sqrt h\rceil$ and successively replace $j$ by
$\min\{2j,h\}$ until we reach $h$. At scale $j$ the goal is $|S|\ge |jY|/2$.
Until this holds, Lemma~\ref{f:greedy} gives a growth factor
of at least $1+1/(2j)$ per step, so $2j$ steps suffice to double
$|S|$ or reach the goal. Hence the first scale takes
$O(\sqrt h\log(m_I+2))=o(h)$ steps by \eqref{eq:f-incoming}.
Since $|jY|=|jA_J|$ for $j\le h$ by Lemma~\ref{f:chart}, the doubling
bound puts each later goal within a factor $C_{\mathrm{dbl}}$ of the
preceding one, and so each such scale takes
$O_{d,\sigma}(j)$ steps. The scales sum to $O(h)$, so a sufficiently
large fixed $C$ ensures that every block ends with
\[
 |S_{\mathrm{end}}|\ge |hY|/2=m_J/2\ge m_I/4 .
\]

\emph{Each block generates $\Lambda$.}
Since $S_{\mathrm{end}}\subseteq Ch\mathcal C\cap\Lambda$,
\eqref{eq:f-box} and \eqref{eq:f-incoming} give
$|S_{\mathrm{end}}|\le F(d,\sigma,C)m_I<2^{Ch}$ for large $h$.
The greedy addition therefore failed to double $|S|$ at some step,
and at that step $S\cap(S+u)\ne\varnothing$ for every $u\in Y$, so
$Y\subseteq S-S\subseteq\lat S_{\mathrm{end}}$. Thus
$\lat S_{\mathrm{end}}=\Lambda$.

\emph{Combining the blocks.}
Each final set contains zero, generates $\Lambda$ and has density
at least $1/(4F(d,\sigma,C))$ in $Ch\mathcal C$. With $C$ fixed,
this lower bound is independent of $k$. Choose $k$ so that
$k\ge k_0$ and $\gamma_{\mathrm{add}}kC\ge2$ for the constants in the second part of
Theorem~\ref{f:additive} at this density in each of the finitely
many ranks $e$ allowed by Lemma~\ref{f:chart}.
For large $h$ the side lengths of $Ch\mathcal C$ are at least
$2Ch\ge k_0$, so the theorem gives \eqref{eq:f-reserve}.
Each block sum uses one option per chosen copy, and the blocks
are disjoint. The next lemma constructs the witnesses, including
one for the centre $a_{\mathcal R}$.
\end{proof}

\begin{lemma}[Quadratic reserve construction]\label{lem:reserve}
Given the coordinates of Lemma~\ref{f:chart}, one attempt of
Theorem~\ref{f:reserve}, including its test and, on success, the
reserve and witnesses for all points in its box, can be carried out in
$\Oh_{d,\sigma}\bigl(h(p_{\mathrm{act}}+m_I^2)\bigr)$ bit operations on short integers.
All actual reserve assignments use one option per copy.
\end{lemma}
\begin{proof}
At each addition we scan the active option sets of unused copies.
Sorting the nonzero labels $u_i(a)$ and keeping one pair $(i,a)$
per distinct label costs $\Oh_{d,\sigma}(p_{\mathrm{act}})$.
Both the labels and the current set $S$ lie in $Ch\mathcal C\cap\Lambda$,
which has $O_{d,\sigma}(m_I)$ points by \eqref{eq:f-box}.
To compute the increment of a distinct label $u$, we test membership
in $S$ for every point of $S+u$, at a cost of $\Oh_{d,\sigma}(m_I^2)$
over all candidates. For a maximizing pair $(i,a)$ we merge $S$ and
$S+u_i(a)$ in $\Oh_{d,\sigma}(m_I)$ time, recording a predecessor
and the choice $b_i$ or $a$ at each point. There are at most
$kCh=O_{d,\sigma}(h)$ additions.

For the residual test on $J=I\setminus D$, we remove duplicates from
$A_J$ and compute $\Sigma_0=\{0\}$, $\Sigma_{j+1}=\Sigma_j+A_J$ for
$0\le j<h$.
Since $0\in A_J\subseteq A_I$, both the generators and every
intermediate sumset lie in $hA_I$, which has $m_I$ elements.
Using an ordered dictionary, we therefore obtain $m_J=|\Sigma_h|$ in
$\Oh_{d,\sigma}(hm_I^2)$ after the scan. On success, combining the
constant number of blocks and checking the candidate translates
costs $\Oh_{d,\sigma}(m_I^2)$ by \eqref{eq:f-box}, and backtracking
each of the $O_{d,\sigma}(m_I)$ witnesses visits $O_{d,\sigma}(h)$
copies. Together these costs give the claimed bound.
\end{proof}

\subsection{Repeated attempts and the total work}\label{sec:f-bad}
Section~\ref{sec:local} constructs its reserve by repeating the attempt
of Theorem~\ref{f:reserve} on successively smaller pools. We now bound
the number of copies this deletes and the total work.

\begin{proposition}[Deleted copies and work of one structural construction]\label{f:bad}
Fix the option sets, references and scale $h$ on an initial pool $I$.
While the current pool has positive difference rank, construct its
coordinates by Lemma~\ref{f:chart} and make one attempt of
Theorem~\ref{f:reserve}. Delete $D$ on failure and stop on success.
\begin{enumerate}[label=(\roman*)]
\item The procedure deletes $O_{d,\sigma}(h\ell)$ copies and lists them
explicitly. If the remaining rank is positive, it returns the
coordinates, decoder and reserve for the remaining pool.
\item Given the active option sets with working differences of
$O_{d,\sigma}(\log N)$ bits per entry, the entire construction,
including the reserve witnesses, costs
$\Oh_{d,\sigma}(h(p_{\mathrm{act}}+m_I^2))$ bit operations.
The direct algorithm finds the active sets in one additional $O(p)$
sweep. We charge the exact cost tables separately.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Each failure reduces the short-sum count by a factor below
$1-\eta_{\mathrm{b}}$ since the references stay fixed.
The count lies between one and $(4hN+1)^d$ by \eqref{eq:f-incoming},
so there are $O_{d,\sigma}(\ell)$ failures, each removing
at most $q_{\mathrm{res}}=O_{d,\sigma}(h)$ copies.

(ii) At each pool $J\subseteq I$ we compute the old difference lattice
from the signed departures by fixed-rank integer normal forms and
stop at rank zero. Otherwise we sort the departures, apply
Corollary~\ref{f:vectorlabels} to the distinct vectors and look up the
labels of all active options. Computing the lattice, sorting, looking
up labels and finding and checking the decoder take
$\Oh_{d,\sigma}(p_{\mathrm{act}})$ bit operations, while the corollary and
Lemma~\ref{lem:reserve} together cost
$\Oh_{d,\sigma}(h(p_{\mathrm{act}}+m_J^2))$. Since $A_J\subseteq A_I$,
we have $m_J\le m_I$, and by (i) the number of attempts contributes
only a logarithmic factor.
\end{proof}

Copies deleted on failed attempts are distinct from the reserve, and
their later role depends on the outcome. They use their references if
local completion succeeds (Lemma~\ref{c:success}). A sublattice
restriction makes them table-only in the continuing phase, and a
coordinate lift includes them in its own table-only set. In every case
they retain all their kernel options.

\subsection{Short sums bound the rank and the number of coordinate lifts}
\label{sec:f-rank}
This subsection proves the incoming bounds \eqref{eq:f-incoming}
assumed above. A count of short sums bounds the rank, and to bound the
number of lifts we show that each lift reduces the largest
determinant \eqref{eq:f-index} by a factor of order $h$.
Throughout the comparison of full products, $U$ denotes zero
and all actual within-copy differences, including pairs with
neither endpoint equal to the reference, as in
Section~\ref{sec:f-chart}, so changing a reference does not
change $U$. Write $U^{\mathrm{orig}}$ for the same differences
$v_i^{\mathrm{orig}}(a)-v_i^{\mathrm{orig}}(a')$ in original coordinates,
together with zero, and let $W_{\mathrm{th}}$ be a common upper bound
on the width in Lemma~\ref{f:pointorthin} for all dimensions below $R$.

\begin{lemma}[Determinants after a thin coordinate lift]\label{f:graphmass}
Let $U$ have rank $r$. Suppose a set $U^+$ of lifted differences
has rank $r+1$ and each $(y,z)\in U^+$ satisfies $y\in U$, $z\in\Z$
and $|z-\beta y|\le W_{\mathrm{th}}/h$ for the same linear form $\beta$.
Then
\[
 \Psi(U^+)\le (r+1)W_{\mathrm{th}}\Psi(U)/h .
\]
\end{lemma}
\begin{proof}
Write $r+1$ independent lifted columns in a basis of $(\lat U)\times\Z$,
subtract $\beta$ applied to the first $r$ rows from the last row and
expand the determinant along that row. Each entry there has absolute
value at most $W_{\mathrm{th}}/h$ and each complementary minor at most
$\Psi(U)$. The determinant in a basis of $\lat U^+$ is obtained by
dividing the absolute determinant by $[(\lat U)\times\Z:\lat U^+]\ge1$.
\end{proof}

Between coordinate lifts, all products in the same coordinates
are restrictions of the preceding full product, while each lift
fixes a new full product, keeps all old coordinates and adds one integer row
in the auxiliary coordinates.

\begin{proposition}[Short relations and the number of coordinate lifts]
\label{f:rankledger}
Assume each lift is formed from the labels of Lemma~\ref{f:chart}
and satisfies the hypotheses of Lemma~\ref{f:graphmass} before further
restrictions, as verified by \eqref{eq:c-labels} and Lemma~\ref{c:second}.
For sufficiently large $N$ the following hold.
\begin{enumerate}[label=(\roman*)]
\item Projection to the original coordinates induces a
bijection on every full product,
\begin{equation}\label{eq:f-bijection}
 hU\longleftrightarrow hU^{\mathrm{orig}}.
\end{equation}
\item Every working and auxiliary rank is below $R$, and every
full product satisfies \eqref{eq:f-incoming}. In particular any
full-rank sublattice of $\lat U$ generated by a subset of $U$ has
index at most $d!(2N)^d$.
\item Each path of the recursion has at most
$c_{\mathrm{lift}}:=\lceil d/\sigma\rceil=R-1-d$ coordinate lifts.
\end{enumerate}
\end{proposition}
\begin{proof}
We propagate the bijection \eqref{eq:f-bijection} and the bound
\[
 \Psi(U)\le d!(2N)^d(RW_{\mathrm{th}}/h)^j
\]
from one full product to the next, where $j$ is the number of lifts
so far on the path. Since $RW_{\mathrm{th}}\le h$ for large $N$,
this invariant implies $\Psi(U)\le d!(2N)^d$.
At the root $j=0$ and the two sumsets agree. To bound $\Psi(U)$ there,
project onto $r$ original coordinate rows injectively on the span of $U$.
Every determinant of $r$ projected differences has absolute value at
most $r!(2N)^r$, and dividing by the index of the projected lattice
in $\Z^r$ gives the claimed bound.
Both properties pass to subsets and survive injective changes of
coordinates: the bijection trivially, since $hU'\subseteq hU$ for
$U'\subseteq U$, and the determinant bound by Lemma~\ref{f:mass}.

Suppose these properties hold before a structural construction.
Since the original differences have infinity norm at most $2N$,
\[
 |hU|=|hU^{\mathrm{orig}}|\le(4hN+1)^d=O_d(h^{R-1}).
\]
Since $0\in U$, any $R$ independent differences would give
$\binom{h+R}{R}=\Omega_R(h^R)$ distinct nonnegative combinations
with coefficient sum at most $h$, a contradiction. This verifies
\eqref{eq:f-incoming} before we invoke Lemma~\ref{f:chart}.
The labels $u(A_I)$ span their auxiliary space and their $h$-fold sumset
has size $|hA_I|\le |hU|$, so the same argument gives $e<R$.

At a lift, equal sums of $h$ differences give equal label sums
by Lemma~\ref{f:chart}, hence equal lifted sums under
$u\mapsto(\Phi u,\psi u)$. Since the first component recovers the old
sum, the new bijection follows. For the determinant we apply
Lemma~\ref{f:graphmass} to the differences on the copies being lifted,
whose old rank is $r$ and whose new rank $r+1$ is at most $e$.
By Lemma~\ref{f:mass} their old determinant bound is at most that of
the preceding full product, so the lift multiplies the bound by at most
$(r+1)W_{\mathrm{th}}/h\le RW_{\mathrm{th}}/h$, with $r+1\le e<R$.
This increases $j$ by one and preserves the invariant,
completing the induction. For the index assertion, take $r$ independent
generators of the sublattice and apply \eqref{eq:f-index}.

Finally, after $c_{\mathrm{lift}}+1$ lifts the invariant would give
\[
 1\le\Psi(U)\le d!(2N)^d(RW_{\mathrm{th}}/h)^{c_{\mathrm{lift}}+1}
 =O_{d,\sigma}\bigl(N^{d-\sigma(c_{\mathrm{lift}}+1)}\bigr)=o(1),
\]
a contradiction.
\end{proof}

\section{LP geometry, phase entry and terminal transfer}\label{sec:geometry}
The LP value function and the cost budget of a record determine its
displacement body, and we use these bodies to pack records around
anchors and to start a phase at each anchor. For the children formed by terminal
transfer we bound both the total array size \eqref{eq:g-alloc}
and the size of each array \eqref{eq:g-eta}. Together these give the
contraction \eqref{eq:g-smallmoment} used in Proposition~\ref{prop:moments}.
Section~\ref{sec:local} uses the same bodies for local completion.

We adapt the LP value geometry and packing argument of
Chen, Mao and Zhang~\cite[Sections~5--6]{ip} to products of
simplices, in which each copy may have any finite number of options.
All costs keep their original integer values and all derived quantities
are exact rationals. In particular, a cost, a reduced cost or an LP slack is never rounded
into a bounded integer coordinate. None of the geometric constants below depends
on the number of options of a copy or on a numerical objective range.

\subsection{LP values, reduced costs and symmetric displacement bodies}\label{sec:g-bodies}
The caps in \eqref{eq:s-allowance} give a budget for the LP at each
target. This subsection studies how far the target can move in two
opposite directions while the mean LP value stays within that budget,
a calculation that works even if no integral assignment realizes the target.

Let $P_i$ be a nonempty finite option set for copy $i\in I$, where each option
$s\in P_i$ has a working vector $v_i(s)\in\Z^r$ and cost $c_i(s)$.
A fractional solution is a tuple $x=(x_i)_{i\in I}$ of probability
distributions on the individual option sets. Write
\[
 v_i(x_i)=\sum_{s\in P_i}x_i(s)v_i(s),\qquad
 v(x)=\sum_iv_i(x_i),\qquad
 c(x)=\sum_{i,s}c_i(s)x_i(s).
\]
The LP value function of the product $P=(P_i)_{i\in I}$ is
\begin{equation}\label{eq:g-value}
 f_P(y)=\min\{c(x):v(x)=y,\ x_i\in\Delta(P_i)\},
\end{equation}
with value $+\infty$ outside the aggregate polytope
$\mathcal A_P=\sum_i\conv v_i(P_i)$. All interiors and dimensions are
relative to the affine space under consideration. The within-copy difference body and
difference lattice are
\[
 D_P=\conv\bigcup_i\{v_i(s)-v_i(s'):s,s'\in P_i\},\qquad
 \Lambda_P=\operatorname{span}_{\Z}\{v_i(s)-v_i(s'):s,s'\in P_i\}.
\]
For an empty product set $D_P=\Lambda_P=\{0\}$. The body $D_P$ is
symmetric and contains zero. We solve a product LP in the affine
hull of $\mathcal A_P$, retaining its offset when mapping totals
back to the working coordinates.

By LP duality, $f_P$ is convex and polyhedral on its domain. We
call the dual multiplier $\pi$ of the linking equations a \emph{price}.
For any price $\pi$, put
\[
 m_i(\pi)=\min_{s\in P_i}\{c_i(s)-\pi v_i(s)\},\qquad
 m_P(\pi)=\sum_i m_i(\pi).
\]
An option attaining the minimum at its copy is a \emph{minimizing option}.
The \emph{reduced cost} of an option and the total reduced cost of
a solution are
\[
 \bar c_i^\pi(s)=c_i(s)-\pi v_i(s)-m_i(\pi),\qquad
 \bar c^\pi(x)=\sum_{i,s}x_i(s)\bar c_i^\pi(s).
\]
Both are nonnegative, and we omit $\pi$ when the price is clear.
At a supporting price $\pi\in\partial f_P(y_0)$ we have
\begin{equation}\label{eq:g-dual}
 f_P(y_0)=\pi y_0+m_P(\pi),
\end{equation}
and every option used with positive weight by any optimum at $y_0$ has
zero reduced cost. Let $\zeta$ be the number of linking equations.
Since we solve in the affine hull of $\mathcal A_P$, $\zeta$ equals the
dimension of that hull and is at most the rank of $\Lambda_P$.
An optimal basic feasible solution has at most $\zeta$
fractional copies. Indeed, the $|I|$ copy equations and $\zeta$ linking
equations allow at most $|I|+\zeta$ positive coordinates in a basic feasible
solution, while each copy needs one positive coordinate and each fractional
copy needs at least two.

A \emph{record} is a target and cost budget $q=(y_q,A_q)$, and it
is \emph{positive} if $A_q>f_P(y_q)$. Whenever the algorithm computes
or recomputes a record for the current product $P$, it tests
\begin{equation}\label{eq:g-affine}
 y_q-\sum_i v_i(s_i)\in\Lambda_P,\qquad s_i\in P_i.
\end{equation}
The test does not depend on the references chosen in these option sets,
and every integral padded solution passes it, since each departure from its
reference is a generator of $\Lambda_P$. We require the test for
packing and for selecting a target at a source. It is only a necessary
condition, however, and acceptance requires an actual assignment
(Section~\ref{sec:strictcorrect}). Define the \emph{LP slack},
\emph{symmetric displacement body} and \emph{clipped displacement body}
of $q$ by
\begin{equation}\label{eq:g-record}
\begin{aligned}
 g_q&=A_q-f_P(y_q),\\
 Q_q&=\{u:f_P(y_q+u)+f_P(y_q-u)\le2A_q\},\\
 S_q&=Q_q\cap T\widehat D.
\end{aligned}
\end{equation}

\paragraph{The clipping body.}
At the initial root and after each coordinate lift we build the
clipping body $\widehat D$ from one reference $o_i$ per copy of
the initial product $P'$. We use the signed departures of
\eqref{eq:anchored-generators}, so one sweep over the option sets gives
\begin{equation}\label{eq:anchorclip}
 \widehat D=2\conv\bigcup_i\{\pm(v_i(s)-v_i(o_i)):s\in P'_i\},
 \qquad D_{P'}\subseteq\widehat D\subseteq2D_{P'}.
\end{equation}
The inclusions hold because each pair difference is a sum of two signed
departures and each departure is a pair difference. An empty
product uses $\{0\}$. With the integer scale $T\ge1$ fixed as in
Section~\ref{sec:parameters}, the clip $T\widehat D$ stays fixed until
the next lift, including at terminal transfer. We take sections only
when a reduction of the working span is committed (Section~\ref{sec:g-arrays}).
Until the next lift every option set is a subset of the corresponding
initial set, so $D_P\subseteq\widehat D$ in the current span.
The purpose of clipping is that the local LP queries of Section~\ref{sec:traversal}
suffice to compute the $2$-barycentric spanners of the clipped
bodies $S_q$ (see \eqref{eq:g-spanner} below).

\paragraph{Reduced-cost budgets.}
At any price $\pi$, the minimum reduced cost at $y$ and the
\emph{reduced-cost budget} of $q$ are
\[
 F_\pi(y)=f_P(y)-\pi y-m_P(\pi),\qquad
 B_q(\pi)=A_q-\pi y_q-m_P(\pi).
\]
At a feasible centre $B_q(\pi)=g_q+F_\pi(y_q)$. Since the contributions
of $\pm\pi u$ cancel in the displacement test, we obtain
\begin{equation}\label{eq:g-excess}
 u\in Q_q\quad\Longleftrightarrow\quad
 F_\pi(y_q+u)+F_\pi(y_q-u)\le2B_q(\pi).
\end{equation}
Both terms are nonnegative, and at a price supporting $f_P$ at $y_q$
the budget in \eqref{eq:g-excess} is just $g_q$. A small $Q_q$ can
reflect either a steep rise above the supporting plane or proximity
to the boundary of $\mathcal A_P$, even for a constant value function.

Both $Q_q$ and $S_q$ are symmetric and convex. For a positive record
in the relative interior of its aggregate polytope, $Q_q$ has full
relative dimension. A rational linear description uses two LP
solutions with aggregate vectors summing to $2y_q$ and combined cost
at most $2A_q$. For a compact convex set $K$ write
$h_K(\lambda)=\max_{u\in K}\lambda u$ for its support function.
For the rational clipping bodies used here, $h_{Q_q}$ and $h_{S_q}$
can be computed by exact rational linear programming.
If each point of a finite set moves by a vector in $\epsilon S$
for a symmetric convex body $S$, the support of its convex hull
changes in direction $\lambda$ by at most $\epsilon h_S(\lambda)$.
Thus a hull containing $x+cS$ still contains $x+(c-\epsilon)S$
when $0\le\epsilon\le c$. We use this observation both for rounding
directions and for modifying source solutions.

\paragraph{Barycentric spanners.}
A $2$-barycentric spanner of a symmetric full-dimensional convex body $Q$
is a list $z_1,\ldots,z_r\in Q$ with dual coordinate functionals
$\lambda_j$ satisfying $h_Q(\lambda_j)\le2$. Lemma~\ref{lem:spanner}
computes one (cf.~\cite[Proposition~2.4]{ak}). Each $u\in Q$ equals $\sum_j\lambda_j(u)z_j$ with $|\lambda_j(u)|\le2$, so
\begin{equation}\label{eq:g-spanner}
 \conv\{\pm z_j\}\subseteq Q\subseteq2r\conv\{\pm z_j\}.
\end{equation}
For a symmetric body $S$ of relative rank $k$ we work in its span,
where the spanner defines the outer parallelotope
$\mathcal B(S)=\{\sum_{j=1}^k t_jz_j:|t_j|\le2\}$.
The coordinate bound and convexity give
\begin{equation}\label{eq:g-box}
 S\subseteq\mathcal B(S)\subseteq C_{\mathrm{box}}(k)S,\qquad
 C_{\mathrm{box}}(k)=\max\{1,2k\}.
\end{equation}
For $c>0$ we use the scaled spanner, so $\mathcal B(cS)=c\mathcal B(S)$,
and in rank zero the empty sum gives $\mathcal B(S)=\{0\}$.

\subsection{Packing records around anchors for arbitrary LP slacks}\label{sec:g-packing}
We assign each positive record to a nearby anchor of at least as
much LP slack. Each anchor also has a private body, disjoint from those
of the other anchors, and this disjointness bounds the total size of
the prepared arrays in \eqref{eq:g-alloc}.

Macbeath regions~\cite{macbeath} compare local symmetric sets in a
convex body, and Jin and Mao~\cite[Sections~8 and~9.4]{jm} pack such regions
modulo a lattice for subset sum. We follow the decreasing-slack order
of the epigraph argument in~\cite[Lemmas~6.1--6.3]{ip}. The test for
assignment uses only the new centre and a parallelotope stored at
the anchor.

Fix a product $P$ of rank below $R$, a clip $T\widehat D$ and a finite
list of positive records passing \eqref{eq:g-affine} on $P$.
We use the assignment radius $\gamma=1/50$ and the private radius
$a_{\mathrm p}=\gamma/(8R)$, with $R$ from Proposition~\ref{f:rankledger},
and process the records in nonincreasing order of LP slack. Assign $q$
to any earlier anchor $e$ satisfying
\[
 y_q-y_e\in\frac{\gamma}{C_{\mathrm{box}}(k)}\mathcal B(S_e),
 \qquad k=\dim\operatorname{span} S_e .
\]
If none qualifies, make $q$ an anchor and compute its spanner
and outer parallelotope $\mathcal B(S_q)$.

\begin{theorem}[Horizontal packing for arbitrary LP slacks]\label{g:packing}
For every record $q$ assigned to an anchor $e$,
\begin{equation}\label{eq:g-packing}
 g_q\le g_e,\qquad y_q-y_e\in\gamma S_e.
\end{equation}
The private bodies $y_e+a_{\mathrm p} S_e$ of distinct anchors are
pairwise disjoint, even when the spans differ.
\end{theorem}
\begin{proof}
The processing order and \eqref{eq:g-box} give \eqref{eq:g-packing}.
For disjointness, suppose two private bodies intersect, with anchors $e,q$ in
processing order. Writing $a=a_{\mathrm p}$, we have
\[
 u=y_q-y_e=a(w_e-w_q),\qquad w_e\in S_e,\quad w_q\in S_q.
\]
Put $t=(1-a)/(2a)$ and $\varphi(s)=f_P(y_e+su)$. The points at
$-t$ and $1+t$ are the midpoints of the pairs
$(y_e-w_e,y_q+w_q)$ and $(y_e+w_e,y_q-w_q)$, respectively.
Convexity and the endpoint bounds give
$\varphi(-t)+\varphi(1+t)\le A_e+A_q$.
For convex $\varphi$, increments of length $t$ are nondecreasing, so
$\varphi(t)-\varphi(0)\le\varphi(1+t)-\varphi(1)$. Hence
\[
 \varphi(-t)+\varphi(t)
 \le A_e+A_q+\varphi(0)-\varphi(1)
 =2\varphi(0)+g_e+g_q\le2A_e .
\]
Since $tu=(1-a)(w_e-w_q)/2$ also lies in the common symmetric convex
clip, the display gives $tu\in S_e\subseteq\mathcal B(S_e)$. As
$1/t=2a/(1-a)\le\gamma/(2R)\le\gamma/C_{\mathrm{box}}(k)$,
the test would have assigned $q$ to an earlier anchor, a contradiction.
\end{proof}

At an anchor put $y_0=y_e$, $g_0=g_e$, $Q_0=Q_e$ and $S_0=S_e$,
and choose a supporting price $\pi_0$ for $P$ at $y_0$.
We first bound the reduced-cost budget of each assigned record in terms of $g_0$.
For an assigned record write $y_q=y_0+\gamma u$ with $u\in S_0$.
By \eqref{eq:g-excess}, $F_{\pi_0}(y_0+u)\le2g_0$, and since
$F_{\pi_0}(y_0)=0$, convexity gives $F_{\pi_0}(y_q)\le2\gamma g_0$. Thus
\begin{equation}\label{eq:g-anchorcap}
 B_q(\pi_0)=g_q+F_{\pi_0}(y_q)\le(1+2\gamma)g_0<\tfrac32g_0 .
\end{equation}

\subsection{Deviations of individual copies near an anchor and the root cap}\label{sec:g-deviations}
For each copy, we bound how far a solution of small reduced cost
near the anchor can deviate from the anchor optimum
(Lemma~\ref{g:zonotope}). Together with the root invariant
(Definition~\ref{def:rootinv}) this bounds the displacement body of every
record generated later in the phase \eqref{eq:g-window}.

Write $P^0=P$ for the common product used in packing, now the
pretrim root product of this anchor, and let $I_0$ index its copies.
A \emph{root solution} is a fractional solution on $P^0$.
Its \emph{root reduced cost} is the reduced cost at $\pi_0$, with the
minima $m_i^0=m_i(\pi_0)$ taken over the pretrim root sets $P_i^0$.
Let $x^0$ be a basic optimum at $y_0$, whose root reduced cost is zero.
In Lemma~\ref{g:zonotope} all reduced costs are root reduced costs.

\begin{lemma}[Reflection and deviations of individual copies]\label{g:zonotope}
Let $a,\bar b\ge0$. If two root solutions $p^\pm$ have totals
$y_0+x\pm u$, with $x\in aQ_0$, and mean reduced cost at most $\bar b g_0$, then
\[
 u\in\max\{1+a,\bar b+2a\}Q_0.
\]
Consequently, if a root solution $z$ satisfies $v(z)-y_0\in aQ_0$ and
$\bar c(z)\le\bar b g_0$, then for $Z_i=v_i(z_i)-v_i(x_i^0)$,
\begin{equation}\label{eq:g-zonotope}
 \sum_i[-Z_i,Z_i]\subseteq D_{a,\bar b}Q_0,\qquad
 D_{a,\bar b}=\max\{2+a,\bar b+2a\}.
\end{equation}
\end{lemma}
\begin{proof}
For the first assertion set $D'_{a,\bar b}=\max\{1+a,\bar b+2a\}$. If $a>0$, the definition of $Q_0$
gives a solution $p'$ at $y_0-x/a$ of reduced cost at most $2g_0$. The solutions
\[
 \frac{p^\pm+a p'+(D'_{a,\bar b}-1-a)x^0}{D'_{a,\bar b}}
\]
have totals $y_0\pm u/D'_{a,\bar b}$ and mean reduced cost at most
$(\bar b+2a)g_0/D'_{a,\bar b}\le g_0$ (for $a=0$ the term $a p'$ is omitted),
so $u/D'_{a,\bar b}\in Q_0$.

For the zonotope bound, take
$p_i^\pm=(z_i+x_i^0\pm \theta_i(z_i-x_i^0))/2$ for arbitrary
$|\theta_i|\le1$. These are convex combinations within each copy's
simplex. Their aggregate midpoint differs from $y_0$ by $(v(z)-y_0)/2$, and their
mean reduced cost is $\bar c(z)/2$. Applying the first assertion with
$a/2,\bar b/2$ to the displacement $\tfrac12\sum_i \theta_i Z_i$ gives
\eqref{eq:g-zonotope}.
\end{proof}

Copies already in $E$ when $P^0$ is fixed have no factor in the root LP.
As $E$ grows, a solution on copies outside $E$ is extended by the fixed
root factors $x_i^0$ on $i\in E\cap I_0$. Write
$w_0(E)=\sum_{i\in E\cap I_0}v_i(x_i^0)$ and $\bar y=y+w_0(E)$ for the extension
of an outside target $y$, which we call its \emph{normalized target}.
Every fixed root factor has zero root reduced cost.

The phase keeps every record inside one fixed root window of
radius~$3$ and below a root cost cap with allowance $2g_0$.
Section~\ref{s:root} shows that these fixed margins preserve every
tracked assignment (see \eqref{eq:s-margins}).

\begin{definition}[Root invariant]\label{def:rootinv}
Recall that $m_i^0$ is the minimum adjusted cost at $\pi_0$ on the pretrim
root set $P_i^0$. A record $(y,A)$ with table-only set $E$ satisfies
the \emph{root invariant} if
\begin{equation}\label{eq:g-rootinv}
 \bar y-y_0\in 3S_0,\qquad
 A\le A_{\mathrm{root}}(y;E):=\pi_0 y+
       \sum_{i\in I_0\setminus E}m_i^0+2g_0 .
\end{equation}
\end{definition}
The window and cost cap depend only on the phase root and $E$.
At a marked source we also impose the residual cost bound of
Section~\ref{sec:f-roles}.

For such a record, the displacement body and its clipped version satisfy
\begin{equation}\label{eq:g-window}
 \bar y-y_0\in 3S_0,\qquad
 Q_{\mathrm{cur}}\subseteq 8Q_0,\qquad
 S_{\mathrm{cur}}\subseteq 8S_0.
\end{equation}
Indeed, for $u\in Q_{\mathrm{cur}}$ there are two solutions of the current product with totals
$y\pm u$ and combined cost at most $2A$, and we append $x_i^0$ at every
$i\in E\cap I_0$ to both. The extended totals are $\bar y\pm u$, and by
the cap in \eqref{eq:g-rootinv} their mean root reduced cost is at
most $2g_0$. Since $\bar y-y_0\in 3Q_0$,
Lemma~\ref{g:zonotope} gives $u\in\max\{4,2+6\}Q_0=8Q_0$.
Intersecting with the common clip $T\widehat D$ gives the last inclusion.

\subsection{Phase entry and trimming the option sets}\label{sec:g-prep}
The number of fractional copies in the basic optimum $x^0$ is at
most the rank of $P^0$, hence less than $R$. At entry we move them
into $E$ and trim the other option sets by displacement and reduced
cost. We first show why this works even when the dimension of $S_0$
is below the rank of $P^0$.

Suppose a tracked assignment has an integral padding $\hat x$
on $P^0$ with total $y_q$ and cost below $A_q$ at a record $q$
assigned to this anchor. For now keep the old references at its
exceptional copies. By \eqref{eq:g-packing} and \eqref{eq:g-anchorcap},
\begin{equation}\label{eq:g-padded}
 v(\hat x)-y_0\in\gamma S_0,\qquad\bar c(\hat x)<\tfrac32g_0.
\end{equation}
Lemma~\ref{g:zonotope} with $a=\gamma$ and $\bar b=3/2$ gives a zonotope
of deviations across copies contained in $\frac94Q_0$, since
$D_{\gamma,3/2}=\max\{2+\gamma,\ 3/2+2\gamma\}=2+\gamma\le9/4$.

Choose a $2$-barycentric spanner $z_1,\ldots,z_k$ of $S_0$ in its
span as the \emph{entry spanner}, with coordinate functionals
$\lambda_j$. For $w=v_i(s)-v_i(x_i^0)$ put
\[
 \rho_i(s)=
 \begin{cases}
 \sum_{j=1}^k|\lambda_j(w)| & \text{if }w\in\operatorname{span}S_0,\\
 +\infty & \text{otherwise}.
 \end{cases}
\]
For a fractional choice use its mean vector. If $k=0$, only a zero
deviation has finite weight.

For a solution $z$ as in Lemma~\ref{g:zonotope}, write
$Z_i=v_i(z_i)-v_i(x_i^0)$. Each $Z_i$ belongs to
$D_{P^0}\subseteq\widehat D$, so for $|Y|\le T$ we have
\begin{equation}\label{eq:g-rhosum}
 \sum_{i\in Y}[-Z_i,Z_i]\subseteq D_{a,\bar b}Q_0\cap T\widehat D
 \subseteq D_{a,\bar b}S_0,\qquad
 \sum_{i\in Y}\rho_i(z_i)\le 2kD_{a,\bar b}.
\end{equation}
The second inclusion uses $D_{a,\bar b}\ge1$. Taking $Y=\{i\}$
first shows that every $Z_i$ lies in the entry span. For general
$Y$, taking supports in direction $\lambda_j$ now gives
$\sum_{i\in Y}|\lambda_j(Z_i)|\le2D_{a,\bar b}$, and summing over $j$
proves the weight bound. In particular, every choice used by the
incoming integral padding has finite weight.

We use one counting observation here and in Section~\ref{sec:c-protect}.
If every set of at most $T$ copies has total weight at most $C$
and $T>C/u$ for $u>0$, at most $C/u$ copies have weight at least $u$,
since otherwise any $\lfloor C/u\rfloor+1$ of them would violate the bound.

At entry the fractional copies $\mathcal N$ of $x^0$ move into $E$,
and each remaining copy has an integral minimizing option $r_i^0=x_i^0$.
With a norm scale $T_{\mathrm{norm}}\ge1$, the algorithm retains
\begin{equation}\label{eq:g-trim}
 P_i^1=\{s\in P_i^0:\ \rho_i(s)\le T_{\mathrm{norm}}^{-1},\
 \bar c_i(s)\le g_0/T_{\mathrm{norm}}\}\qquad(i\notin\mathcal N).
\end{equation}
Every $r_i^0$ survives, and each excluded option remains eligible
as an exceptional choice.

\begin{lemma}[New exceptional copies and the norm bound]\label{g:trim}
Suppose $T>6RT_{\mathrm{norm}}$. At most
\[
 B_{\mathrm{prep}}=6RT_{\mathrm{norm}}
\]
ordinary copies of a tracked assignment become exceptional in
\eqref{eq:g-trim}. The complete post-trim difference body satisfies
\begin{equation}\label{eq:g-normbody}
 D_1\subseteq\nu_0 S_0,\qquad \nu_0=2/T_{\mathrm{norm}}.
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{eq:g-rhosum} applied to $\hat x$ with $D_{a,\bar b}\le9/4$
and $k<R$, the counting observation with $u=1/T_{\mathrm{norm}}$ bounds
the number of selected options failing the norm test by
$(9R/2)T_{\mathrm{norm}}$. By \eqref{eq:g-padded}, fewer than
$(3/2)T_{\mathrm{norm}}$ fail the reduced-cost test, and
$9R/2+3/2\le6R$. Each copy is counted only when it first
becomes exceptional.

For two retained options of a copy, the absolute spanner coordinates
of their difference sum to at most $2/T_{\mathrm{norm}}$. Since the
spanner vectors belong to $S_0$, symmetry and convexity give
\eqref{eq:g-normbody}.
\end{proof}

\paragraph{The fixed root offset.}
On $\mathcal N$ all kernel options remain available for later
tables, while the geometry uses the fixed factors $x_i^0$.
For any later $E$ let $J=I_0\setminus E$.
Since $x^0$ has total $y_0$ and is integral on $J$,
\begin{equation}\label{eq:g-integral}
 w_0(E)=y_0-\sum_{i\in J}v_i(r_i^0),\qquad
 \bar y-y_0=y-\sum_{i\in J}v_i(r_i^0).
\end{equation}
The anchor passes \eqref{eq:g-affine} on $P^0$, so $w_0(E)$ is
integral in the inherited coordinates. This accounts for the
fractional factors together, regardless of the actual choices on $E$.

The same offset also gives the affine term of the root cap. Since
$r_i^0$ minimizes adjusted cost at $\pi_0$,
\[
 \pi_0y+\sum_{i\in J}m_i^0
 =\sum_{i\in J}c_i(r_i^0)+\pi_0(\bar y-y_0).
\]

\paragraph{Changes to the incoming padding.}
At entry each surviving exceptional copy uses $r_i^0$ as its reference,
and it stays exceptional until it enters $E$, even if its actual option
later becomes eligible as an ordinary choice. Let $\hat x$ be the
incoming padding at $y_q$ and let $\hat x_{\mathrm{cur}}$ be the current
padding extended by the fixed root factors on $E\cap I_0$.
Write $Y=(E\cap I_0)\cup G$ and $Z_i=v_i(\hat x_i)-v_i(x_i^0)$.
Outside $Y$ the incoming ordinary choices are unchanged, while on $Y$
we subtract the incoming deviations and insert only the current
reference deviations on $G$. Write $\bar c_i^0$ for reduced cost
at $\pi_0$ with the pretrim minimum $m_i^0$, and $\bar c^0$ for
the sum over copies. Then
\begin{equation}\label{eq:g-entry}
\begin{aligned}
 \bar y-y_0
 &=\Bigl(y_q-y_0-\sum_{i\in Y}Z_i\Bigr)
    +\sum_{i\in G}\bigl(v_i(b_i)-v_i(r_i^0)\bigr),\\
 \bar c^0(\hat x_{\mathrm{cur}})
 &\le \bar c^0(\hat x)+\sum_{i\in G}\bar c_i^0(b_i).
\end{aligned}
\end{equation}
The inequality drops the nonnegative incoming reduced costs on $Y$.
By Proposition~\ref{prop:horizon}, $|Y|\le |E|+K\le T$, so
applying \eqref{eq:g-rhosum} once to this subset of the incoming
padding puts the parenthesized term in
$(\gamma+9/4)S_0\subseteq\tfrac52S_0$ in the entry span.
Also $\bar c^0(\hat x)<3g_0/2$ by \eqref{eq:g-padded}.
Both sums over $G$ vanish at entry, and Section~\ref{s:root} bounds
them after later reference changes.

\subsection{The phase array and the LARGE/SMALL classification}\label{sec:g-arrays}
For each prepared anchor we fix the phase array of lattice points
and the rule for classifying records at the start of each pass
(Definition~\ref{def:large}). Section~\ref{sec:g-contraction}
sharpens the linear allocation \eqref{eq:g-alloc} for children
created at terminal transfer. Section~\ref{sec:c-grapharrays}
treats the children of a lift separately.

At entry fix the difference body $D_1$ and lattice
$\Lambda_{\mathrm{ph}}=\Lambda_{P^1}$ of the post-trim product
$P^1$ outside $\mathcal N$. Write $\mathcal V=\operatorname{span}D_1$
for the phase span and $r=\dim\mathcal V$ for the phase rank.
Since $D_1\subseteq\nu_0 S_0$, we have $r\le k$, where $k$ is the
entry spanner dimension. These data stay fixed as $E$ grows.

At a given $E$, the full phase product is $P=P^1|_{I_0\setminus E}$.
Since every surviving set contains its entry reference $r_i^0$,
\eqref{eq:g-integral} turns the affine test \eqref{eq:g-affine} into
\[
 \bar y-y_0=y-\sum_{i\in I_0\setminus E}v_i(r_i^0)
 \in\Lambda_P\subseteq\Lambda_{\mathrm{ph}} .
\]
We form this difference before converting it to phase lattice coordinates.

If trimming lowers rank, all normalized targets still lie in
$y_0+\mathcal V$, and this commits the rank loss at entry. From now on
we use the sections $Q_0\cap\mathcal V$ and $S_0\cap\mathcal V$ for phase
geometry, retaining the notation $Q_0,S_0$. The norm bound persists
since $D_1\subseteq\mathcal V$. We evaluate the pretrim root certificate
in its original coordinates and keep the entry spanner of
\eqref{eq:g-trim} for the reference test in Section~\ref{sec:c-protect}.
If $\mathcal V=\{0\}$, the array consists of $y_0$ alone and the
phase goes directly to the rank-zero table of Section~\ref{s:terminal}.

\paragraph{The phase array.}
In positive phase rank $r$, compute a $2$-barycentric spanner of $S_0$
in $\mathcal V$ as the \emph{phase spanner}, including the section
equations in the support LPs.
This spanner gives the outer parallelotope \eqref{eq:g-box} for the phase
array as well as the directions for classification and transfer.
The array consists of all points of $y_0+\Lambda_{\mathrm{ph}}$
in $y_0+\mathcal B(C_{\mathrm{trim}}S_0)$, where we fix
\begin{equation}\label{eq:g-ctrim}
 C_{\mathrm{trim}}=32.
\end{equation}
Its size satisfies
\begin{equation}\label{eq:g-W0}
 W_0=\left|(y_0+\mathcal B(32S_0))\cap(y_0+\Lambda_{\mathrm{ph}})\right|
 \ge |(y_0+32S_0)\cap(y_0+\Lambda_{\mathrm{ph}})|.
\end{equation}
We use the post-trim lattice even when trimming gives a proper
sublattice of full rank. The affine test, root window and scalar caps
filter records in a scan but leave the array intact. By
\eqref{eq:g-window}, $\bar y+2S_q\subseteq y_0+(3+16)S_0$ for any
record satisfying the root invariant, well inside the array's
parallelotope (Figure~\ref{fig:geometry}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.62,
  lab/.style={font=\scriptsize,inner sep=1.5pt,fill=white}]
\begin{scope}
  \clip (-9.2,-4.6) rectangle (9.2,4.6);
  \foreach \x in {-9,-8.4,...,9} \foreach \y in {-4.2,-3.6,...,4.2}
    \fill[black!18] (\x,\y) circle (0.035);
\end{scope}
\draw[thick,rotate=18] (-6.3,-2.75) rectangle (6.3,2.75);
\node[lab,anchor=east] at (8.9,-3.6) {Array in $y_0+\mathcal B(C_{\mathrm{trim}}S_0)$};
\draw[densely dotted,thick,rotate=18] (0,0) ellipse (6.0 and 2.55);
\node[lab] at (5.1,3.05) {$y_0+C_{\mathrm{trim}}S_0$};
\draw[dashed,rotate=18] (0,0) ellipse (3.7 and 1.65);
\node[lab] at (0.9,2.35) {$y_0+3S_0$};
\draw[thick,fill=black!8,rotate=18] (0,0) ellipse (1.2 and 0.55);
\fill (0,0) circle (0.07) node[lab,below right] {$y_0$};
\node[lab] at (-0.7,0.95) {$y_0+S_0$};
% The same four offsets at both records.
\foreach \x/\y in {-2.4/-0.6,3/0} {
  \begin{scope}[shift={(\x,\y)}]
    \draw[fill=black!18] (0.9,0.3) -- (0,0.6) -- (-0.9,-0.3) -- (0,-0.6) -- cycle;
    \foreach \p in {(0.9,0.3),(0,0.6),(-0.9,-0.3),(0,-0.6)}
      \fill \p circle (0.062);
    \fill (0,0) circle (0.045);
  \end{scope}
}
\begin{scope}[shift={(-2.4,-0.6)}]
  \draw[thick,rotate=40] (0,0) ellipse (1.3 and 0.95);
  \draw[black!60,rotate=18] (0,0) ellipse (0.56 and 0.255);
  \node[lab] at (-0.6,-1.85) {LARGE \quad $M_P(y_q)<A_q$};
\end{scope}
\begin{scope}[shift={(3,0)}]
  \draw[thick,rotate=-35] (0,0) ellipse (0.75 and 0.16);
  \draw[densely dashed,rotate=-35] (0,0) ellipse (1.5 and 0.32);
  \node[lab] at (1.65,-2.62) {SMALL \quad $M_P(y_q)\ge A_q$};
\end{scope}
\end{tikzpicture}
\caption{Geometry of one phase in its span $\mathcal V$. The
grey dots are the lattice $y_0+\Lambda_{\mathrm{ph}}$. By \eqref{eq:g-window},
each normalized centre $\bar y$ lies in $y_0+3S_0$
and $\bar y+2S_q$ lies in $y_0+C_{\mathrm{trim}}S_0$. The phase array
consists of the lattice points in the outer
parallelotope $y_0+\mathcal B(C_{\mathrm{trim}}S_0)$ (solid).
The shaded diamonds show the same $C_v$ at two records, with
vertices at offsets $\pm v_j$. On the left the endpoint means are
strictly below the budget, so $S_q$ contains the diamond and the
inner ellipse $2\delta S_0$. On the right the diamond extends outside
$S_q$. Equality in the test also gives SMALL, even when the diamond
is contained in $S_q$ (Definition~\ref{def:large}).
The dashed ellipse there shows $\bar y+2S_q$.
The drawing exaggerates the test offsets for clarity. The algorithm
uses the root window $3S_0$ and $C_{\mathrm{trim}}=32$.}
\label{fig:geometry}
\end{figure}

\paragraph{Test directions.}
In positive phase rank $r$ put $b_r=C_{\mathrm{box}}(r)=2r$ and take
$\delta>0$ as in \eqref{eq:g-choices}. Express each $3b_r\delta z_j$
in a real basis of $\mathcal V$ consisting of within-copy differences
of $P^1$ and round its coefficients to the nearest integers. The resulting
vectors $v_j\in\Lambda_{\mathrm{ph}}$ stay fixed for the entire phase,
and for large $N$,
\[
 v_j-3b_r\delta z_j\in(r/2)D_1
 \subseteq(r\nu_0/2)S_0\subseteq\delta S_0
\]
by Section~\ref{sec:parameters}. Thus
\begin{equation}\label{eq:g-directions}
 2\delta S_0\subseteq C_v:=\conv\{\pm v_j:1\le j\le r\}
 \subseteq4b_r\delta S_0\subseteq S_0.
\end{equation}
Indeed, the unrounded hull contains $3\delta S_0$ by
\eqref{eq:g-spanner}, so the support estimate of Section~\ref{sec:g-bodies}
gives the first inclusion. The upper bounds follow from
$z_j\in S_0$, the same error bound and \eqref{eq:g-choices}.

For each outside target $y$ we use the same endpoint values throughout
the pass, and these depend on $P$ and $y$ alone:
\begin{equation}\label{eq:g-endpoints}
 M_P(y)=\max_{1\le j\le r}
 \frac{f_P(y+v_j)+f_P(y-v_j)}{2}.
\end{equation}
An infeasible endpoint gives $+\infty$, and only the centre must pass
the affine lattice test. Convexity gives $f_P(y)\le M_P(y)$.

\begin{definition}[LARGE and SMALL records]\label{def:large}
A record $q$ on $P$ is \emph{LARGE} if $M_P(y_q)<A_q$ and
\emph{SMALL} otherwise. Every LARGE record is positive. Since
$C_v$ lies in the common clip, \eqref{eq:g-directions} gives
\begin{equation}\label{eq:g-size-certificates}
 q\text{ is LARGE}\quad\Longrightarrow\quad
 S_q\supseteq C_v\supseteq2\delta S_0 .
\end{equation}
\end{definition}
We apply this strict test both before and after changing references
at a source, and equality sends a record to terminal transfer. If deletions lower
the rank of $P$ below $r$, some $v_j$ lies outside its direction
space, so $M_P(y)=+\infty$ at every target and all records are SMALL.

\begin{lemma}[Residue folding]\label{g:fold}
Let $S$ be origin-symmetric and convex, $\Lambda$ a lattice and
$U\subseteq(x+CS)\cap(y+\Lambda)$ finite. For $a,C>0$ and any integer
$k\ge 2C/a$,
\[
 |U|\le k^{\rank\Lambda}\,|(y+aS)\cap(y+\Lambda)|.
\]
\end{lemma}
\begin{proof}
The set $U-y$ splits into at most $k^{\rank\Lambda}$ residue classes
modulo $k\Lambda$. In each nonempty class choose a representative
$z_0-y$. Then the map $z\mapsto y+(z-z_0)/k$ injects the corresponding
points into $(y+aS)\cap(y+\Lambda)$ since $z-z_0\in2CS$.
\end{proof}

\paragraph{Listing the phase array.}
The test directions let us list the array even when they generate
a proper sublattice of $\Lambda_{\mathrm{ph}}$. In phase lattice
coordinates let $D_v=[v_1\ \cdots\ v_r]$ and
$m=\lceil32R/\delta\rceil$. By \eqref{eq:g-directions} the columns
are independent, and \eqref{eq:g-box} gives
\[
 \mathcal B(32S_0)\subseteq64R S_0\subseteq m C_v
 \subseteq D_v[-m,m]^r.
\]
Compute a triangular column Hermite form of $D_v$ with positive
diagonal entries $d_1,\ldots,d_r$. The vectors $x\in\Z^r$ with
$0\le x_i<d_i$ represent the cosets of $\Z^r/D_v\Z^r$ exactly once,
because successive division in this triangular basis gives unique remainders.
We reduce each such $x$ to $u=x-D_v\lfloor D_v^{-1}x\rfloor\in D_v[0,1)^r$
and, for each $n\in[-m,m]^r\cap\Z^r$, retain $y_0+u+D_vn$ exactly when
$u+D_vn\in\mathcal B(32S_0)$.

Every desired offset occurs once, since its coordinates in the
$v_j$ basis have fractional part $D_v^{-1}u$ and integer part $n$
in the stated range. Each $u$ lies in $rS_0$ by \eqref{eq:g-directions},
so Lemma~\ref{g:fold} with $a=32$ and \eqref{eq:g-W0} bound the
number of representatives by $O_R(W_0)$, with $O_{d,\sigma}(1)$
trials each. Appendix~\ref{sec:localLP} gives the bit cost.

\paragraph{Charging arrays to private lattice points.}
To charge each array to the private lattice points of its anchor,
we use the same factor in every rank,
\begin{equation}\label{eq:g-atrim}
 A_{\mathrm{trim}}=\left\lceil128R/a_{\mathrm p}\right\rceil^R .
\end{equation}
Take a common affine lattice $x+\Lambda$ of rank at most $R$ that
contains all anchors, with $\Lambda$ containing all within-copy
differences of the product being packed. For each anchor $e$, the
prepared array lies in $y_e+64R S_e$ by \eqref{eq:g-box} and
\eqref{eq:g-ctrim}. All its points remain in $x+\Lambda$ because
the anchor lies there and trimming only removes differences.
Lemma~\ref{g:fold} with $y=y_e$, $a=a_{\mathrm p}$ and
$k=\lceil128R/a_{\mathrm p}\rceil$ therefore gives
\begin{equation}\label{eq:g-private}
 W_e\le A_{\mathrm{trim}}N_e,\qquad
 N_e=\left|(y_e+a_{\mathrm p}S_e)\cap(x+\Lambda)\right|.
\end{equation}
This counts points of the full section lattice
$\Lambda\cap\operatorname{span}S_e$ translated by $y_e$.

For children formed at terminal transfer, the common final offset
$w_0(E_*)$ places all anchors in the parent's affine lattice $y_0+\Lambda_{\mathrm{ph}}$.
Every child difference comes from surviving parent options, and the
new fractional copies contribute a single integral reference sum
by \eqref{eq:g-integral}. Thus \eqref{eq:g-private} applies in this
parent lattice. Theorem~\ref{g:packing} gives disjoint private
bodies and \eqref{eq:g-window} puts them
in $y_0+(3+8)S_0$, so by \eqref{eq:g-W0},
\begin{equation}\label{eq:g-alloc}
 \sum_e W_e\le A_{\mathrm{trim}}\sum_e N_e
 \le A_{\mathrm{trim}}W_0.
\end{equation}

\subsection{Price variation near a LARGE record}\label{sec:g-restore}
The test directions control the change in reduced
costs when we move to a nearby source. Lemma~\ref{g:halfbody} proves this
and shows that cheap options suffice for the source LP solutions.
We use the parameters $\tau,J$ of Section~\ref{sec:parameters}.

\begin{lemma}[Price variation]\label{g:halfbody}
Suppose $B>0$ and $M_P(y)\le\pi y+m_P(\pi)+B$.
For any $x\in y+C_v/2$ and $\lambda\in\partial f_P(x)$,
\begin{equation}\label{eq:g-pricevar}
 \begin{aligned}
 h_{C_v}(\lambda-\pi)&\le4B,\\
 |\bar c_i^\lambda(a)-\bar c_i^\pi(a)|
 &\le h_{D_P}(\lambda-\pi)
 \le 2\nu_0 B/\delta < B/(4J\tau) \qquad(a\in P_i).
 \end{aligned}
\end{equation}
Every optimum at $x$ therefore uses only options of $\pi$-reduced
cost below $B/(4J\tau)$.
\end{lemma}
\begin{proof}
For each $j$, the reduced LP values $F_\pi(y\pm v_j)$ are
nonnegative and sum to at most $2B$. By convexity,
$0\le F_\pi\le2B$ on $y+C_v$. Since $x+C_v/2\subseteq y+C_v$,
the supporting inequality at $x$ gives
\[
 F_\pi(x)+\tfrac12 h_{C_v}(\lambda-\pi)\le2B.
\]
The reduced cost of $a$ is the maximum over $a'\in P_i$ of the
difference in adjusted costs of $a$ and $a'$, and each such difference
changes by at most $h_{D_P}(\lambda-\pi)$. Now
$D_P\subseteq\nu_0 S_0\subseteq(\nu_0/(2\delta))C_v$ by
\eqref{eq:g-normbody} and \eqref{eq:g-directions}. This gives
\eqref{eq:g-pricevar}, using $\nu_0\tau J\le\gamma_{\mathrm c}/8$
and $\gamma_{\mathrm c}=\delta/(4096R)$ for the strict inequality.
Finally, LP duality gives a supporting price at every such $x$, and
all options used by any optimum have zero reduced cost at this
price, which proves the last assertion.
\end{proof}

\subsection{Terminal transfer to the final table-only set}\label{sec:g-transfer}
When the tracked assignment reaches a SMALL record we call this
an \emph{exit}. Subsequent passes can move more copies into $E$,
but one scan at the final set $E_*$ covers all exits, regardless of
the pass or the references used at exit.

Put $P_*=P^1|_{I_0\setminus E_*}$. For each outside target $y'$
whose normalization lies in the phase array, check the root window
\eqref{eq:g-rootinv} and the affine test \eqref{eq:g-affine} on
$P_*$. At each target passing both tests, use the endpoint
maximum \eqref{eq:g-endpoints} to set
\begin{equation}\label{eq:g-transfer}
 A'=\min\{A_{\mathrm{root}}(y';E_*),\,M_{P_*}(y')\}.
\end{equation}
We then pack all positive records together by Theorem~\ref{g:packing}.
The scan needs no table, and even if an endpoint is infeasible and
$M_{P_*}(y')=+\infty$, the root cap is finite.

\begin{lemma}[Transfer at the final table-only set]\label{g:terminal}
Suppose the tracked assignment exits at a SMALL record on $P$.
The exit padding restricted to the copies outside $E_*$ costs
strictly less than the terminal budget at its total.
Moreover, for every positive terminal record $(y',A')$ and every
direction $j$ attaining the maximum in $M_{P_*}(y')$,
\begin{equation}\label{eq:g-terminalwidth}
 2v_j\notin S_{P_*}(y',A').
\end{equation}
\end{lemma}
\begin{proof}
\emph{Preserving an improvement.}
Let $y,t$ be the total and cost of the padding at exit, so
$t<A_q\le M_P(y)$. Let $\Delta$ be the copies moved into $E$ after
exit, with padded total $z_\Delta$ and cost $c_\Delta$.
Deleting them gives an integral padding on $P_*$ of total
$y'=y-z_\Delta$ and cost $t'=t-c_\Delta$. Keep the exit references
on surviving exceptions. The padding passes \eqref{eq:g-affine},
and Section~\ref{s:root} gives the root window and
$t'<A_{\mathrm{root}}(y';E_*)$. Section~\ref{s:root} applies at $E_*$
because $|E_*|+K\le T$ by Proposition~\ref{prop:horizon}.
By the root window the normalization of $y'$ lies in $y_0+3S_0$,
inside the phase array, so $y'$ is one of the scanned targets.

For each direction we append the same padded choices on $\Delta$ to
both endpoint solutions on $P_*$. This is feasible: ordinary choices
survived trimming \eqref{eq:g-trim} and references lie in $P_i^1$, so
the padded choices on $\Delta$ are options of $P$. Hence
$f_P(y\pm v_j)\le f_{P_*}(y'\pm v_j)+c_\Delta$, also when the
right side is infinite. Taking means and then maxima gives
\[
 t<M_P(y)\le M_{P_*}(y')+c_\Delta .
\]
Thus $f_{P_*}(y')\le t'<A'$ by \eqref{eq:g-transfer}.

\emph{A direction excluded by the cap.}
Now take any positive terminal record and a maximizing $j$.
If $2v_j\in S_{P_*}(y',A')$, convexity along
the segments from $y'$ to $y'\pm2v_j$ and positivity at $y'$ give
\[
 M_{P_*}(y')\le\tfrac12\bigl(f_{P_*}(y')+A'\bigr)<A'\le M_{P_*}(y'),
\]
a contradiction even if $M_{P_*}(y')=+\infty$.
\end{proof}

\subsection{Array contraction after terminal transfer}\label{sec:g-contraction}
Each anchor of the terminal packing starts an \emph{ordinary child}.
Even when the terminal budget equals the endpoint maximum, the
excluded direction in \eqref{eq:g-terminalwidth} lets us translate
the anchor's private lattice points. We use it to show that each
child array has at most a quarter of the parent's size.

Work in the parent lattice $\Lambda_{\mathrm{ph}}$ of rank $r\ge1$.
For $0<\sigma\le1$ and $A_{\mathrm{trim}}$ from \eqref{eq:g-atrim},
choose an integer $m_{\mathrm{sm}}$ large enough that
\[
 \eta_{\mathrm{sm}}=A_{\mathrm{trim}}/m_{\mathrm{sm}},\qquad
 A_{\mathrm{trim}}\eta_{\mathrm{sm}}^\sigma\le\tfrac14.
\]
This implies $\eta_{\mathrm{sm}}\le1/4$ since $A_{\mathrm{trim}}\ge1$.
For all phase ranks use one rational $\delta>0$ such that
\begin{equation}\label{eq:g-choices}
 8m_{\mathrm{sm}}R\delta<1.
\end{equation}

For a terminal anchor $e$, take a direction $j$ attaining the maximum
in its terminal cap and translate its $N_e$ private lattice
points by $i v_j$ for $0\le i<m_{\mathrm{sm}}$. If translates with
$i\ne i'$ meet, the two private points involved lie in $y_e+a_{\mathrm p}S_e$ by
the definition of $N_e$ in \eqref{eq:g-private}. Symmetry and convexity
of $S_e$ give $(i-i')v_j\in 2a_{\mathrm p}S_e$. Dividing by
$|i-i'|\ge1$ and using $0\in S_e$ gives
$v_j\in(2a_{\mathrm p}/|i-i'|)S_e\subseteq2a_{\mathrm p}S_e$.
As $4a_{\mathrm p}\le1$, this implies $2v_j\in4a_{\mathrm p}S_e\subseteq S_e$,
contrary to \eqref{eq:g-terminalwidth}. Thus the translates are disjoint.

Each shift lies in $\Lambda_{\mathrm{ph}}$ and, by
\eqref{eq:g-directions} and \eqref{eq:g-choices}, in $S_0$.
In normalized parent coordinates the centre lies in $y_0+3S_0$
and $S_e\subseteq8S_0$ by \eqref{eq:g-window}. Thus all translates
lie in $(y_0+12S_0)\cap(y_0+\Lambda_{\mathrm{ph}})$, even when
$S_e$ has lower rank. By \eqref{eq:g-W0} and \eqref{eq:g-private},
\begin{equation}\label{eq:g-eta}
 m_{\mathrm{sm}}N_e\le W_0,\qquad
 W_e\le A_{\mathrm{trim}}N_e\le\eta_{\mathrm{sm}} W_0.
\end{equation}
Combining this with the linear allocation \eqref{eq:g-alloc} gives
the moment bound used in Proposition~\ref{prop:moments},
\begin{equation}\label{eq:g-smallmoment}
 \sum_e W_e^{1+\sigma}
 \le(\eta_{\mathrm{sm}} W_0)^\sigma\sum_e W_e
 \le A_{\mathrm{trim}}\eta_{\mathrm{sm}}^\sigma W_0^{1+\sigma}
 \le\tfrac14 W_0^{1+\sigma}.
\end{equation}
The sums include all ordinary children, even after a rank loss at
entry. Proposition~\ref{c:grapharrays} treats the children of a
coordinate lift separately.

\section{Local completion at a source}\label{sec:local}
This section treats the LARGE records of a pass one source at a
time. A source groups nearby LARGE records whose
descriptors have the same restriction counter $j$
(Proposition~\ref{c:sources}), and all sources in a pass use the
same full product $P$ for their LPs.
Each source chooses common references and a lattice $\Gamma$ at its
own price. The reduced-cost bound \eqref{eq:c-ordinary} then ensures
that each ordinary choice of the tracked assignment agrees with its
new reference modulo $\Gamma$ (Lemma~\ref{c:sourcecert}).
With these references we build an exact cost table that limits
the number of marked exceptional copies. After resetting the
references we repeat the endpoint test with budgets that now
include the table costs.

The source has a centre $y_s$, a supporting price $\pi_s$ there
and an allowance $B_0$, the largest incoming reduced-cost budget
at $\pi_s$ (Lemma~\ref{c:sourcecert}). Among the LARGE records
after the reset we choose one with maximum reduced-cost budget
$B_*\le B_0$ (Section~\ref{sec:c-archive}).

We fix one attaining table witness and build a reserve on copies
disjoint from that witness. An integer completion settles the query.
Otherwise a sublattice restriction or a coordinate lift preserves
the tracked assignment whenever it passes the count test and its
reset record is LARGE, even if its exception set differs from the
witness's (Proposition~\ref{c:alternatives}).

The alternatives of completing a solution, restricting its lattice
or adding a thin coordinate build on~\cite[Sections~8--10]{ip}.
We also use the idea of charging several related queries to one
source, developed for bounded knapsack by Zhou~\cite{zhouknap}
and for fixed-rank bounded integer programming
in~\cite{fasterip}. Here the copies available for completion depend
on which exceptional choices attain the cost bound.

\subsection{The source price and reduced-cost budgets}\label{sec:c-records}
We first fix one price at the source and measure every record by
its reduced-cost budget at that price.
During step~3 of Section~\ref{s:passes}, keep the table-only set
$E=E_t$ fixed. Write $I$ for the copies outside $E$ and
$P=(P_i)_{i\in I}$ for the full product on those copies.
The centre $y_s$ is the target of one of the incoming records.
We choose a basic optimum $x^s$ there and a supporting price
$\pi=\pi_s\in\partial f_P(y_s)$. Use the reduced costs of
Section~\ref{sec:g-bodies} on $P$ and write
\[
 m_i=m_i(\pi),\qquad m=m_P(\pi),\qquad
 B_q=B_q(\pi)=A_q-\pi y_q-m.
\]
The source compares records by $B_q$, since their total budgets
$A_q$ include different price terms. At a feasible target,
$B_q=g_q+F_\pi(y_q)$, so every positive record has $B_q>0$.
Choose one option $b_i$ from the support of each $x^s_i$. Then
$\bar c_i(b_i)=0$ by \eqref{eq:g-dual} and complementary slackness.
Even at a fractional copy of $x^s$, this choice gives an integral
reference for the table and the marking test. Such copies follow the same
transfer rule as all other source copies (step~4(a) of
Section~\ref{s:passes}). Fractional anchor copies enter $E$ at
phase entry to give the fixed offset in \eqref{eq:g-integral}.

If the tracked assignment has padding $\hat x$ at $y_q$ of cost
below $A_q$, then
\begin{equation}\label{eq:c-paddingloss}
 \bar c(\hat x)=c(\hat x)-\pi y_q-m<B_q.
\end{equation}
At any fixed price with minimizing references this reduced cost
equals $\sum_{i\in I\setminus G}\bar c_i(s_i)$, where $s_i$ are the
actual choices on ordinary copies. Deleting whole copies or making
additional copies exceptional can only decrease the sum. Changing
the old references on $G$ to $b_i$ likewise removes nonnegative
terms at the source price.

Take $\gamma_{\mathrm c}=\delta/(4096R)$. In the phase span let
$S_0$ be the fixed clipped body of Section~\ref{sec:g-arrays}
and $D=D_P$ the difference body of $P$. We use the source window
and norm bound
\begin{equation}\label{eq:c-patch}
 y_q-y_s\in\gamma_{\mathrm c} S_0,\qquad D\subseteq D_1\subseteq\nu_0 S_0.
\end{equation}
Before the reference change, every member lies within
$(\gamma_{\mathrm c}/2)S_0$ of $y_s$ by Proposition~\ref{c:sources},
and the other half of the window allows for the change of references
(Lemma~\ref{s:reset}).

\subsection{A neighbourhood from the source LP solutions}\label{sec:c-prefix}
Before testing any exception set, we solve the original-cost LP
on both sides of the source in each phase spanner direction.
These solutions bound the displacement caused by reference changes
and supply a neighbourhood of feasible totals for the fibre test.

\begin{lemma}[Uniform source solutions]\label{c:profiles}
For the phase spanner $z_1,\ldots,z_r$ of $S_0$, the LP on $P$
is feasible at all $2r$ points $y_s\pm8R\gamma_{\mathrm c}z_j$.
Choose a basic optimum at each point and let $\mathcal X$ be
the set of these solutions. Then
\begin{equation}\label{eq:c-solutions}
 \conv\{v(x):x\in\mathcal X\}\supseteq y_s+4\gamma_{\mathrm c}S_0 .
\end{equation}
For every LARGE record $q$ on $P$ in the source window
\eqref{eq:c-patch}, including after the reference change,
\begin{equation}\label{eq:c-profileloss}
 \bar c(x)\le B_q/128\qquad(x\in\mathcal X).
\end{equation}
Every option used by any $x\in\mathcal X$ has reduced cost below
$B_q/(4J\tau)$.
\end{lemma}
\begin{proof}
For $w=y_s\pm8R\gamma_{\mathrm c}z_j$, \eqref{eq:g-directions} gives
\[
 w-y_s\in(\delta/512)S_0\subseteq C_v/1024 .
\]
The incoming source record is LARGE, so $w$ is feasible by
\eqref{eq:g-size-certificates}. The $2r$ targets then give
\eqref{eq:c-solutions} by $S_0\subseteq2r\conv\{\pm z_j\}$ and $r<R$.

For any LARGE $q$ in \eqref{eq:c-patch},
$w-y_q\in(1+8R)\gamma_{\mathrm c}S_0\subseteq\delta S_0\subseteq C_v/2$.
Since $M_P(y_q)<A_q=\pi y_q+m+B_q$, Lemma~\ref{g:halfbody}
gives the option bound and $h_{C_v}(\lambda-\pi)\le4B_q$
for any supporting price $\lambda$ at $w$. As $F_\pi(y_s)=0$,
the supporting inequality at $w$ gives, for an optimum $x$ there,
\[
 \bar c(x)=F_\pi(w)\le(\lambda-\pi)(w-y_s)
 \le h_{C_v}(\lambda-\pi)/1024\le B_q/256 .
\]
\end{proof}

\subsection{Counting marked exceptional copies}\label{sec:c-protect}
Changing references affects the padded solution only on $G$.
We mark copies where a change might move the target too far or
use too much of the root budget, and we protect the neighbourhood
of Lemma~\ref{c:profiles} when copies are removed.

We use the root reduced costs $\bar c_i^0$ of \eqref{eq:g-entry}
and evaluate $\rho_i$ on the mean vector of a fractional choice using
the entry spanner of Section~\ref{sec:g-prep}, even if trimming
lowered the rank. For each $i\in I$, including the fractional copies
of $x^s$, put
\begin{equation}\label{eq:c-displacementweight}
 w_i=\max\left\{\rho_i(b_i),\ \frac{\bar c_i^0(b_i)}{g_0},\,
                 \max_{x\in\mathcal X}\rho_i(x_i)\right\}.
\end{equation}
By \eqref{eq:g-trim} and convexity, $w_i\le1/T_{\mathrm{norm}}$.
Extend the reference assignment $b=(b_i)$ and the $2r$ solutions in
$\mathcal X$ by the fixed root factors on $E\cap I_0$. Each extended
total lies in $y_0+4S_0$ and its root reduced cost is at most $4g_0$.
Indeed, the source is a LARGE record centre, so \eqref{eq:g-rootinv}
gives bounds $3S_0$ about $y_0$ and $2g_0$ for $x^s$. Rounding its
at most $r$ fractional copies to $b_i$ adds at most $r\nu_0<1$ to
the radius and $rg_0/T_{\mathrm{norm}}<g_0$ to the cost by
\eqref{eq:g-trim} and \eqref{eq:g-normbody}. For the incoming LARGE
record $q$ centred at $y_s$, the opposite displacements of each pair
lie in $8R\gamma_{\mathrm c}S_0\subseteq\delta S_0\subseteq Q_q$.
Thus their mean cost before extension is at most $A_q$. The root
cap bounds their mean root reduced cost by $2g_0$, and each term
is nonnegative.

For $|Y|\le T$, \eqref{eq:g-rhosum} with $D_{4,4}=12$ bounds
$\sum_{i\in Y}\rho_i(x_i)$ by $24R$ for each $x\in\mathcal X\cup\{b\}$,
since the entry spanner has rank below $R$.
Adding the normalized root reduced cost of $b$ gives
\begin{equation}\label{eq:c-displacementsum}
 \sum_{i\in Y}w_i\le 24R(2r+1)+4\le48R^2=:C_{\mathrm{test}},
\end{equation}
since $r<R$.

\paragraph{Normalized totals after deletions.}
For $x\in\mathcal X\cup\{b\}$ let $\bar y_x(E)$ be its total with
the fixed root offset $w_0(E)$. Transfer any $Y\subseteq I$ of at most
$T$ copies to $E$ and restrict $x$ to the remaining copies. Then,
by \eqref{eq:g-integral} and \eqref{eq:g-rhosum} with $D_{4,4}=12$,
\begin{equation}\label{eq:c-seed}
 \bar y_x(E\cup Y)-y_0
 =\bar y_x(E)-y_0-\sum_{i\in Y}\bigl(v_i(x_i)-v_i(x_i^0)\bigr)
 \in (4+12)S_0 .
\end{equation}
Both $x_i$ and the entry reference $x_i^0$ use only post-trim options,
so the sum lies in the phase span and the bound holds in the
section of $S_0$ used after trimming. We apply it once to all
deletions since the source solutions were chosen. For the entry
references $r^0$ themselves the normalized total is always $y_0$.

\begin{definition}[Count test at a source]\label{def:hit}
At a source, \emph{mark} the copies in
\[
 \mathcal H=\{i\notin E:w_i\ge\gamma_{\mathrm c}/(32K)\}.
\]
An exception set $G$ with $|G|\le K$ \emph{passes} if
$|G\cap\mathcal H|\le\lfloor h/4\rfloor$ and \emph{fails} otherwise.
In the proof we give the tracked assignment the source's minimizing
references if $G$ passes and keep its old references otherwise.
Different exception sets at the same record can give different outcomes.
\end{definition}

Every set of at most $T$ copies has total weight at most
$C_{\mathrm{test}}$ by \eqref{eq:c-displacementsum}.
Since $T>32KC_{\mathrm{test}}/\gamma_{\mathrm c}$
(Section~\ref{sec:parameters}), the counting observation of
Section~\ref{sec:g-prep} gives
\begin{equation}\label{eq:c-markcount}
 |\mathcal H|\le 32KC_{\mathrm{test}}/\gamma_{\mathrm c}=O(K).
\end{equation}
The defining caps need no further marks because the reset replaces
them by the source cap \eqref{eq:s-sourcecap0} (Lemma~\ref{s:reset}).

The marked scan enforces both count bounds.
For a passing set $G$, summing first over unmarked copies and
then over marked copies gives
\begin{equation}\label{eq:c-passingweight}
 \sum_{i\in G}w_i
 \le \frac{\gamma_{\mathrm c}}{32}+\frac{h}{4T_{\mathrm{norm}}}
 \le\frac{\gamma_{\mathrm c}}8,
\end{equation}
since $T_{\mathrm{norm}}\ge16h/\gamma_{\mathrm c}$
(Section~\ref{sec:parameters}). A set $G$ may, however, fail the
count test even when its total weight is small. In the continuing phase
all marked copies enter $E_{t+1}$ (step~4(a) of Section~\ref{s:passes}),
so each failure moves more than $h/4$ exceptional copies of the
tracked assignment into $E$
(Proposition~\ref{prop:horizon}).

It follows that for any passing $G$ and any $x\in\mathcal X$,
\begin{equation}\label{eq:c-resetmotion}
 \sum_{i\in G}\bigl(v_i(x_i)-v_i(b_i)\bigr)
 \in (\gamma_{\mathrm c}/4)S_0 .
\end{equation}
Indeed, both sums of spanner norms on $G$ are at most
$\gamma_{\mathrm c}/8$ by \eqref{eq:c-passingweight}.
The difference lies in the phase span, so this inclusion also holds
in the section used after a rank loss at entry.

\subsection{Selecting a target and constructing a reserve}\label{sec:c-archive}
After the reset the source tests its targets again. If a candidate
remains, it selects one, $q_*$, of maximum reduced-cost budget and
runs the reserve procedure on copies outside the exception set of
the table witness at $q_*$.

\paragraph{Testing the targets after the reset.}
In stage~(ii) of step~3 of Section~\ref{s:passes}, the source uses
the new references $b_i$ to build the marked table with both count
bounds. It then scans the phase array for targets $y_q$ in both the root
and source windows with a finite entry at $k(y_q)$ and
\begin{equation}\label{eq:c-congruence}
 y_q-\sum_{i\in I}v_i(b_i)\in\Gamma .
\end{equation}
This implies \eqref{eq:g-affine} since $\Gamma\subseteq\Lambda_P$.
The budget $A_q$ is the minimum of the residual budget
$\Theta-d_{\mathrm{act}}(y_q)$, the root cap and the source cap
\eqref{eq:s-sourcecap0}. Keep $q=(y_q,A_q)$ as a \emph{candidate}
exactly when it is LARGE, that is, $M_P(y_q)<A_q$. Then
$f_P(y_q)\le M_P(y_q)<A_q$ by convexity, so $B_q>0$.

If the tracked assignment passes the count test, Lemma~\ref{s:reset}
gives \eqref{eq:c-congruence} at the new padded target, both windows
and a padded cost below $A_q$.
If $M_P(y_q)\ge A_q$, the deletion inequality of
Lemma~\ref{g:terminal} covers this assignment at terminal transfer,
even if a different target is selected here. Otherwise the new
record is a candidate.

If no candidate remains, the source is finished. Otherwise we choose
$q_*$ maximizing $B_q$ among the candidates and set $B_*=B_{q_*}$.
The source cap gives $B_*\le B_0$.

\paragraph{The chosen witness.}
We fix the choices on $G_*$ and $E$ that jointly attain the marked
table minimum at $q_*$. For the group's counter $j$ we use the next
threshold in \eqref{eq:c-threshold} to define the cheap sets
\begin{equation}\label{eq:c-cheap}
 \theta=\theta_{j+1}(B_*),\qquad L_i=\{a\in P_i:\bar c_i(a)\le\theta\}.
\end{equation}
Every $L_i$ contains $b_i$, and the differences within each $L_i$
belong to the source lattice, since $B_*\le B_0$ and Lemma~\ref{c:sourcecert} gives
\[
 L_{P,\pi_s}(\theta)\subseteq
 L_{P,\pi_s}(\theta_{j+1}(B_0))\subseteq\Gamma .
\]
We remove $G_*$ before constructing auxiliary coordinates and use
the full sets $L_i$ on the remaining copies.

Since $3B_*/(2\tau)\le\theta\le 2B_*/\tau$, the scales in
Section~\ref{sec:parameters} give, for the reserve size bound
$q_{\mathrm{res}}$ of Theorem~\ref{f:reserve},
\begin{equation}\label{eq:c-slack}
 \tau\nu_0\le\gamma_{\mathrm c}/4,\qquad
 q_{\mathrm{res}}\theta\le B_*/4 .
\end{equation}

\begin{lemma}[A neighbourhood with prescribed choices]\label{c:projection}
Suppose $q_*$ has been chosen. Fix the copies in
$G_*$ at their references $b_i$. On any set $Y\subseteq I\setminus G_*$
of at most $\tau$ copies, prescribe one option from $L_i$ per copy.
Every target in $y_{q_*}+2\gamma_{\mathrm c}S_0$ has a fractional
realization on $I$ with these fixed choices. On the free copies
$I\setminus(G_*\cup Y)$ it is a convex combination of the restricted
solutions in $\mathcal X$, uses only options in $L_i$ and has
reduced cost at most $B_*/128$.
\end{lemma}
\begin{proof}
By Lemma~\ref{c:profiles} at $q_*$, every option used by any
$x\in\mathcal X$ has reduced cost below $B_*/(4J\tau)<\theta$,
so it belongs to $L_i$ on its copy. In each $x$ we set the copies in
$G_*$ to $b_i$ and impose the prescribed choices on $Y$.
The first change moves the total by an element of
$(\gamma_{\mathrm c}/4)S_0$ by \eqref{eq:c-resetmotion}, since
$G_*$ passes the count test. Indeed, the marked table admits only
choices with $|G|\le K$ and $|G\cap\mathcal H|\le\lfloor h/4\rfloor$
(the count bounds of Section~\ref{sec:f-roles} and
step~3(ii) of Section~\ref{s:passes}). The second moves it by an element of
$\tau D\subseteq(\gamma_{\mathrm c}/4)S_0$ by \eqref{eq:c-patch}
and \eqref{eq:c-slack}. The remaining copies cost at most
$\bar c(x)\le B_*/128$ by \eqref{eq:c-profileloss}.

Hence each modified total differs from the original by an element of
$(\gamma_{\mathrm c}/2)S_0$. By \eqref{eq:c-solutions} and the support
estimate of Section~\ref{sec:g-bodies}, the convex hull of the
modified totals contains
\[
 y_s+\tfrac72\gamma_{\mathrm c}S_0
 \supseteq y_{q_*}+2\gamma_{\mathrm c}S_0 ,
\]
where the inclusion uses \eqref{eq:c-patch}. Convex combinations
preserve the prescriptions and the cost bound, and on the free
copies they mix the original solutions.
\end{proof}

We run the procedure of Proposition~\ref{f:bad} on the sets $L_i$
outside $G_*$, keeping the threshold, source price, $B_*$ and $G_*$
fixed. Let $X_{\mathrm{del}}$ be the union of the sumset-reducing
deletions and prescribe $b_i$ on $X_{\mathrm{del}}$. On success we also
prescribe a realization of the reserve centre $a_{\mathcal R}$ in
\eqref{eq:f-reserve}. If the procedure stops at rank zero, we take
$\mathcal R=\varnothing$. In either case Proposition~\ref{f:bad}
and Theorem~\ref{f:reserve} give
\[
 |X_{\mathrm{del}}|+q_{\mathrm{res}}=O_{d,\sigma}(h\ell)=o(\tau).
\]
By Lemma~\ref{c:projection} with $Y=X_{\mathrm{del}}\cup\mathcal R$,
the free copies realize a translate of $2\gamma_{\mathrm c}S_0$
at reduced cost at most $B_*/128$. Their differences therefore
have rank $r\ge1$, ruling out a rank-zero stop.

Write $\Lambda=\Z^e$, $\mathcal C$ and $\Phi$ for the lattice, box
and decoder of Lemma~\ref{f:chart} in the successful attempt.
In source-reference coordinates the integer labels satisfy
\begin{equation}\label{eq:c-labels}
 u_i(b_i)=0,\qquad \Phi u_i(a)=v_i(a)-v_i(b_i),\qquad
 u_i(a)-u_i(a')\in\mathcal C.
\end{equation}
The labels preserve the required short-sum relations. By the final
test in Theorem~\ref{f:reserve}, the labels of the surviving copies
outside $\mathcal R$ still generate $\Lambda$.
Every assignment on $\mathcal R$ using the sets $L_i$ has reduced
cost at most $q_{\mathrm{res}}\theta$.

\subsection{The fibre test and its three outcomes}\label{sec:c-fibre}
The fibre test looks for an integer point in the fibre over the
selected target. It returns an improvement, a sublattice certificate or a thin direction.
With $G_*$ and the deleted copies at their references and the
reserve fixed at its centre $a_{\mathcal R}$, write
\begin{equation}\label{eq:c-liftcopies}
 Z=G_*\cup X_{\mathrm{del}}\cup\mathcal R,\qquad I'=I\setminus Z .
\end{equation}
The target for the departures on $I'$ is
\[
 t_{\mathrm{fib}}=y_{q_*}-\sum_{i\in I}v_i(b_i)-\Phi a_{\mathcal R}.
\]
For distributions $x_i\in\Delta(L_i)$ on $I'$ write
\[
 z(x)=\sum_{i\in I'}u_i(x_i),\qquad
 \bar c(x)=\sum_{i\in I'}\bar c_i(x_i).
\]
We extend labels and costs linearly in the probabilities, since two
distributions with the same mean label can have different costs.
We use half the reserve box for a continuous offset $\xi$ and the
other half to absorb the rounding error. Define
\begin{equation}\label{eq:c-fibre}
 \mathcal J=\{z(x)+\xi:\bar c(x)\le B_*/8,\ \xi\in h\mathcal C\},
 \qquad \mathcal K=\mathcal J\cap\Phi^{-1}(t_{\mathrm{fib}}).
\end{equation}
The offset has zero cost in this LP. We charge the actual reserve
choices at integer completion.

With the prescriptions of Section~\ref{sec:c-archive}, the total
on $I$ is $\sum_{i\in I}v_i(b_i)+\Phi a_{\mathcal R}+\Phi z(x)$.
Thus the neighbourhood about $y_{q_*}$ obtained there gives
\begin{equation}\label{eq:c-halfcollar}
 \text{for every }y\in t_{\mathrm{fib}}+2\gamma_{\mathrm c}S_0
 \quad\text{there is }x\text{ with }\quad
 \Phi z(x)=y,\qquad \bar c(x)\le B_*/128.
\end{equation}
For each such $y$, Lemma~\ref{c:projection} gives a witness $x$
that mixes the solutions in $\mathcal X$ restricted to $I'$.
It uses zero offset, so $z(x)+h\mathcal C\subseteq\mathcal J$.
We fix one witness $x_{\mathrm{fib}}$ over $t_{\mathrm{fib}}$ and put
$z_0=z(x_{\mathrm{fib}})$.

\paragraph{Congruence and dimension.}
The image lattice $\Gamma'=\Phi\Lambda$ has rank $r$ by
\eqref{eq:c-halfcollar}. The labels on the surviving copies,
including the reserve, generate $\Lambda$, so \eqref{eq:c-labels}
identifies $\Gamma'$ with the lattice generated by the differences
of the sets $L_i$ outside $G_*\cup X_{\mathrm{del}}$. In particular,
$\Gamma'\subseteq\Gamma$.

If the inclusion is strict, the algorithm issues a sublattice
certificate (Definition~\ref{def:proper}). If $\Gamma'=\Gamma$,
then \eqref{eq:c-congruence} and $a_{\mathcal R}\in\Lambda$ give
$t_{\mathrm{fib}}\in\Phi\Lambda$.
Moreover $z_0+(h\mathcal C\cap\ker\Phi)\subseteq\mathcal K$, so the
fibre has its full relative dimension $e-r$.

The algorithm computes the affine lattice by normal forms. If $e=r$, the unique
point is integral. Otherwise Lemma~\ref{f:pointorthin} gives an
integer point in $\mathcal K$ or a nonzero integral functional on
the kernel lattice of width at most $W_{\mathrm{th}}$ on $\mathcal K$
(Section~\ref{sec:f-rank}). Since the kernel lattice is saturated,
the functional extends to an integral row $\psi$ on $\Lambda$.

\begin{lemma}[An integer fibre point gives an improvement]\label{c:success}
An integer point $z\in\mathcal K\cap\Lambda$ gives an actual
improvement for $q_*$, with one kernel option per copy.
\end{lemma}
\begin{proof}
We minimize $\bar c(x)$ subject to $z(x)+\xi=z$ and $\xi\in h\mathcal C$.
The $e$ equality rows and bounded box coordinates give a basic
optimum with at most $e$ fractional copies. Its cost is at most
$B_*/8$ by \eqref{eq:c-fibre}. We round each fractional copy to $b_i$,
which has zero reduced cost and zero label. For the rounded label
sum $z_{\mathrm{rd}}$, the error satisfies
\[
 z_{\mathrm{err}}=z-z_{\mathrm{rd}}
 =\xi+\sum_{i:\,x_i\ \mathrm{fractional}}u_i(x_i)
 \in(h+e)\mathcal C\subseteq2h\mathcal C,
\]
by \eqref{eq:c-labels}, convexity and $e<R\le h$ for large $N$.
It is integral since $z,z_{\mathrm{rd}}\in\Lambda$.
The reserve supplies $a_{\mathcal R}+z_{\mathrm{err}}$ by
\eqref{eq:f-reserve}. With the deleted copies and $G_*$ at their
references, the padded total and reduced cost therefore satisfy
\[
 \sum_{i\in I}v_i(b_i)+\Phi(z+a_{\mathcal R})=y_{q_*},\qquad
 \bar c_{\mathrm{padded}}\le B_*/8+q_{\mathrm{res}}\theta
 \le3B_*/8<B_*
\]
by \eqref{eq:c-slack}. Hence the padded cost is below $\pi y_{q_*}+m+B_*=A_{q_*}$.
The attaining tuple uses $E$ and $G_*$, disjoint from $I'$ and the
reserve. Its choices add exactly $d_{\mathrm{act}}(y_{q_*})$ by
the cost identity of Section~\ref{sec:f-roles}, so the actual cost is
below $A_{q_*}+d_{\mathrm{act}}(y_{q_*})\le\Theta$. The algorithm
checks the decoder and original equality before reporting success.
\end{proof}

\begin{lemma}[The box with zero reduced cost controls the retained domain]\label{c:second}
If Lemma~\ref{f:pointorthin}, applied to $\mathcal K$, returns $\psi$, one can compute a rational
price $\beta$ on the old coordinates such that
\begin{equation}\label{eq:c-shear}
 \bigl|\psi\bigl(u_i(a)-u_i(a')\bigr)-\beta\bigl(v_i(a)-v_i(a')\bigr)\bigr|
 \le W_{\mathrm{th}}/h
\end{equation}
for every pair of options in $L_i$ on each copy $i\in I'$.
On this product the map $u\mapsto(\Phi u,\psi u)$ raises the working
rank by exactly one and preserves the short-sum invariant.
\end{lemma}
\begin{proof}
Minimizing $\psi$ on the fibre gives, by LP duality, a supporting
price $\beta$ at $t_{\mathrm{fib}}$ for
\[
 y\longmapsto\min\{\psi z:z\in\mathcal J,\ \Phi z=y\}.
\]
For $l=\psi-\beta\Phi$ the supporting inequality gives
$\min_{\mathcal J}l=\min_{\mathcal K}l$. On $\mathcal K$ the width
of $l$ is that of $\psi$, since $\Phi$ is constant there. Thus
\begin{equation}\label{eq:c-dualid}
 l(u)-l(v)\le W_{\mathrm{th}}
 \qquad(u\in\mathcal K,\ v\in\mathcal J).
\end{equation}
For every $\xi\in h\mathcal C$ we may take $u=z_0$ and
$v=z_0\pm\xi$ by \eqref{eq:c-halfcollar}. Hence
$h_{\mathcal C}(l)\le W_{\mathrm{th}}/h$. Applying this bound to the
label differences in \eqref{eq:c-labels} proves \eqref{eq:c-shear}.

Before lifting, the algorithm rounds $\beta$ componentwise in the old integer
coordinates to a nearest integer row $n_\beta$ and replaces
$(\psi,\beta)$ by $(\psi-n_\beta\Phi,\beta-n_\beta)$. We keep the same
notation afterwards. This unimodular shear preserves the old coordinates,
the restriction of $\psi$ to $\ker\Phi$, and $l=\psi-\beta\Phi$.
For each vector $\mathbf e_j$ of the lattice basis defining $\mathcal C$ we have
$\mathbf e_j\in\mathcal C$, so the new row satisfies
\[
 |\psi \mathbf e_j|\le h_{\mathcal C}(l)+\tfrac12\|\Phi \mathbf e_j\|_1
 \le W_{\mathrm{th}}/h+\tfrac12\|\Phi \mathbf e_j\|_1 .
\]
Since $\mathbf e_j\in\mathcal C$, Lemma~\ref{f:chart} gives
$\|\Phi\mathbf e_j\|_1\le2F(e)\max_{i,a}\|v_i(a)-v_i(b_i)\|_1$. Thus short
old columns give $O_{d,\sigma}(\log N)$-bit integer entries in the new row.

The copies of $I'$ are exactly those left by the successful
reserve attempt. Their labelled differences generate $\Lambda$ by
Theorem~\ref{f:reserve}, so they span $\Lambda\otimes\R$. Since $\psi$ is nonzero on $\ker \Phi$, the map
$u\mapsto(\Phi u,\psi u)$ has rank $r+1$ on that product. It is an integer
linear map, so equal label sums of at most $h$ differences give equal
lifted sums. Conversely, equal lifted sums have equal old components,
hence equal label sums by Lemma~\ref{f:chart}.
\end{proof}

\begin{definition}[Sublattice restriction]\label{def:proper}
A source issues a \emph{sublattice certificate} when
$\Gamma'=\Phi\Lambda$ is a proper full-rank sublattice of $\Gamma$.
It requests transfer of $G_*\cup X_{\mathrm{del}}$ to $E$ and
installs a descriptor with price $\pi_s$, references $b_i$ on
surviving copies, allowance $B_*$ and counter $j+1$ for the next
pass. The proper inclusion $\Gamma'\subsetneq\Gamma$ justifies
this increment (Lemma~\ref{c:schedule}).
\end{definition}

\subsection{A common thin strip for all records sharing a lift}\label{sec:c-graphstrip}
We show that the thin direction of Lemma~\ref{c:second} confines every
capped record of the lift, together with its clipped displacement
body, to one strip of width $L_{\mathrm{lift}}=O_{d,\sigma}(1)$ in the new coordinate
(Lemma~\ref{c:strip}). The strip bounds the children's arrays in
Proposition~\ref{c:grapharrays}.

When the fibre test returns a thin direction, the algorithm lifts precisely the
product $(L_i)_{i\in I'}$ used in \eqref{eq:c-fibre}. By Lemma~\ref{c:second}
its rank becomes $r+1$. The lift leaves the phase with its own
table-only set $E_t\cup Z$ from \eqref{eq:c-liftcopies}, keeping all
kernel options on $Z$. The end-of-pass transfers in the
parent phase do not affect the lift.

\emph{The source cap on the lifted product.}
For old outside total $y=y_{\mathrm{dep}}+\sum_{i\in I'}v_i(b_i)$,
we impose the cap
\begin{equation}\label{eq:c-sourcecap}
 A'\le\pi y+\sum_{i\in I'}m_i+B_*.
\end{equation}
The budget $A'$ at every lifted target with old total $y$ is the
smaller of this cap and $A_{\mathrm{root}}(y;E_t\cup Z)$.
This scan needs no exact cost table.

Suppose the tracked assignment with selected options $s_i$ passes
the count test and gives a LARGE record $q$ after the reset.
Its exception set $G$ may differ from $G_*$, and its exceptions on
the lift are
\begin{equation}\label{eq:c-liftexceptions}
 G^+=(G\cap I')\cup F,\qquad
 F=\{i\in I'\setminus G:s_i\notin L_i\}.
\end{equation}
On $G^+$ the LP uses $b_i\in L_i$, of zero label and zero source
reduced cost. Each of these copies retains its actual kernel
choice $s_i$ and counts once toward $K$, even if marked or if
$s_i=b_i$. Copies in $E_t\cup Z$ contribute no count.
By \eqref{eq:c-paddingloss},
\[
 \sum_{i\in I'\setminus G^+}\bar c_i(s_i)
 \le\sum_{i\in I\setminus G}\bar c_i(s_i)<B_q\le B_* .
\]
Thus the padding satisfies the source cap strictly. Each $i\in F$
costs more than $\theta\ge 3B_*/(2\tau)$ in the second sum,
so $|F|<2\tau/3$.
Only $F$ adds exceptions, so the path bound of
Proposition~\ref{prop:horizon} gives $|G^+|\le K$.
The surviving old exceptions still satisfy \eqref{eq:c-passingweight},
and by \eqref{eq:s-birthslack} the set $F$ adds at most
$|F|/T_{\mathrm{norm}}\le\gamma_{\mathrm c}/8$ to each root
correction. Section~\ref{s:root} therefore preserves the root
window and strict root bound. Thus the integral padding on $I'$
passes \eqref{eq:g-affine} on the lifted product and costs less
than $A'$.

\emph{Comparing totals on the same copies.}
For a fractional solution $\hat x$ on $(L_i)_{i\in I'}$ put
$z=z(\hat x)$ and $\bar y(\hat x)=w_0(E_t\cup Z)+\sum_{i\in I'}v_i(\hat x_i)$.
Let $\bar y_b=\bar y_b(E_t\cup Z)$ be the normalized total of the
references on $I'$. By \eqref{eq:c-labels} the lifted coordinates are
\[
 y_{\mathrm{dep}}=\Phi z=\bar y(\hat x)-\bar y_b,\qquad
 z_{\mathrm{new}}=\psi z.
\]
We show that the tracked padding, the optimal solutions at clipped
endpoints and the reference assignment on $I'$ all satisfy
\begin{equation}\label{eq:c-patchwindow}
 \Phi z-t_{\mathrm{fib}}\in32S_0,\qquad \bar c(\hat x)\le2B_*.
\end{equation}

\emph{Clipped endpoints.}
The clipped displacements lie in the symmetric displacement body
$Q_{\mathrm{lift}}$ of the lifted record, since
$S_{\mathrm{lift}}\subseteq Q_{\mathrm{lift}}$ by \eqref{eq:g-record}.
So at opposite endpoints the optimal costs sum to at most $2A'$ and
the old totals sum to $2y$. Thus \eqref{eq:c-sourcecap} bounds the
combined reduced cost by $2B_*$, and each reduced cost is nonnegative.
This bound applies to every such record, whether or not it comes
from an assignment. For the tracked padding the reduced cost is
already below $B_*$.

By \eqref{eq:s-allowance} and \eqref{eq:g-window}, normalized centres
lie in $y_0+3S_0$ and the old projections of symmetric
displacements lie in $8Q_0$. We use the fixed embedding
into the root coordinates if the span has shrunk. For the lifted
product $P_{\mathrm{lift}}$ the clip uses $b_i$ and the same scale $T$
in \eqref{eq:anchorclip}. Each lifted pair difference projects to an
old pair difference in $D\subseteq\widehat D$, so the clipped
displacement body $S_{\mathrm{lift}}$ satisfies
\[
 \operatorname{proj}_{\mathrm{old}} S_{\mathrm{lift}}
 \subseteq 8Q_0\cap 2TD\subseteq 8S_0.
\]
Thus $\bar y(\hat x)\in y_0+11S_0$ at centres and clipped endpoints.

\emph{The seed and the fibre witness.}
The references on $I'$ give the traversal seed $z=0$ of
Section~\ref{sec:traversal} and have zero reduced cost.
Since $|Z|\le T$ by Proposition~\ref{prop:horizon}, \eqref{eq:c-seed}
with $Y=Z$ puts both $\bar y_b$ and every $\bar y(x|_{I'})$ for
$x\in\mathcal X$ in $y_0+16S_0$. By convexity this also holds for
$\bar y(x_{\mathrm{fib}})$, since the witness in \eqref{eq:c-halfcollar}
mixes these same restricted solutions. All these totals use the
same offset $w_0(E_t\cup Z)$. Thus at the seed, the centres and the
clipped endpoints,
\[
 \Phi z-t_{\mathrm{fib}}=\Phi(z-z_0)
 =\bar y(\hat x)-\bar y(x_{\mathrm{fib}})\in32S_0 .
\]
This proves \eqref{eq:c-patchwindow} independently of the exception set.

\begin{lemma}[One strip for the lifted records and the seed]\label{c:strip}
Put $\vartheta=\gamma_{\mathrm c}/16$. The lifted totals
$(\Phi z,\psi z)$ of all fractional solutions on $(L_i)_{i\in I'}$
satisfying \eqref{eq:c-patchwindow} lie in the strip
\begin{equation}\label{eq:c-strip}
 |z_{\mathrm{new}}-\beta y_{\mathrm{dep}}|\le(1+1/\vartheta)W_{\mathrm{th}}
 \qquad\text{of width}\quad L_{\mathrm{lift}}=2(1+1/\vartheta)W_{\mathrm{th}}.
\end{equation}
In particular, the strip contains the seed and all clipped endpoints
of every lifted record satisfying the source and root caps and
the root window.
\end{lemma}
\begin{proof}
Take any two such sums $z,\tilde z$. Since $32\vartheta=2\gamma_{\mathrm c}$,
\eqref{eq:c-patchwindow} and \eqref{eq:c-halfcollar} give a sum $z'=z(x')$ with
\[
 \Phi z'=t_{\mathrm{fib}}-\vartheta(\Phi z-t_{\mathrm{fib}}),\qquad
 \bar c(x')\le B_*/128 .
\]
We use the same correction for both sums and form
\[
 u=\frac{\vartheta z+z'}{1+\vartheta},\qquad
 v=\frac{\vartheta\tilde z+z'}{1+\vartheta}.
\]
Both mixtures belong to $\mathcal J$ with zero offset, since each costs
at most $(2\vartheta+1/128)B_* /(1+\vartheta)<B_*/8$ for $\vartheta<1/64$.
By construction $\Phi u=t_{\mathrm{fib}}$, so $u\in\mathcal K$.
The correction cancels in \eqref{eq:c-dualid}, giving
\[
 \frac{\vartheta}{1+\vartheta}\bigl(l(z)-l(\tilde z)\bigr)
 =l(u)-l(v)\le W_{\mathrm{th}}.
\]
We apply this inequality to $(z,0)$ and $(0,z)$, choosing the correction
for the first sum in each pair. Since $l(0)=0$ and
$l(z)=z_{\mathrm{new}}-\beta y_{\mathrm{dep}}$, this gives
\eqref{eq:c-strip}.
\end{proof}

\begin{proposition}[Three outcomes of local completion]\label{c:alternatives}
Suppose the source has at least one LARGE candidate after the reset
and $q_*$ maximizes $B_q$ among these candidates. Under the root
and reference invariants and the scale bounds above, local completion
gives one of the following outcomes.
\begin{enumerate}
\item An improvement in the original objective.
\item A sublattice certificate requesting transfer of $G_*$ and
$X_{\mathrm{del}}$ to $E$.
\item A coordinate lift of rank $r+1$ on $(L_i)_{i\in I'}$ with the
strip \eqref{eq:c-strip} for all capped records passing the root window.
\end{enumerate}
Suppose the tracked assignment at an incoming record in this group
satisfies \eqref{eq:c-ordinary} on every ordinary copy, passes the
count test and has a LARGE record after the reset of
Lemma~\ref{s:reset}. The last two outcomes both preserve that assignment.
Section~\ref{sec:parameters} bounds the number of ordinary copies that
the restriction or the lift makes exceptional. All sumset-reducing
deletions take place at the same source without restarting the pass.
\end{proposition}
\begin{proof}
By Lemma~\ref{c:projection} and Proposition~\ref{f:bad}, the reserve
procedure succeeds with a full-rank image as shown in
Section~\ref{sec:c-archive}. A proper image gives the second outcome.
Otherwise the affine lattice condition holds and Lemma~\ref{f:pointorthin} applied to $\mathcal K$ gives
either Lemma~\ref{c:success} or Lemmas~\ref{c:second} and~\ref{c:strip}.
For any such assignment the reset record $q$ is a candidate, so
\eqref{eq:c-paddingloss} bounds its padded reduced cost strictly
by $B_q\le B_*$ before any transfer. For the second outcome,
Section~\ref{s:native} uses this bound after transfer. For the third
it gives \eqref{eq:c-sourcecap} as proved above.
\end{proof}

\subsection{Total array size after a coordinate lift}\label{sec:c-grapharrays}
For a single lift we bound the total array size of all its children
by a constant times the parent array size. Proposition~\ref{prop:moments}
sums this bound over the lifts of the phase.

All records sharing a lift have one product $P_{\mathrm{lift}}$,
one LP value function $f_{\mathrm{lift}}$ and one clip
$T\widehat D_{\mathrm{lift}}$. Each lifted target has one budget.
We pack all positive records together by Theorem~\ref{g:packing},
keeping distinct levels over the same old projection separate.

\begin{proposition}[Total size of the prepared arrays after a lift]\label{c:grapharrays}
For a single lift certificate with its fixed set $E=E_t\cup Z$,
\[
 \sum_Q W_Q\le A_{\mathrm{lift}}W_0,\qquad
 A_{\mathrm{lift}}=A_{\mathrm{trim}}(1+\lfloor L_{\mathrm{lift}}\rfloor)
 =O_{d,\sigma}(1).
\]
\end{proposition}
\begin{proof}
We use the common affine lattice of $P_{\mathrm{lift}}$ in the
original lifted coordinates, before restricting to a smaller span.
For the child $Q$ at anchor $q$,
\eqref{eq:g-private} gives $W_Q\le A_{\mathrm{trim}}N_q$.
The private body lies in $y_q+S_{\mathrm{lift}}(q)$, so every point
of it satisfies \eqref{eq:c-strip} by Lemma~\ref{c:strip}. For a point
$x$ of this body, its normalized old total is
\[
 \bar y(x)=w_0(E)+\sum_{i\in I'}v_i(b_i)+\operatorname{proj}_{\mathrm{old}}x
 \in y_0+11S_0
\]
by the clipped projection bound in Section~\ref{sec:c-graphstrip}.
Each lifted option set contains the zero departure at $b_i$.
Thus for a lattice point $x$ counted by $N_q$,
$\operatorname{proj}_{\mathrm{old}}x\in\Lambda_{\mathrm{ph}}$
by \eqref{eq:c-labels}. By \eqref{eq:g-integral},
\[
 \bar y(x)-y_0=\operatorname{proj}_{\mathrm{old}}x+
 \sum_{i\in I'}\bigl(v_i(b_i)-v_i(r_i^0)\bigr)\in\Lambda_{\mathrm{ph}},
\]
since both references are post-trim options. Hence the $N_q$ lattice
points project after normalization into
$(y_0+11S_0)\cap(y_0+\Lambda_{\mathrm{ph}})$.

By \eqref{eq:g-W0} there are at most $W_0$ old projections. For each
fixed projection, subtracting $\beta y_{\mathrm{dep}}$ shifts all
integer levels by the same amount, so at most
$1+\lfloor L_{\mathrm{lift}}\rfloor$ levels lie in the strip
\eqref{eq:c-strip}. By Theorem~\ref{g:packing} the private bodies
are disjoint, so
\[
 \sum_Q W_Q\le A_{\mathrm{trim}}\sum_q N_q
 \le A_{\mathrm{trim}}(1+\lfloor L_{\mathrm{lift}}\rfloor)W_0.
\]
The factor $A_{\mathrm{trim}}$ depends only on $R$ by
\eqref{eq:g-atrim}, and the width in \eqref{eq:c-strip}
depends only on $d,\sigma$.
\end{proof}

At each lift we sweep over the old phase array and enumerate the integer
levels in the strip (Section~\ref{s:terminal}). Section~\ref{sec:ledger}
charges this sweep, the exact original-cost LPs and the processing of
the explicit option sets to the parent phase.

\subsection{Restriction counters and cheap differences}\label{sec:c-canonical}
Each descriptor counts the restrictions leading to it, and as the
count increases we use a smaller fraction of the allowance to
certify progress. For a price $\pi$ and $t\ge0$ define
\[
 L_{P,\pi}(t)=\lat\{v_i(a)-v_i(a'):\bar c_i^{\pi}(a),\bar c_i^{\pi}(a')\le t\}.
\]
Equivalently, the generators may be taken as displacements from any
minimizing references to options of reduced cost at most $t$, since the references have zero
reduced cost at $\pi$.

The phase lattice $\Lambda_{\mathrm{ph}}$ stays fixed as $E$ grows.
For every lattice $H$ of rank $r$ generated by a subset of the
phase differences we have
\begin{equation}\label{eq:c-index}
 [\Lambda_{\mathrm{ph}}:H]\le d!(2N)^d<2^J ,
\end{equation}
where $J$ is the least integer at least $4R$ satisfying the strict
inequality, so $J=O_{d,\sigma}(\ell)$. Indeed, the post-trim
product $P^1$ is a restriction of the preceding full product, so its
difference set has $\Psi\le d!(2N)^d$ by
Proposition~\ref{f:rankledger}(ii) and Lemma~\ref{f:mass}.
Then \eqref{eq:f-index} gives the index bound.
For $B>0$ set
\begin{equation}\label{eq:c-threshold}
 \theta_k(B)=\left(2-\frac{k}{2J}\right)\frac B\tau
 \quad(0\le k\le J),\qquad \xi_{\mathrm s}=\frac1{2048J}.
\end{equation}

\begin{definition}[Descriptor]\label{c:canonical}
A descriptor $a$ fixes a price $\pi_a$, minimizing references $b_i^a$
on the surviving copies, an allowance $B_a>0$ and a counter $j_a$.
The counter starts at zero, stays fixed on an old continuation and
increases by one on a sublattice restriction. Lemma~\ref{c:schedule}
shows that $j_a<J$. The incoming scan imposes
$A_q\le\pi_a y_q+m_P(\pi_a)+B_a$. Call $a$ \emph{active} in this
pass if the scan gives at least one LARGE record.
\end{definition}

At each incoming scan the proof ensures that every ordinary
choice $s_i$ of the tracked assignment satisfies
\begin{equation}\label{eq:c-ordinary}
 \bar c_i^{\pi_a}(s_i)\le\theta_J(B_a)=3B_a/(2\tau).
\end{equation}
This cutoff is independent of $j_a$ and governs only the padding in
the proof (Section~\ref{s:native}). The LPs and incoming scan use
the full product $P$.

\subsection{Grouping LARGE records into sources}\label{sec:c-overlap}
We now group the LARGE records of a pass into sources and bound the
number of sources independently of the cap histories.
Before grouping, each record is classified under its own cap, so a
SMALL record stays separate even if a larger cap at the same target
gives a LARGE record. Each group of LARGE records will then use one
lattice computed at the source price.

\begin{proposition}[The number of LARGE sources is independent of cap histories]\label{c:sources}
Fix one table-only set, as in every pass of Section~\ref{s:passes}, after
classification. Normalize centres by the root references,
$\bar y_q=y_q+w_0(E)$. By \eqref{eq:g-window} they lie in
$y_0+3S_0$.
In positive phase rank $r$, use the $2$-barycentric spanner
$z_1,\ldots,z_r$ of the section $S_0$ in the post-trim span
$\mathcal V$ from Section~\ref{sec:g-arrays}. With its coordinate
functionals $\lambda_k$, put $t_k(q)=\lambda_k(\bar y_q-y_0)$.
Divide $[-6,6]$ from left to right into intervals of length
$\xi_{\mathrm s}\delta/r$, shortening the last one if necessary.
Assign a shared endpoint to the interval on its right. The last
interval is closed, so it contains $6$.
Group the LARGE records by the resulting cell of $(t_k(q))_k$ and by
their counter $j$. Choose any member of each nonempty group as
its source $s$. Before any reference change, every member $q$ satisfies
\[
 y_s-y_q\in\xi_{\mathrm s}\delta S_0
 \subseteq\xi_{\mathrm s}Q_q\cap(\gamma_{\mathrm c}/2)S_0.
\]
The number $M_{\mathrm{src}}$ of sources satisfies
\begin{equation}\label{eq:c-sourcecount}
 M_{\mathrm{src}}=O\bigl(J(1+r/(\xi_{\mathrm s}\delta))^r\bigr)
 =O_{d,\sigma}(\ell^{r+1}).
\end{equation}
\end{proposition}
\begin{proof}
Since $h_{S_0}(\lambda_k)\le2$, we have $|t_k(q)|\le6$.
Within one cell $\sum_k|t_k(s)-t_k(q)|\le\xi_{\mathrm s}\delta$.
The common offset cancels, so symmetry and convexity of $S_0$ give
\[
 y_s-y_q=\bar y_s-\bar y_q=\sum_k(t_k(s)-t_k(q))z_k
 \in\xi_{\mathrm s}\delta S_0.
\]
Now $\delta S_0\subseteq Q_q$ since $q$ is LARGE, and $J\ge4R$ gives
$\xi_{\mathrm s}\delta=\delta/(2048J)\le\gamma_{\mathrm c}/2$.
Each coordinate has $O(1+r/(\xi_{\mathrm s}\delta))$ intervals, and
since $\delta$ is fixed and $\xi_{\mathrm s}^{-1}=2048J=O(\ell)$,
counting cells across the $J$ counter values gives \eqref{eq:c-sourcecount}.
\end{proof}

\paragraph{One lattice per source.}
Fix $\pi_s\in\partial f_P(y_s)$ as in Section~\ref{sec:c-records}
and write $a(q)$ for the descriptor of an incoming record $q$. Over
the group we take the two maxima
\[
 \widehat B=\max_q B_{a(q)},\qquad B_0=\max_q B_{s,q},
 \qquad B_{s,q}=A_q-\pi_s y_q-m_P(\pi_s).
\]
The largest descriptor allowance $\widehat B$ sets the threshold for
the source lattice. The largest actual budget $B_0$ at $\pi_s$ sets
the source cap. We choose a descriptor $a_{\max}$ attaining $\widehat B$
and put
\begin{equation}\label{eq:c-midpoint}
 t_s=\tfrac12\bigl(\theta_{j+1}(\widehat B)+\theta_j(\widehat B)\bigr),
 \qquad \Gamma=L_{P,\pi_s}(t_s).
\end{equation}

\begin{lemma}[Cheap differences at a source]\label{c:sourcecert}
For each incoming member, every ordinary choice $s_i$ satisfying
\eqref{eq:c-ordinary} has $v_i(s_i)-v_i(b_i)\in\Gamma$ for the
source reference $b_i$. Moreover,
\begin{equation}\label{eq:c-inclusions}
 L_{P,\pi_s}(\theta_{j+1}(B_0))\subseteq\Gamma
 \subseteq L_{P,\pi_{a_{\max}}}(\theta_j(\widehat B)).
\end{equation}
\end{lemma}
\begin{proof}
For each member $q$ with descriptor $a$ we have
$M_P(y_q)<A_q\le\pi_a y_q+m_P(\pi_a)+B_a$ and
$y_s-y_q\in(\xi_{\mathrm s}/2)C_v$ by Proposition~\ref{c:sources}
and \eqref{eq:g-directions}. By Lemma~\ref{g:halfbody} each reduced
cost changes by less than $B_a/(4J\tau)$ when we switch to $\pi_s$,
and this change is at most half the gap between the two thresholds in
\eqref{eq:c-midpoint}. Hence on every copy
\[
 \{\bar c_i^{\pi_a}\le\theta_J(B_a)\}
 \subseteq\{\bar c_i^{\pi_s}\le t_s\}
 \subseteq\{\bar c_i^{\pi_{a_{\max}}}\le\theta_j(\widehat B)\}.
\]
The first inclusion uses $\theta_J(B_a)\le\theta_{j+1}(\widehat B)$.
For the second we apply the same comparison to a member with descriptor
$a_{\max}$. The middle set contains $b_i$, which gives the claimed
congruence, and taking differences gives the right inclusion in
\eqref{eq:c-inclusions}.

For the left inclusion we use
$m_P(\pi_s)=f_P(y_s)-\pi_s y_s\ge m_P(\pi_a)+(\pi_a-\pi_s)y_s$.
The descriptor cap and \eqref{eq:g-pricevar} give
\[
 B_{s,q}\le B_a+(\pi_s-\pi_a)(y_s-y_q)
 \le B_a+\tfrac12\xi_{\mathrm s}h_{C_v}(\pi_s-\pi_a)
 \le(1+2\xi_{\mathrm s})B_a .
\]
Thus $B_0\le(1+2\xi_{\mathrm s})\widehat B$, and
$\theta_{j+1}(B_0)\le\theta_{j+1}(\widehat B)+4\xi_{\mathrm s}\widehat B/\tau
<t_s$ since $4\xi_{\mathrm s}<1/(4J)$.
\end{proof}

\addtocontents{toc}{\protect\newpage}
\section{Processing records within a phase}\label{sec:scheduler}
This section specifies how the records of a phase are processed,
one pass at a time. Throughout we follow one improving assignment
from the start of a phase, and the argument must allow its exception
set to change, even when the table supplies a cheaper witness with a
different exception set. Sections~\ref{s:root}--\ref{s:native}
establish what survives a change of references or an enlargement
of $E$, and Section~\ref{s:passes} uses these facts to specify one pass.

\subsection{Copy roles and when to use an exact table}\label{s:roles}
We first fix the roles that copies play in a tracked assignment and
the two places where the algorithm consults an exact table.
Fix a phase after trimming. In each pass $P$ is the full post-trim
product on the copies outside $E$, and we use the roles of
Section~\ref{sec:f-roles}. Once a copy becomes exceptional in a
tracked assignment, it stays exceptional until it enters $E$.

To follow an assignment through a scan, we need its integral padding
to pass the window and affine tests and to cost strictly less than
the budget at its own target. This gives a positive record, since the
LP can use that padding. The algorithm itself scans all targets
satisfying the current tests, including targets for which no
assignment exists.

Only two steps use an exact cost table. At a marked source the table
supplies a budget and a joint witness for local completion, while at
rank zero it decides the phase directly. In both cases the choices
on $E$ are actual kernel options, and the offset $w_0(E)$ used in the
geometry depends only on $E$ and the fixed root optimum.

\subsection{Preserving the root window and cap as the table-only set grows}\label{s:root}
We prove that the root invariant of Definition~\ref{def:rootinv}
survives each change of references and each enlargement of $E$.
The margins are given in \eqref{eq:s-margins} and the cost budget
in \eqref{eq:s-allowance}, while the body bound follows from
\eqref{eq:g-window}.

We evaluate the root cap in the pretrim coordinates using the
offset in \eqref{eq:g-integral}. By Section~\ref{sec:g-arrays},
$\bar y-y_0\in\Lambda_{\mathrm{ph}}\subseteq\mathcal V$ for each
admissible target, so in \eqref{eq:g-entry} only the two sums over $G$
remain to be bounded. Both vanish at entry. At each passing reset
the tracked assignment satisfies the count test of
Definition~\ref{def:hit}, so \eqref{eq:c-displacementweight} and
\eqref{eq:c-passingweight} bound each of
$\sum_{i\in G}\rho_i(b_i)$ and $\sum_{i\in G}\bar c_i^0(b_i)/g_0$
by $\gamma_{\mathrm c}/8$.

Before the next passing reset there is at most one batch of new
exceptions, which arises when the current reset leads to a restriction
(Section~\ref{s:native}) or a lift \eqref{eq:c-liftexceptions}.
Either batch has fewer than $2\tau/3$ copies. Failed count tests
keep the surviving references, and transfers to $E$ only remove
terms, even after an exit. By \eqref{eq:g-trim} each new term is
at most $1/T_{\mathrm{norm}}$, so the increase in either sum is at most
\begin{equation}\label{eq:s-birthslack}
 \tau/T_{\mathrm{norm}}=\tau\nu_0/2\le\gamma_{\mathrm c}/8.
\end{equation}
Both sums therefore stay at most $\gamma_{\mathrm c}/4$.
The entry spanner bounds the displacement in the pretrim clipped
body. As a sum of post-trim differences it lies in the
phase span, so it belongs to $(\gamma_{\mathrm c}/4)S_0$ there. Since
$\gamma_{\mathrm c}<1$, \eqref{eq:g-entry} gives the radius and
normalized cost bounds
\begin{equation}\label{eq:s-margins}
 \tfrac52+\gamma_{\mathrm c}/4<3,\qquad \tfrac32+\gamma_{\mathrm c}/4<2.
\end{equation}
Thus the tracked padding stays in the root window $3S_0$ and below
the root allowance $2g_0$.

\begin{samepage}
\paragraph{Budgets for the four scans.}
Require $\bar y-y_0\in3S_0$ and abbreviate the cap in
\eqref{eq:g-rootinv} by $A_{\mathrm{root}}=A_{\mathrm{root}}(y;E)$.
At a lift $y$ is the old outside total on $I'$. Each scan uses the
following budget at each target, and a lift tests each lifted level
separately.
{\small
\begin{equation}\label{eq:s-allowance}
\renewcommand{\arraystretch}{1.15}
\begin{array}{@{}lll@{}}
\toprule
\text{Scan} & A(y) & \text{Justification}\\
\midrule
\text{Descriptor }a & \min\{A_{\mathrm{root}},\,\pi_a y+m_P(\pi_a)+B_a\} & \text{Lemma~\ref{s:fixedcap}}\\
\text{Marked source} & \min\{A_{\mathrm{root}},\,\pi_s y+m_P(\pi_s)+B_0,\,\Theta-d_{\mathrm{act}}(y)\} & \text{Lemma~\ref{s:reset}}\\
\text{Lift} & \min\{A_{\mathrm{root}},\,\pi_s y+\sum_{i\in I'}m_i+B_*\} & \eqref{eq:c-sourcecap}\\
\text{Terminal transfer} & \min\{A_{\mathrm{root}},\,M_{P_*}(y)\} & \text{Lemma~\ref{g:terminal}}\\
\bottomrule
\end{array}
\end{equation}
}
\end{samepage}

At a marked source we also require \eqref{eq:c-congruence} and a
finite table entry. Every record satisfies the root invariant, so
\eqref{eq:g-window} bounds its displacement bodies in the phase
coordinates. At a lift these bounds apply after projection onto the
old phase coordinates (Section~\ref{sec:c-graphstrip}), and for each
fixed projection Lemma~\ref{c:strip} bounds the new coordinate.
The fixed margins used in Section~\ref{sec:c-protect} thus hold
before each update.

\subsection{The defining cap and the change of price}\label{s:fixedcap-sec}
This subsection shows that a descriptor's own cap survives the growth
of $E$ and that a reset at a source still represents the tracked
assignment. A descriptor $a$ keeps its price $\pi_a$, its minimizing
references on the surviving copies, its counter and its allowance
$B_a$ from pass to pass. Its defining cap at $y$ is
$\pi_a y+m_P(\pi_a)+B_a$, and as $E$ grows the sum of minima changes
only by deletion.

At entry take $j_a=0$, $\pi_a=\pi_0$, $b_i^a=r_i^0$ outside $E$
and $B_a=2g_0$. Each $r_i^0$ survives trimming, so the defining cap
equals the root cap. Since $T_{\mathrm{norm}}\ge\tau$, every
retained option has reduced cost at most
$g_0/T_{\mathrm{norm}}<\theta_J(B_a)$ by \eqref{eq:g-trim}, and hence
\eqref{eq:c-ordinary} holds at entry.

\begin{lemma}[Fixed-price bound]\label{s:fixedcap}
If the padded reduced cost at the defining price is below $B_a$
when a descriptor is installed, it stays below $B_a$ on that
descriptor as copies enter $E$ or become exceptional.
\end{lemma}
\begin{proof}
By Section~\ref{sec:c-records} the padded reduced cost is the sum
over ordinary copies, since the references minimize at $\pi_a$.
Moving a copy into $E$ or making it exceptional deletes a
nonnegative term and leaves the other terms unchanged.
\end{proof}

\paragraph{Changing the references.}
Take the lattice $\Gamma$ of \eqref{eq:c-midpoint} and the
incoming maximum $B_0$ of Section~\ref{sec:c-overlap}. With $E$
fixed, mark copies as in Definition~\ref{def:hit}. For passing
representations we replace the references by $b_i$ from the source
optimum and impose the source cap
\begin{equation}\label{eq:s-sourcecap0}
 A'\le\pi_sy'+m_P(\pi_s)+B_0 .
\end{equation}

\begin{lemma}[Reset at a source]\label{s:reset}
Suppose an incoming record at this source represents the tracked
assignment with \eqref{eq:c-ordinary} on all ordinary copies and its
exception set passes the count test. Then the marked scan
represents the assignment at its new padded target. If the new
record $q$ is LARGE, it is a candidate with $0<B_q\le B_*\le B_0$.
\end{lemma}
\begin{proof}
Let $q_{\mathrm{in}}$ be the incoming record. The old padding has
reduced cost below $B_{s,q_{\mathrm{in}}}$ at $\pi_s$, and replacing
a reference on $G$ by a minimizer removes its nonnegative reduced
cost. Since $B_{s,q_{\mathrm{in}}}\le B_0$, the new padding $\hat x'$
therefore satisfies the source cap strictly. Section~\ref{s:root}
gives the root window and strict root bound.

Write $a_i$ for the actual choices and $y'=v(\hat x')$.
The choices on $E$ and $G$ satisfy both counts by the passing test and
Proposition~\ref{prop:horizon}, and with the new references they match
$k(y')$ by \eqref{eq:f-matching}. The cost identity of
Section~\ref{sec:f-roles} therefore gives
\[
 c(\hat x')+d_{\mathrm{act}}(y')\le \sum_i c_i(a_i)<\Theta .
\]
This proves the residual bound at the new target even if a different
exception set attains the minimum.

At fixed $E,G$ only the references on $G$ move the target.
In the entry spanner, the sum of their old norms is at most
$\gamma_{\mathrm c}/4$ by Section~\ref{s:root}, including all later
exceptions, and the new sum is at most $\gamma_{\mathrm c}/8$ by
\eqref{eq:c-passingweight}. The shift lies in the phase span, so
it belongs to $(\gamma_{\mathrm c}/2)S_0$. Since
Proposition~\ref{c:sources} places the old target in
$y_s+(\gamma_{\mathrm c}/2)S_0$, this gives the new source window.

Finally, Lemma~\ref{c:sourcecert} gives
$v_i(a_i)-v_i(b_i)\in\Gamma$ outside $E\cup G$, while on $G$ the new
padding already uses $b_i$. Summing gives \eqref{eq:c-congruence}
at $y'$, so the marked scan includes the new target. If the new
record is LARGE, it enters the maximization of $B_q$, and
\eqref{eq:s-sourcecap0} bounds every candidate by $B_0$.
\end{proof}

\subsection{Preserving ordinary choices and bounding the counter}\label{s:native}
Here we show that the tracked padding keeps its ordinary choices
cheap on whichever branch carries it, and that the counter of every
descriptor stays below $J$.

\paragraph{Padding before the next scan.}
On an old continuation, deletion preserves both \eqref{eq:c-ordinary}
and the strict defining bound of Lemma~\ref{s:fixedcap}.
For a proposed restriction we follow a passing assignment whose reset
record $q$ was LARGE. Its references on $G$ are now the source
minimizers $b_i$. By \eqref{eq:c-paddingloss} and Lemma~\ref{s:reset}
the ordinary choices have total reduced cost below $B_q\le B_*$ at
$\pi_s$, and this remains true after all transfers to $E$ in the pass.

Write $E_{t+1}$ for the union after these transfers. When installing
the proposal, the proof makes the copies in $F$ exceptional, where
\[
 F=\{i\notin E_{t+1}\cup G:\bar c_i^{\pi_s}(s_i)>\theta_J(B_*)\}.
\]
Each has reduced cost above $3B_*/(2\tau)$, so $|F|<2\tau/3$. We keep
their actual choices and pad with $b_i$, which deletes nonnegative
terms from the reduced cost and gives \eqref{eq:c-ordinary} for the
new descriptor. The cutoff may be lower than the threshold
$\theta_{j+1}(B_*)$ used to construct the cheap sets in
\eqref{eq:c-cheap}, and the algorithm does not need to know $F$.

In both cases the padding is fixed before the next incoming scan,
even if that scan retires the descriptor. It is integral on the
surviving product and hence passes \eqref{eq:g-affine}. The root
window and caps hold by Section~\ref{s:root} and
Lemma~\ref{s:fixedcap}, so \eqref{eq:g-W0} places its normalized
total in the phase array.

\begin{lemma}[Restriction counter]\label{c:schedule}
Every descriptor has $0\le j_a<J$. For the proof define
$H_a(P)=L_{P,\pi_a}(\theta_{j_a}(B_a))$ on the current product.
Whenever $H_a(P)$ has
phase rank $r$, it satisfies
\[
 [\Lambda_{\mathrm{ph}}:H_a(P)]\ge2^{j_a}.
\]
\end{lemma}
\begin{proof}
We induct on passes. The bound holds at entry since $j_a=0$.
On an old continuation the counter stays fixed and deletion can
only remove generators. Hence if the new lattice has full rank, so
did the old one, and the index cannot decrease.

Now consider a restriction from a group of counter $j$. Before
transfers, \eqref{eq:c-inclusions} gives
\[
 \Gamma'\subsetneq\Gamma\subseteq H_{a_{\max}}(P).
\]
The image $\Gamma'$ has rank $r$ by Section~\ref{sec:c-fibre},
so the induction hypothesis applies to the descriptor attaining
$\widehat B$, and the proper inclusion gives
$[\Lambda_{\mathrm{ph}}:\Gamma']\ge2^{j+1}$. Since the image is
generated by phase differences, \eqref{eq:c-index} gives $j+1<J$
already before the transfers.

Write $P'$ for the product after all transfers and $a'$ for the
new descriptor. Since $G_*\cup X_{\mathrm{del}}$ enter $E$, every
surviving copy was labelled in the successful attempt, including
any surviving reserve copy. By \eqref{eq:c-cheap} and \eqref{eq:c-labels},
\[
 H_{a'}(P')=L_{P',\pi_s}(\theta_{j+1}(B_*))\subseteq\Gamma'.
\]
This proves the index bound whenever $H_{a'}(P')$ has full rank.
\end{proof}

The proof uses the largest allowance in the group even if the
tracked assignment comes from another member, and it requires no
nesting of the source lattices on the tracked path.

\subsection{One pass with the table-only set fixed}\label{s:passes}
With these invariants in hand we can specify a single pass, which
classifies the incoming records, processes each source and prepares
the descriptors of the next pass. Start with the
\emph{incoming descriptors} and keep $E_t$ fixed through step~3.
All scans in these steps use the same full product $P$, the root
window, the caps in \eqref{eq:s-allowance} and the affine test
\eqref{eq:g-affine}. We compute $\Lambda_P$ once by Hermite normal
form and reuse the endpoint values \eqref{eq:g-endpoints}.

\begin{enumerate}
\item \emph{Classify incoming records.} For each descriptor scan
the entire phase array, and retire the descriptor if it has no LARGE
record. Only LARGE records go to step~2, while Section~\ref{sec:g-transfer}
covers all SMALL exits, here and in step~3(ii).
\item \emph{Group by source.} Group the LARGE records by grid cell
and counter as in Proposition~\ref{c:sources}. Keep each record
with its descriptor, even for repeated pairs $(y,A)$. Retain every
active descriptor for step~4(b).
\item \emph{Process each source.}
\begin{enumerate}[label=(\roman*)]
\item Choose a supporting price $\pi_s$ at $y_s$ and take $b_i$ from a
basic optimum there. Compute $\widehat B$, $B_0$ and the lattice
$\Gamma$ of \eqref{eq:c-midpoint}. Solve the $2r$ LPs of
Lemma~\ref{c:profiles} and form the marks $\mathcal H$ of
Definition~\ref{def:hit}.
\item Build the marked table with the new references and both
count bounds. Rescan the entire phase array, since the reset can
move the padded target. Require a finite table entry, the source
window $y-y_s\in\gamma_{\mathrm c}S_0$ and the congruence
\eqref{eq:c-congruence}. Keep as candidates only LARGE records
under the marked cap. If none remain, finish this source.
\item Choose $q_*$ maximizing $B_q$ among these candidates and set
$B_*=B_{q_*}$. Use its joint witness on $E_t$ and $G_*$ to run
Proposition~\ref{c:alternatives}, and return any improvement. A lift
leaves the phase with its own table-only set $E_t\cup Z$ of
\eqref{eq:c-liftcopies}. For a proper image keep the proposal
with its price, references, $B_*$, counter $j+1$ and requested transfers.
\end{enumerate}
\item \emph{Prepare the next pass.}
\begin{enumerate}[label=(\alph*)]
\item In the continuing phase transfer all marked copies and those
requested by sublattice certificates (Definition~\ref{def:proper}).
For the set $\mathcal S_{\mathrm{prop}}$ of sources proposing restrictions, set
\[
 E_{t+1}=E_t\cup\bigcup_s\mathcal H_s
 \cup\bigcup_{s\in\mathcal S_{\mathrm{prop}}}
          (G_{*,s}\cup X_{\mathrm{del},s}).
\]
Retain all kernel options on transferred copies. Update the root
offset and discard the source windows.
\item For every active descriptor keep one branch with its old
price, references, allowance and counter, starting from its state
before marking. Do this regardless of the outcome at any source.
\item For each proposed restriction install a separate descriptor
as in Definition~\ref{def:proper}, retaining references only on
the surviving copies.
\end{enumerate}
\end{enumerate}

Step~4(b) is essential even when a source has no candidate.
The marked table considers only choices that pass the count test,
so it cannot tell us whether the tracked assignment fails that test.
All marks enter $E_{t+1}$, and the old branch can therefore proceed
with its surviving references.

Each incoming descriptor has at most one continuation with its old
references, and each source contributes at most one new descriptor.
Stop when no descriptor continues or after the pass limit of
Proposition~\ref{prop:horizon}. The last pass still completes
step~4(a), and its final table-only set is $E_*$.

\subsection{Terminal outputs, rank zero and the recursion}\label{s:terminal}
This subsection describes the two outputs that pass work to child
phases (the terminal transfer and coordinate lifts) and the single
exact test that decides a phase of rank zero.

\emph{Terminal transfer.} At the end of every positive-rank phase
that has found no improvement, scan the full product $P_*$ outside
$E_*$ once with \eqref{eq:g-transfer}, pack all positive records
together and start one child per anchor. Lemma~\ref{g:terminal}
covers all SMALL exits, including those caused by a loss of rank,
and the scan runs whether or not any tracked assignment exited.

\emph{Coordinate lifts.} Process each lift with its own
$E=E_t\cup Z$, lifted product, original-cost LP and clip.
For each normalized target $\bar y$ of the old phase array in the
root window, recover $y=\bar y-w_0(E)$, set
$y_{\mathrm{dep}}=y-\sum_{i\in I'}v_i(b_i)$ and enumerate every
integer $z_{\mathrm{new}}$ in the strip \eqref{eq:c-strip} at this
$y_{\mathrm{dep}}$. The budget is the smaller of the old root cap and
the source cap \eqref{eq:c-sourcecap} at $y$. We check
\eqref{eq:g-affine} and positive LP slack separately at each lifted
target on the common lifted product, and pack the positive records
together once per lift (Proposition~\ref{c:grapharrays}). Later
transfers in the parent phase leave this product and $E$ unchanged.

\emph{Rank zero.} All within-copy working differences vanish and
decode to zero original differences (Section~\ref{sec:f-roles}).
Since, in addition, Section~\ref{sec:kernel} kept only one option per
original column in each group, $P_i^1=\{r_i^0\}$ for every $i\notin E$.
We use the forced references $b_i=r_i^0$, while the table still
allows all kernel options on $E$ and on exceptional copies.
Write $c(b)=\sum_{i\notin E}c_i(b_i)$ and
$y_b=\sum_{i\notin E}v_i(b_i)$. Build one exact table with all
copies in $E$ mandatory, $|G|\le K$ and no marks, and accept precisely if
\[
 c(b)+d_{\mathrm{act}}(y_b)<\Theta .
\]
On acceptance, use the attaining choices on $E$ and $G$ and the
references elsewhere. If the test fails, reject this branch.

The root cost-threshold query starts as in step~1 of
Section~\ref{sec:algorithm} and recursively processes the prepared
phases as above, returning the first improvement.
Proposition~\ref{prop:correct} proves that this finite procedure
covers every kernel improvement, and Section~\ref{sec:ledger} bounds
its running time.

\subsection{Parameters and the maximum number of passes}\label{sec:parameters}
We now fix the constants and scales used above and show that
a polylogarithmic pass limit suffices for every tracked assignment.

\paragraph{New exceptions after entry.}
By Lemma~\ref{c:schedule} a tracked path follows at most $J-1$
restrictions in a phase. Each makes fewer than $2\tau/3$ copies
exceptional (Section~\ref{s:native}), while old continuations add none.
A lift ends the path in the phase and adds fewer than $2\tau/3$
by \eqref{eq:c-liftexceptions}. Thus fewer than $2\tau J/3$
copies become exceptional after entry. The bound for each batch
uses only the strict source budget \eqref{eq:c-paddingloss}, and the
root margins in Section~\ref{s:root} need only one such batch
between passing resets.

\paragraph{Fixed constants.}
Fix $d$ and the target slack $\varepsilon$. Choose a rational
$0<\lambda<\varepsilon$ and then a rational $0<\sigma\le1$ depending
only on $d,\lambda$ such that
\begin{equation}\label{eq:sigma-choice}
 (8d+6)\sigma\le\lambda .
\end{equation}
This fixes the moment $1+\sigma$, the rank bound $R$ of
Proposition~\ref{f:rankledger} and the additive exponent $\alpha$ of
\eqref{eq:f-alpha}. With $\gamma=1/50$ we use the common
$A_{\mathrm{trim}}$ in \eqref{eq:g-atrim}. Choose $m_{\mathrm{sm}}$
as in Section~\ref{sec:g-contraction} and a rational $\delta>0$
satisfying \eqref{eq:g-choices}, so that \eqref{eq:g-smallmoment}
holds at every positive phase rank. Finally put
$\gamma_{\mathrm c}=\delta/(4096R)$.

\paragraph{Scales.}
With $h=\lceil N^\sigma\rceil$ and $\ell=\lceil\log_2 N\rceil$, set
\begin{equation}\label{eq:KT}
 \tau=h\ell^2,\qquad T_{\mathrm{norm}}=h\ell^4,\qquad
 K=h\ell^6,\qquad T=h\ell^{R+14}.
\end{equation}
With $J=O(\ell)$ as in Section~\ref{sec:c-canonical} and
$\nu_0=2/T_{\mathrm{norm}}$ we have
\[
 \nu_0\tau J=\frac{2J}{\ell^2}=O(1/\ell).
\]
By Theorem~\ref{f:reserve} and Proposition~\ref{f:bad},
$q_{\mathrm{res}}=O(h)$ and $|X_{\mathrm{del}}|+q_{\mathrm{res}}
=O(h\ell)=o(\tau)$. Since $T_{\mathrm{norm}}\le K=o(T)$ and
$\gamma_{\mathrm c}$ is fixed, the following bounds hold for
sufficiently large $N$.
\begin{center}\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}l@{\qquad}l@{}}
\toprule
\textbf{Condition} & \textbf{Used in}\\
\midrule
$\tau\ge8q_{\mathrm{res}}$ &
  Reserve repair (Lemma~\ref{c:success})\\
$\nu_0\tau J\le\gamma_{\mathrm c}/8$ &
  Marking \eqref{eq:c-passingweight}, root corrections \eqref{eq:s-birthslack}\\
 & and price variation (Lemma~\ref{g:halfbody})\\
$T>6RT_{\mathrm{norm}}$ &
  Entry trimming (Lemma~\ref{g:trim})\\
$T>32KC_{\mathrm{test}}/\gamma_{\mathrm c}$ &
  Number of marks \eqref{eq:c-markcount}\\
\bottomrule
\end{tabular}
\end{center}
Since $\theta=\theta_{j+1}(B_*)\le2B_*/\tau$, the first bound gives
$q_{\mathrm{res}}\theta\le B_*/4$.
The second gives $T_{\mathrm{norm}}\ge16\tau J/\gamma_{\mathrm c}
\ge16h/\gamma_{\mathrm c}$ for \eqref{eq:c-passingweight} and
$2\tau\nu_0\le\gamma_{\mathrm c}/4$ for \eqref{eq:c-slack}.
For large $N$, $r\nu_0/2\le2\tau\nu_0\le\gamma_{\mathrm c}/4<\delta$,
as needed for rounding in Section~\ref{sec:g-arrays}.
All scales have $O(\ell)$ bits. The structural counts are independent
of the cost precision $b$, which enters the bit costs separately.

\paragraph{Pass limit.}
Stop every branch of a phase after at most
\[
 D_{\mathrm{pass}}=1+J+4K/h=1+J+4\ell^6
\]
passes. The next proposition shows that the limit leaves time for
every tracked improvement and that the clipping scale $T$ covers
every reset.

\begin{proposition}[Number of passes and table-only copies per phase]\label{prop:horizon}
Every tracked representation satisfies $|G|\le K$. Within
$D_{\mathrm{pass}}$ passes the algorithm finds an improvement or
transfers the tracked assignment out of the phase. Each phase adds
$O(h\ell^{R+12})$ copies to $E$. Along every path $|E|+K\le T$, and
each set $Z$ transferred at a lift satisfies $|Z|\le T$.

With $M_{\mathrm{src}}=O(\ell^R)$ bounding the number of sources per
pass, a phase has at most $D_{\mathrm{pass}}M_{\mathrm{src}}$ lifts
and at most $1+D_{\mathrm{pass}}M_{\mathrm{src}}$ descriptors in any
pass. Each phase $P$ uses $\ell^{O(1)}$ scans and exact tables and
processes $\Oh(W_P)$
pairs consisting of a scan and a working target.
\end{proposition}
\begin{proof}
Consider a path up to the first possible violation of $|E|+K\le T$
or of $|G|\le K$ for a tracked representation. All estimates of the
preceding sections apply before that step, and we count the proposed
additions at the step as well.

\emph{Number of phases.}
Each ordinary child satisfies $W_Q\le W_P/4$ by \eqref{eq:g-eta},
even after a rank loss at entry, and a temporary rank drop creates
no edge. Each child of a lift satisfies $W_Q\le A_{\mathrm{lift}}W_P$ by
Proposition~\ref{c:grapharrays}. Thus along any path with $a$ ordinary
edges and $j$ lift edges, Proposition~\ref{f:rankledger} gives
\[
 1\le W_{\mathrm{last}}\le W_{\mathrm{root}}\,4^{-a}
 A_{\mathrm{lift}}^{\,j},\qquad j\le c_{\mathrm{lift}}.
\]
At the initial root $\widehat D\subseteq[-4N,4N]^d$ by \eqref{eq:anchorclip},
and the root array lies in a translate of a dimension-dependent dilate
of $T[-4N,4N]^d$, so $\log W_{\mathrm{root}}=O(\ell)$.
Since $A_{\mathrm{lift}}=O_{d,\sigma}(1)$, the path has
$a+j+1=O(\ell)$ phases.

\emph{Exceptional copies.}
Follow one coherent representation of an improving assignment.
In each phase at most $B_{\mathrm{prep}}=O(T_{\mathrm{norm}})$
copies first become exceptional at entry (Lemma~\ref{g:trim}), and
fewer than $2\tau J/3$ after entry, as shown above.
At a lift the copies in $G\cap I'$ of \eqref{eq:c-liftexceptions}
were already counted, including those marked at the source, and they
remain exceptional at child entry unless transferred to $E$.
Thus the number ever exceptional along this path, including the
proposed additions and copies later transferred to $E$, is at most
$O(\ell)(B_{\mathrm{prep}}+\tau J)=O(h\ell^5)=o(K)$.

\emph{Table-only copies.}
By Proposition~\ref{c:sources} the number of sources per pass is
$O(\ell^{r+1})=O(\ell^R)$ since $r<R$. Each source marks $O(K)$
copies by \eqref{eq:c-markcount}, and a proposed restriction requests
at most $K+\tau$ further copies for the continuing phase. A lift
also takes the reserve into its own table-only set, with
$|Z|\le K+\tau=O(K)=o(T)$ by \eqref{eq:c-liftcopies}.
Including the fractional anchor copies at entry, a phase therefore adds
\[
 O(R+D_{\mathrm{pass}}M_{\mathrm{src}}K)=O(h\ell^{R+12})
\]
copies to $E$. Across the path we obtain
$|E|+K=O(h\ell^{R+13})=o(T)$, which covers the whole reset set.
Hence neither first violation can occur.

\emph{Sufficiency of the pass limit.}
Each pass requiring another scan of the tracked assignment either
follows a proposed restriction or fails the count test. Grouping
preserves the counter of the tracked descriptor, which increases by
one on a restriction and stays fixed after failure. Thus at most
$J-1$ passes can be charged to restrictions by Lemma~\ref{c:schedule},
even if the next scan is inactive. On a failure, more than $h/4$
copies in $G\cap\mathcal H$ enter $E$, and since $E$ only grows, no
copy is charged twice. Fewer than $K$ copies ever become exceptional,
so there are at most $4K/h$ failures.
Thus at most $D_{\mathrm{pass}}-1$ passes can require another
classification of the tracked assignment, and by the last pass it
must reach a successful completion, a lift or an exit covered by
Lemma~\ref{g:terminal}. The algorithm applies the limit to every
descriptor, but only the tracked path needs the progress argument.

\emph{Descriptors and scans.}
There is one initial descriptor, and each descriptor has at most one
continuation with its old references. Each source contributes at most
one new descriptor and at most one lift. Each pass uses one scan per
incoming descriptor and one per source, to which we add one scan per
lift and one terminal scan per positive-rank phase. Only the marked
source scans build exact tables, while a rank-zero phase uses a single
table instead. Thus the numbers of scans and tables per phase are
polylogarithmic.

An ordinary scan visits at most $W_P$ working targets, and a lift visits
at most $W_P$ old projections, each with at most
$1+\lfloor L_{\mathrm{lift}}\rfloor=O_{d,\sigma}(1)$ integer levels
by \eqref{eq:c-strip}. Counting all these targets, including those
with no compatible assignment, gives the claimed $\Oh(W_P)$ pairs.
\end{proof}

\section{The algorithm and its correctness}\label{sec:algcorrect}
We describe a cost-threshold query (Section~\ref{sec:algorithm}) and
prove that if an improving assignment exists, at least one survives every
transformation (Proposition~\ref{prop:correct}), while
Section~\ref{sec:ledger} bounds the running time.

Given an integer threshold $\Theta$, a cost-threshold query must find a
feasible kernel assignment of cost strictly below $\Theta$ or report
that none exists. Index the $p$ kernel options by $j$ and let $c_j$
be their costs. The cost bounds of Sections~\ref{sec:ledger}
and~\ref{sec:conv-work} use thresholds in the range
\begin{equation}\label{eq:query-range}
 -C_{\mathrm{sum}}\le\Theta\le C_{\mathrm{sum}}+1,\qquad
 C_{\mathrm{sum}}=\sum_{j=1}^p |c_j|\le p\,2^b .
\end{equation}
Since every kernel assignment has cost in
$[-C_{\mathrm{sum}},C_{\mathrm{sum}}]$, clamping a threshold to
\eqref{eq:query-range} preserves the set of improvements. The
optimization procedure generates only these $O(b+\log(p+2))$-bit queries.

\subsection{One cost-threshold query, step by step}\label{sec:algorithm}
We collect the procedure of
Sections~\ref{sec:kernel}--\ref{sec:scheduler} into one list of steps,
and Figure~\ref{fig:pipeline} shows the same loop.

The top-level procedure solves \eqref{eq:lp}, lifts the basic solution
by Lemma~\ref{lem:lift} and constructs the kernel by
Lemmas~\ref{lem:kernel} and~\ref{lem:offers}. It optimizes the kernel
using Section~\ref{sec:optimize}, then adds the fixed counts to the
chosen counts on success.

In each query, order integral copies by group, baseline and copy index,
then fractional copies by the greedy filling order. Options follow
input order and constructed objects a fixed order, and remaining ties
are broken by taking the first eligible choice.
\begin{enumerate}
\item Start from the product-LP value at the kernel target
$t_{\mathrm{orig}}$ of \eqref{eq:kernel-target}.
Reject if the LP is infeasible, if its value is at least $\Theta$ or
if the target fails \eqref{eq:g-affine} on the root product.
Use $\Theta$ as the root budget and start with no inherited exceptions.
Retain its decoder to original coordinates (Section~\ref{sec:f-roles})
and its fixed root certificate
(Sections~\ref{sec:g-bodies} and~\ref{sec:g-deviations}).
\item At phase entry, move the root's fractional copies into $E$.
Trim by norm and reduced cost, keeping excluded options available as
exceptional choices (Section~\ref{sec:g-prep}). In rank zero the array
is $\{y_0\}$, and we decide the phase immediately using the exact table
at the entry references (Section~\ref{s:terminal}). In positive
rank, fix the test directions \eqref{eq:g-directions}, list the phase
array (Section~\ref{sec:g-arrays}) and form the initial descriptor of
Section~\ref{s:fixedcap-sec}.
\item Fix $E_t$ and scan the entire array on the full product for
each descriptor. Retire those without LARGE records, and group the
LARGE records by cell and counter (Proposition~\ref{c:sources}).
\item At each source compute the LP solutions, the lattice
\eqref{eq:c-midpoint} and the marks. Build the
marked table with the new references and rescan the array with
the source window, congruence and marked cap
(Section~\ref{sec:c-archive}). Skip sources with no LARGE candidate.
Otherwise maximize $B_q$ over the LARGE candidates and use the
joint witness at $q_*$ in Proposition~\ref{c:alternatives}.
Return a verified improvement, retain a proposed restriction, or
process a lift at its own $E_t\cup Z$ by enumerating the levels
in \eqref{eq:c-strip}.
\item Update $E$ as in step~4(a) of Section~\ref{s:passes}.
Keep the old references and counter on one branch for every active
descriptor, regardless of the source outcomes. Add one descriptor
with counter $j+1$ per restriction from a group of counter $j$.
Repeat from step~3 while a descriptor remains and
the pass limit of Proposition~\ref{prop:horizon} allows.
\item Scan $P_*$ once with the terminal budget \eqref{eq:g-transfer}
to cover SMALL exits from both scans. Pack the positive
records together (Section~\ref{sec:g-transfer}). Recurse on the
resulting children and on the children of each lift
(Section~\ref{sec:c-grapharrays}). Reject if all branches reject.
\end{enumerate}

Before returning an assignment from step~2 or~4, we trace table
predecessors and any reserve witnesses on disjoint copies through the
stored decoders and check one option per kernel copy, the target
$t_{\mathrm{orig}}$ in original coordinates and the kernel threshold
$\Theta$. Verification costs $\Oh_d((p+1)b)$ per success, within the bound
\eqref{eq:strict} of Proposition~\ref{prop:strict}.

\subsection{Correctness of a cost-threshold query}\label{sec:strictcorrect}
The geometric scans can admit targets with no compatible assignment,
and such a target can even become a source or an anchor. Soundness
instead follows from the two exact table tests. For completeness
we fix one improving assignment and follow its padding through the
sources and anchors the algorithm actually chooses.

\begin{proposition}[Correctness of cost-threshold queries]\label{prop:correct}
A cost-threshold query returns an actual kernel assignment of cost less than its
threshold $\Theta$ if and only if one exists.
\end{proposition}
\begin{proof}
\emph{Soundness.} The only accepting steps are 2 and 4.
At a marked source, Lemma~\ref{c:success} completes the joint
minimizing witness on disjoint copies with padded cost strictly
below $A_{q_*}\le\Theta-d_{\mathrm{act}}(y_{q_*})$.
At rank zero, using $b_i$ on each ordinary copy
gives total cost $c(b)+d_{\mathrm{act}}(y_b)<\Theta$ by the test in
Section~\ref{s:terminal}. In both cases the table selects one option
per copy in $E$ and at most one exceptional option per copy outside
$E$ (Lemma~\ref{lem:physical}), and the matching identity
\eqref{eq:f-matching} gives the kernel target $t_{\mathrm{orig}}$.
The final verification then checks these choices in original
coordinates.

\emph{Completeness at phase entry.}
Fix a kernel assignment of cost below $\Theta$. At the initial
root it is its own integral padding, so it passes the affine test
and gives positive LP slack. At each subsequent entry we will have
an integral padding on the product being packed, at a record $q$
with padded cost strictly below $A_q$. Theorem~\ref{g:packing} assigns
$q$ to an anchor, and the padding stays at $y_q$ even if the anchor
has a different target and no integral solution there.
By \eqref{eq:g-padded} and Lemma~\ref{g:trim}, entry preparation
preserves the assignment with a bounded number of new exceptions.
Each surviving exception uses the child's minimizing reference in
the new padding and retains its actual kernel choice.

\emph{Completeness inside a phase.}
At entry the initial descriptor satisfies the root bound and
\eqref{eq:c-ordinary} by Section~\ref{s:fixedcap-sec}. At every
incoming scan the padding is integral, lies in the root window and
costs strictly less than both caps (Sections~\ref{s:root}
and~\ref{s:native}), so it gives a positive record. If this record
is SMALL the assignment exits, and otherwise we follow its source.

If the exception set fails the count test, all marks enter $E$ and
step~4(b) of Section~\ref{s:passes} preserves the old references on
surviving copies, regardless of the marked table's outcome. If the
set passes, Lemma~\ref{s:reset} gives a positive record at the new
padded target. When this record is SMALL, it exits even if another
candidate at the source triggers a lift or a restriction.

In the remaining case the reset record is LARGE, so
$0<B_q\le B_*\le B_0$, and Proposition~\ref{c:alternatives} gives an
improvement, a lift or a proposed restriction. The last two outcomes
preserve the tracked assignment even if its target or exception set
differs from that of the maximizing witness.

On the old branch after failure or on the proposal after a passing
reset, Section~\ref{s:native} preserves \eqref{eq:c-ordinary} and the
strict defining bound before the next scan.
Sections~\ref{s:root} and~\ref{sec:parameters} preserve the root
margins and exception count, and Proposition~\ref{prop:horizon} leaves
time for each required continuation.

\emph{Completeness across exits and lifts.}
For any SMALL exit, Lemma~\ref{g:terminal} gives a positive record
in the single terminal scan. Later passes can change their own
references without affecting the exit padding on surviving copies.

At a lift we use $G^+$ from \eqref{eq:c-liftexceptions} and the lift's
own $E_t\cup Z$. The padding is integral on the lifted product and
passes \eqref{eq:g-affine}. It satisfies the root window and lies
strictly below the source and root caps, and Lemma~\ref{c:strip} at
displacement zero places it in the strip. Since the algorithm scans
every level, the padding has a positive record at its lifted target.
In both kinds of transfer the phase-entry argument now applies to
the child of the assigned anchor.

\emph{Rank zero.} The tracked padding already equals $b$ by
Section~\ref{s:terminal}, even if the outside product is empty.
The actual choices on $E$ and $G$ match $k(y_b)=t_{\mathrm{orig}}-a_b$
by \eqref{eq:f-key} and \eqref{eq:f-matching}, and $|G|\le K$ by
Proposition~\ref{prop:horizon}. Thus $c(b)+d_{\mathrm{act}}(y_b)$
is at most the cost of the tracked assignment, so the test succeeds.

\emph{Termination.} Every ordinary edge contracts the array by
\eqref{eq:g-eta}, and Proposition~\ref{f:rankledger} bounds the number
of lifts on every path. Proposition~\ref{prop:horizon} bounds the
passes and scans in each phase, also when the phase contains no
improving assignment. The recursion is therefore finite, so a tracked
improvement cannot survive every step and end in rejection.
\end{proof}

\section{\texorpdfstring{Running time and the proof of Theorem~\ref{thm:direct}}{Running time and the proof of Theorem 1.1}}\label{sec:ledger}
This section bounds the total work generated by all
surviving records. Since the work of each phase is charged
to its array, we first bound the total array size over the
recursion (Section~\ref{sec:moments}). Proposition~\ref{prop:strict}
then bounds the running time of one query, and
Section~\ref{sec:optimize} turns cost-threshold queries into optimization,
which proves Theorem~\ref{thm:direct}.

\subsection{Total array size over the recursion}\label{sec:moments}
Both implementations charge a nonempty phase $P$ to its complete
array of size $W_P\ge1$. This subsection bounds the sum of these
sizes over the recursion. The terminal packing at $E_*$ gives the ordinary
children of $P$, and each coordinate lift gives a separate set of
children. Rejected candidates contribute only local work.

\begin{proposition}[Total array size]\label{prop:moments}
Fix $\lambda>0$ and use the scales of Section~\ref{sec:parameters}.
For one query put $\mathcal W=Vh^d+\sum_P W_P$, including the initial
term for work before the first trim. Then
\begin{equation}\label{eq:moments}
 h^{2d+6}\mathcal W^j=\Oh_{d,\lambda}(N^\lambda V^j)
 \qquad (j=1,2).
\end{equation}
\end{proposition}
\begin{proof}
Set $W_{\mathrm{root}}=0$ if no phase is prepared, in which case
the sum over phases is empty. For the ordinary children of $P$,
\eqref{eq:g-smallmoment} gives
$\sum_Q W_Q^{1+\sigma}\le W_P^{1+\sigma}/4$. For the children
of all lifts at $P$ together, Propositions~\ref{c:grapharrays}
and~\ref{prop:horizon} give $\sum_Q W_Q\le A W_P$ for a common
$A=\ell^{O(1)}\ge1$, so their sum of powers is at most
$(A W_P)^{1+\sigma}$. Rank restrictions use the allocated arrays or
the common packing, so they require no additional children.

Let $k(P)$ count the lifts on the path to $P$. Give $P$ weight
\[
 w(P)=\frac{W_P^{1+\sigma}}{D^{k(P)}},
 \qquad D=4A^{1+\sigma}.
\]
Ordinary children have the same lift count, so they contribute at most
$w(P)/4$ in total. Children of lifts have one extra lift, so together
they contribute at most $A^{1+\sigma}w(P)/D=w(P)/4$. Thus the total weight
at each depth is at most half that at the preceding depth.
Summing the geometric series and using
$k(P)\le c_{\mathrm{lift}}=O_{d,\sigma}(1)$ from
Proposition~\ref{f:rankledger} gives
\[
 \sum_P W_P^{1+\sigma}
 \le D^{c_{\mathrm{lift}}}\sum_P w(P)
 \le 2D^{c_{\mathrm{lift}}}W_{\mathrm{root}}^{1+\sigma}
 \le\ell^{O(1)}W_{\mathrm{root}}^{1+\sigma}.
\]
Since $W_{\mathrm{root}}\le\ell^{O(1)}Vh^d$ by the root box bound in
Proposition~\ref{prop:horizon} and $W_P\ge1$,
\[
 \mathcal W\le Vh^d+\sum_P W_P^{1+\sigma}
 \le\ell^{O(1)}(Vh^d)^{1+\sigma}\le\ell^{O(1)}Vh^{3d}.
\]
The last inequality uses $V^\sigma\le h^d$ and $\sigma\le1$.
For $j=1,2$ this gives
\[
 h^{2d+6}\mathcal W^j
 \le\ell^{O(1)} V^j h^{2d+6+3dj}
 \le\ell^{O(1)} V^j h^{8d+6}.
\]
Now $h\le2N^\sigma$ and \eqref{eq:sigma-choice} give \eqref{eq:moments}.
\end{proof}

The exponent $2d+6$ covers both table bounds: the direct construction
uses $h^{d+5}$ (Lemma~\ref{lem:physical}), and convolution uses
$h^{4+(d+1)\rho}$ with $4+(d+1)\rho\le2d+6$. For $j=2$ the proofs
use only $h\mathcal W^2$, so \eqref{eq:moments} is stronger than
needed there. We keep the uniform form, and it is this form that fixes
the constant $8d+6$ in \eqref{eq:sigma-choice}. The dictionaries
use $\Oh(h^2)$ moduli per reference change, and assembling the groups
costs $\Oh(h^4Vb)$ per table, which the convolution bound covers
(Section~\ref{sec:conv-tables}). The structural work uses only one
additional factor of $h$ beyond the array sizes, while the working rank
affects constants and powers of logarithms.

\subsection{Charging short sums to the phase array}\label{sec:scalarrange}
The structural constructions at a source work with short sums of
signed departures, and this subsection shows that these sums fit in
the phase array. Consider such a construction in phase $P$, with
initial pool $I$. Each signed departure in $A_I$ is a within-copy
difference of the full post-trim product, even after further
restrictions of the option sets. By \eqref{eq:g-normbody},
\[
 hA_I\subseteq hD_1\cap\Lambda_{\mathrm{ph}}\subseteq S_0\cap\Lambda_{\mathrm{ph}},
\]
since $h\nu_0=2/\ell^4\le1$ for large $N$.
Translation by $y_0$ places all these sums in the phase array
\eqref{eq:g-W0}, hence $m_I\le W_P$. If $p'$ counts the options
scanned, Proposition~\ref{f:bad}(ii) bounds the structural work by
\begin{equation}\label{eq:structcost}
 \Oh_{d,\lambda}\bigl(h(p'+W_P^2)\bigr)
\end{equation}
bit operations on short integers. The steps that use cost precision,
namely the shear below and the reduced-cost part of entry trimming,
are charged separately with $\Oh(b)$-bit arithmetic
(Section~\ref{sec:strictwork}).
The direct implementation scans at most $p$ options, while in
Section~\ref{sec:convolution} the active option sets suffice,
so there we can use $p'=p_{\mathrm{act}}$.

Before entry preparation, the algorithm builds the clip
\eqref{eq:anchorclip} once at the initial root and once per coordinate
lift. At a lift the fibre LP supplies the supporting price $\beta$
of Lemma~\ref{c:second}, and we charge this LP to the source in
Sections~\ref{sec:strictwork} and~\ref{sec:conv-work}.
Once $\beta$ is known, rounding it and applying the shear to the
fixed-size matrices cost $\Oh_{d,\lambda}(b)$ bit operations
by \eqref{eq:precision}. The resulting integer row and the coefficient
vectors in $\mathcal C$ have logarithmic bit length by
Lemma~\ref{c:second}, \eqref{eq:f-box} and
\eqref{eq:f-incoming}, so the lifted vectors and the doubled
signed departures are formed in one sweep. Removing
duplicates leaves $O_d(V)$ columns by Proposition~\ref{f:rankledger},
since doubling preserves the number of distinct departures.
Ordinary descendants inherit the clip with any necessary section
equations.

There are polylogarithmically many lifts per phase, and we charge a
lift to its parent and use the child's array size only after preparation.

\subsection{Running time of one cost-threshold query}\label{sec:strictwork}
We now add up the work of one query, category by category, using the
array bound \eqref{eq:moments}. Appendix~\ref{sec:localLP} gives the
bit lengths for local LPs and lattice operations.

\begin{proposition}[A bound for one cost-threshold query]\label{prop:strict}
Fix $\lambda>0$. A cost-threshold query on the kernel with threshold
in \eqref{eq:query-range}, including witness recovery on success, costs
\begin{equation}\label{eq:strict}
 \Oh_{d,\lambda}\bigl(N^\lambda V^3 b\bigr).
\end{equation}
\end{proposition}
\begin{proof}
\emph{Structural work.}
Each phase has polylogarithmically many scans, sources and
descriptor updates by Proposition~\ref{prop:horizon}, and there are at
most $\mathcal W$ phases. In the direct implementation each accepted
anchor takes a sweep over the options for entry trimming.
Summing these sweeps, clip construction and \eqref{eq:structcost}
by \eqref{eq:moments} gives $\Oh(N^\lambda(pV+V^2)b)$ bit operations.
Since the clip uses no costs, the factor $b$ is an overcount for the
clip and \eqref{eq:structcost}.

\emph{Exact cost tables.}
A positive-rank phase builds one table per marked source scan, and a
rank-zero phase builds one table at its entry references.
Lemma~\ref{lem:physical} and \eqref{eq:moments} give a total cost
\[
 \Oh\bigl(\mathcal W(h^2p+h^{d+5}V^2)b\bigr)
   =\Oh(N^\lambda V^3b).
\]

\emph{Record LPs and lattice tests.}
By Proposition~\ref{prop:horizon}, phase $P$ processes $\Oh(W_P)$
pairs of scans and working targets, counting every lift level
separately. Each pair gives at most one budget by \eqref{eq:s-allowance},
and this count includes geometric targets even when no assignment
reaches them. Each pair needs $O_r(1)$ product LPs, each costing
$\Oh((p+V)b)$ including the fixed clip. Span computations and spanner
constructions have the same cost.
At fixed $E_t$, the values $f_P(y)$ and the $2r$ endpoint values in
\eqref{eq:g-endpoints} are computed once per eligible target in the
root window, and these $2r+1$ LPs are shared by all scans.
Every incoming descriptor and marked reset compares the same
$M_P(y)$ with its own cap. At $E_*$ the same calculation on $P_*$
gives the terminal budgets \eqref{eq:g-transfer}. Beyond these,
lift levels and marked source scans need only a centre LP and the
root and source window tests. Spans and spanners are needed only at
accepted anchors, of which there are at most $\mathcal W$.

One sweep per product computes a Hermite basis for \eqref{eq:g-affine}
by fixed-rank updates on short reference differences. A sweep at phase
entry also finds independent differences for rounding the $v_j$.
Each source needs one further Hermite sweep on the displacements
from $b_i$ to options of reduced cost at most $t_s$ in
\eqref{eq:c-midpoint}. At each target we test membership in the
affine lattice and, at a marked reset, the stronger congruence
\eqref{eq:c-congruence}. These costs fit
$\Oh(N^\lambda V^3 b)$ by \eqref{eq:moments}.

\emph{Source computations and packing.}
Each source solves the $2r$ LPs of Lemma~\ref{c:profiles} and tests
at most one fibre, whose dimension is $e-r$ with $e<R$ by
Proposition~\ref{f:rankledger}. The fibre test, rounding and recovery
of a solution or supporting price use $O_{d,\sigma}(1)$ further LPs
per source, still within $\Oh(N^\lambda V^3 b)$ in total.
Horizontal packing tests each pair of records at most once, with a
fixed-size parallelotope test. Together with lattice reduction and
phase array enumeration these tests cost
$\Oh(\sum_P W_P^2 b)=\Oh(N^\lambda V^2b)$
by Appendix~\ref{sec:localLP} and \eqref{eq:moments}. One sweep over
the kernel suffices to recover and verify an improving assignment.
\end{proof}

\subsection{From cost-threshold queries to optimization}\label{sec:optimize}
To turn cost-threshold queries into optimization we use the
geometric-decrease lemma of Goemans, recorded by
Radzik~\cite{radzik} (see also the ternary-vector version
in~\cite[Lemma~4]{dknv}), for which we give a counting proof.

\begin{lemma}[Halving sequences]\label{lem:halving}
Let $v_1,\ldots,v_k\in\{-1,0,1\}^p$ with $p\ge1$ and let $c\in\R^p$.
If $g_j=c\cdot v_j>0$ and $g_{j+1}\le g_j/2$ for all successive
terms, then $k=O(p\log(p+2))$.
\end{lemma}
\begin{proof}
The finite geometric sum gives $g_j>\sum_{i>j}g_i$, so the first
index at which two subsets differ determines which has the larger
sum of the $g_i$. Their vector sums are therefore distinct as well.
All $2^k$ vector sums lie in $[-k,k]^p\cap\Z^p$, so
$2^k\le(2k+1)^p$. If $t=k/p\ge4$, then
$t\le\log_2(3p)+\log_2 t\le\log_2(3p)+t/2$, proving the bound.
\end{proof}

\begin{lemma}[Witness-based optimization]\label{lem:witnessopt}
Let $p\ge1$. If a cost-threshold oracle returns a feasible vector in
$\{0,1\}^p$ below the requested threshold on success, then minimizing
an objective with $b$-bit integer costs or detecting infeasibility takes
\[
 O\!\left(\min\{b+\log(p+2),\,p\log(p+2)\}
           \log(b+\log(p+2)+2)\right)
\]
oracle calls.
\end{lemma}
\begin{proof}
With $C_{\mathrm{sum}}$ as in \eqref{eq:query-range}, the procedure
first asks for a solution of cost below $1+C_{\mathrm{sum}}$, and a
rejection proves infeasibility. Otherwise let $U$ be the witnessed
value. Binary search then finds the largest integer $j$ in
$[0,\lceil\log_2(2C_{\mathrm{sum}}+1)\rceil]$
for which the query with threshold
$\max\{-C_{\mathrm{sum}},U-2^j+1\}$ succeeds. This threshold lies in
the range \eqref{eq:query-range}, since $U\le C_{\mathrm{sum}}$.
By integrality the query tests exactly whether $U-\OPT\ge 2^j$.
If no such $j$ exists, the procedure returns
the current witness, and otherwise
$2^j\le U-\OPT<2^{j+1}$, so replacing the witness by the one found
at $j$ reduces the gap to less than half its old value, and the
procedure repeats.

Fix an optimum $z^*$. The positive gaps immediately before successful
updates have the form $c\cdot(z-z^*)$ with $z-z^*\in\{-1,0,1\}^p$,
so Lemma~\ref{lem:halving} bounds their number by $O(p\log(p+2))$.
They are also integers between one and $2C_{\mathrm{sum}}\le2p\,2^b$,
so there are at most $O(b+\log(p+2))$ of them. Each search uses
$O(\log(b+\log(p+2)+2))$ calls, including the final unsuccessful
search. Adding the initial feasibility call gives the claim.
\end{proof}

\paragraph{Cost of optimization.}
The kernel is constructed once, and the original solution is
reconstructed only from the final optimum. These steps cost
$\Oh_d(L+pb)$ by Lemmas~\ref{lem:initiallp}, \ref{lem:lift},
\ref{lem:kernel} and~\ref{lem:offers}. An infeasible relaxation is
rejected, and an empty kernel is decided by testing
$t_{\mathrm{orig}}=0$. The lifted LP seed and fixed counts are retained
for reconstruction.

For a nonempty kernel, encode each assignment by its $p$ option
indicators. A successful query returns such a binary witness, so
Lemma~\ref{lem:witnessopt} gives $\Oh_d(\min\{b,p\})$ queries,
including the feasibility test. Here $p=O_d(V^2)$.

Choose rational $0<\lambda<\varepsilon$. If a query with witness
recovery and verification costs $\Oh(N^\lambda V^{1+\rho}b^\kappa)$
for $\rho,\kappa\ge1$, then $\min\{b,p\}\le b$ gives the total
cost including preprocessing and reconstruction
\begin{equation}\label{eq:opt-transfer}
 \Oh\!\left(L+N^\varepsilon V^{1+\rho}b^{1+\kappa}\right).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:direct}]
Propositions~\ref{prop:correct} and~\ref{prop:strict} give a witnessed
query with $(\rho,\kappa)=(2,1)$ in the calculation above. Substituting
in \eqref{eq:opt-transfer} proves \eqref{eq:direct}.
\end{proof}

\section{Faster implementation using min-plus convolution}\label{sec:convolution}
Table~\ref{tab:bottlenecks} shows how to reduce the $V^3b$ term
of \eqref{eq:strict} to $V^{1+\rho}b^{\kappa_{\mathrm c}}$.
The two implementations use the same rules for references, count bounds
and exceptions. They may choose different LP optima, but the array
bound \eqref{eq:moments} applies to both.

\begin{table}[htbp]
\centering\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{1.55cm}>{\raggedright\arraybackslash}p{4.45cm}>{\raggedright\arraybackslash}p{6.05cm}>{\raggedright\arraybackslash}p{2.8cm}@{}}
\toprule
Steps & Source of cubic work & Faster implementation & Where\\
\midrule
1, 3, 4, 6 & Product LPs, root windows and lattice tests at individual targets &
 Share one traversal at fixed $E_t$ across descriptors and resets. Traverse each lift and the final product separately. &
 Proposition~\ref{prop:localwindows}, Lemma~\ref{lem:tilequeries}\\
3, 4 & Full option sweeps for auxiliary LPs and lattice updates &
 Use active options and singleton offsets for the $2r$ source LPs, fibre test and source lattice. &
 Lemma~\ref{lem:active}\\
2, 4, 6 & Trimming, structural construction and writing child option sets &
 Extract active options directly. Scan only these options for reserves and lifted clips. &
 Lemmas~\ref{lem:tilequeries} and~\ref{lem:active}\\
2, 4 & Direct min-plus updates at rank zero and marked sources &
 Save reference versions, filter the groups at assembly and use one witnessed convolution per group. &
 Lemma~\ref{lem:physical-c}\\
\bottomrule
\end{tabular}
\caption{The four sources of cubic work in Section~\ref{sec:strictwork}
and their replacements. Step numbers refer to Section~\ref{sec:algorithm}.}
\label{tab:bottlenecks}
\end{table}

\subsection{Local LP traversal and active option sets}\label{sec:traversal}
Following~\cite{fasterip}, we traverse the cells of a perturbed LP
subdivision near the targets of a scan. Since crossing a facet changes
the minimizing options of only $O_r(1)$ copies, the traversal can both
answer geometric queries and maintain the options needed by
the next phase. Section~\ref{sec:conv-tables} uses the same changes
to update the inputs to the exact cost tables.

\subsubsection{LP cells and their traversal}\label{sec:tiles}
We first set up coordinates and then show how to walk through the LP
cells near a seed. Fix any current product $P$, and recall
$p_{\mathrm{act}}$ from Section~\ref{sec:f-chart}, here with the sum over
all copies of $P$. Singleton factors contribute fixed aggregate and cost
offsets, supplied with the product. We work in the affine hull of
$\mathcal A_P$, using $r$ independent coordinates on its direction space
and integer difference columns, for instance by retaining independent
coordinate rows. Points and prices can be mapped back by the fixed
affine embedding and the dual coordinate map. Each copy has distinct
option vectors.
A within-copy difference of kernel options is a difference of two
original columns of one group, so its projection to the original
coordinates lies in $[-2N,2N]^d$. By the short-sum property of
Proposition~\ref{f:rankledger}(i), applied to the full product
containing $P$, this projection is injective on sums of $h$
within-copy differences and in particular on single differences.
Hence there are $O_d(V)$ distinct within-copy differences across the
product, where $V=N^d$. All bit bounds below use local precision
$\beta$, including logarithmic index and coordinate lengths.

A \emph{seed} consists of one option $a_i^*$ at each copy and a
price $\pi^*$ at which all these options minimize $c_i(s)-\pi^*v_i(s)$.
Write $y^*=\sum_i v_i(a_i^*)$. Let $\Omega$ be a convex relatively open
window in the affine hull, containing $y^*$ and specified by $O_r(1)$
strict rational linear inequalities. The window $\Omega$ may contain
points on the boundary of $\mathcal A_P$.

\begin{lemma}[A subdivision supporting the original costs]\label{lem:tileprices}
There are integer auxiliary costs of $\Oh_r(\beta)$ bits for which the
seed uniquely minimizes the adjusted costs at a known price. We call the
full-dimensional cells of the resulting lower subdivision \emph{LP cells}.
Each is an injective affine image of a product of simplices whose
dimensions sum to $r$. Each has a supporting dual price for the
original costs valid on the whole closed cell. At every real point of
the cell the simplex coordinates give an optimal basic feasible solution
for the original costs.
\end{lemma}
\begin{proof}
Rank zero has just one point, with all choices fixed. Suppose $r>0$.
We scale to integer data as in Appendix~\ref{sec:initiallp}, with $\pi^*$
and later prices in the scaled coordinates, and apply the
perturbation of Lemma~\ref{lem:lp-ties} to the options of the
nonsingleton copies, in its rational formulation with $d=r$. Number
the options so that within each copy the seed option $a_i^*$ has the
least index, and write $c'_j=Dc_j+q_j$ for the perturbed cost of option
$j$, where $D$ and $J$ are defined before Lemma~\ref{lem:lp-ties}
(Appendix~\ref{sec:initiallp}). All added lengths are $\Oh_r(\beta)$
by Lemma~\ref{lem:lp-ties}(b).
Since $q_j$ increases with $j$, at the price $D\pi^*$ every other option
of copy $i$ has adjusted cost at least
$D(c_{a_i^*}-\pi^*v_i(a_i^*))+q_j>c'_{a_i^*}-D\pi^*v_i(a_i^*)$, so the
seed uniquely minimizes the adjusted costs at $D\pi^*$. At any price,
choose one minimizing option in each copy as its \emph{pivot option}.
By Lemma~\ref{lem:lp-ties}(a), the differences from these pivots to the
other tied minima are linearly independent across all copies.

The lower hull of the sum of the lifted copy polytopes
$\conv\{(v_i(s),c'_i(s)):s\in P_i\}$ projects to a subdivision of
$\mathcal A_P$. Indeed the face minimizing cost minus price times total
is the sum of the individual minimizing faces, so its projection is the
sum of the convex hulls of the tied vectors. These projected faces
cover the domain by LP duality and meet in common faces since the
lower hull has a single height at each total. Independence gives the
claimed product description, with one free simplex coordinate for each
tied option other than the pivot. In particular each full-dimensional
cell has exactly $r$ independent tie equations, determining its auxiliary price.

We solve those equations again with the original cost differences,
applying Lemma~\ref{lem:lp-restore} with all $r$ rows coming from ties.
The resulting price supports every option of the cell for the
original costs, and its denominator divides the absolute tie
determinant. Thus the simplex coordinates give an optimum at every
real total in the cell. It is basic since eliminating one positive
entry per copy leaves independent difference columns.
\end{proof}

\begin{proposition}[Traversal of the local cells]\label{prop:tilewalk}
Let $n_{\mathrm{cell}}$ count the cells meeting $\Omega$. They can be visited, with
their original prices and aggregate vertices with original costs, in
\[
 \Oh_{d,r}\bigl((p_{\mathrm{act}}+Vn_{\mathrm{cell}})\beta\bigr)
\]
bit operations. The traversal starts and ends with the seed choices
and makes $O_r(n_{\mathrm{cell}})$ changes to individual copies. It can be replayed in
either direction. With $D_P$ and $\Lambda_P$ the full difference body
and lattice,
\begin{equation}\label{eq:tilecount}
 n_{\mathrm{cell}}\le
 \left|(\Omega+rD_P)\cap
       \left(y^*+\tfrac1{r+1}\Lambda_P\right)\right|.
\end{equation}
\end{proposition}
\begin{proof}
\emph{Counting cells.} Choose $r+1$ affinely independent vertices of each
visited cell. They are sums of integral choices in $y^*+\Lambda_P$, and
their barycentre is interior to the cell, so the barycentres of
distinct cells are distinct. Only the at most $r$ nonsingleton simplex
factors of a cell vary within it, so two points of the cell differ by
an element of $rD_P$. This proves \eqref{eq:tilecount}, also in rank zero.

\emph{Walking between cells.} The traversal maintains a pivot option $a_i$ for
each copy, together with the aggregate vector and cost of the
pivots. For each nonzero working displacement
$w=v_i(s)-v_i(a_i)$ it keeps the candidate switches $(i,s)$ in one balanced search
tree ordered by $c'_i(s)-c'_i(a_i)$, with indices breaking ties. Since
$c'=Dc+q$ with integer scaled costs $c$, two keys in one bucket differ by
$D$ times an integer plus a perturbation of magnitude at most
$2\max_j q_j<D$, hence this order refines the order by
$c_i(s)-c_i(a_i)$. Building all trees at the
seed takes $\Oh_r(p_{\mathrm{act}}\beta)$ bit operations, and replacing one
pivot deletes and reinserts only the candidate switches for its copy at cost
$\Oh_{d,r}(V\beta)$, since that copy has $O_d(V)$ options.

At an auxiliary price $\mu$ preserving the current pivots, let
$d'_w$ be the minimum in the tree for displacement $w$.
Feasibility of the pivots means $\mu w\le d'_w$ for every
nonempty bucket. For a direction $\eta$, the first upper bound on
the step along $\mu+t\eta$ is
\[
 \min_{w:\,\eta w>0}\frac{d'_w-\mu w}{\eta w},
\]
with empty minimum $+\infty$. Reading the buckets also identifies
all tight candidate switches, since two ties with the same nonzero displacement
would contradict independence. The walk starts at the seed price of
Lemma~\ref{lem:tileprices}, and while the tight rows have rank below $r$
it chooses a nonzero direction annihilating them. Some row has nonzero
pairing since the differences from the pivots span, and the direction
is oriented to give a positive pairing on such a row. The first bound
is then finite and positive and adds at least one independent tie, so
after at most $r$ steps a full cell containing the seed has been found.

Each cell has $O_r(1)$ facets, and a facet deletes one vertex of one
positive-dimensional simplex factor. To cross a facet, the walk
chooses pivots among the surviving options and takes the direction
annihilating the remaining $r-1$ ties, oriented to make the deleted
option's slack strictly increase. The first finite bound brings in one
new tie. Independence allows only one, and its positive pairing
puts the new cell across the facet. The two cells share the entire
indicated facet. If the bound is infinite, every departure from the
surviving pivots has nonpositive pairing with the direction, and the
facet then lies on a supporting hyperplane of the aggregate domain.
The test enumerates all neighbours. All directions use fixed-size
linear systems, and prices at full cells are recovered from their tie
matrices at each step, so no denominator accumulates along the walk.

\emph{Testing a neighbour against $\Omega$.} A proposed neighbour is
tested for intersection with $\Omega$ by maximizing a common slack for
its strict inequalities on the closed product of simplices, which is a
fixed-size LP. The cells meeting $\Omega$ are connected by facet
adjacency. Indeed each contains interior points in $\Omega$ by
openness. Two such points can be joined in the convex
intersection of $\Omega$ and $\relint\mathcal A_P$ by a polygonal
path avoiding all faces of codimension at least two and crossing
facets transversally, by a sufficiently small generic perturbation of
the interior path. The perturbed path also reaches cells containing boundary targets.

\emph{Depth-first search.} The traversal is a depth-first search that
identifies visited cells by their auxiliary prices. On each facet test,
descent or return, $O_r(1)$ pivots need change, since one can pass
through a corner of the common facet. Temporary changes are undone
after a test, the previous pivots are restored on return, and the
changes are recorded on the search tree. There are
$O_r(n_{\mathrm{cell}})$ tests and tree steps, including rejected
neighbours. The vertices of
each cell and their original costs follow from the current sums by
varying just its positive-dimensional factors. All sweeps, updates
and fixed-size systems fit the claimed bound.
\end{proof}

\begin{lemma}[Local LP values and option extraction]\label{lem:tilequeries}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $y\in\Omega$ of local precision $\beta$, the traversal gives the exact value
$f_P(y)$ in $\Oh_{d,r}((n_{\mathrm{cell}}+1)\beta)$ bit operations.
On feasibility it gives a supporting price for the original costs
and a basic optimum represented by the cell and the simplex
coordinates of its at most $r$ varying factors.
\item The clipped body $S_q$ admits
exact support queries whenever $y_q\pm u\in\Omega$ for every $u\in S_q$.
\item For a positive record satisfying~(b), suppose the clip has a
simplex description with $O_d(V)$ columns and a fixed number of rows.
If $q$ becomes an anchor, constructing a spanner of $S_q$ in
its span and extracting the option sets in \eqref{eq:g-trim}
together cost
\[
 \Oh_{d,r}\bigl((n_{\mathrm{cell}}+V+n_{\mathrm{out}})\beta\bigr),
\]
where $n_{\mathrm{out}}$ counts the retained nonreference options.
\item Fixed choices are represented by the current
references and aggregate offsets. Each extraction takes $O_r(1)$
additional copy changes and can be undone.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Values at fixed targets.}
For $y\in\Omega$ test membership in each visited closed cell by
solving its fixed-size simplex coordinate system. If none contains
$y$, the LP is infeasible, since the traversal visits every cell
meeting $\Omega$. Otherwise the coordinates in a containing cell
give a basic optimum. Interpolating the original costs gives its
value, and the cell supplies the price by Lemma~\ref{lem:tileprices}.
The tests cost $\Oh_{d,r}((n_{\mathrm{cell}}+1)\beta)$ in total.

\emph{Support queries.}
Form one auxiliary option set from the aggregate vectors and original
costs of the visited cell vertices. Every convex combination of
these $O_r(n_{\mathrm{cell}})$ entries is attainable fractionally
in $P$, so the auxiliary value function majorizes $f_P$, with
equality on $\Omega$ by the cell description. Using this option set
for both endpoints with the same clip gives a subset of $S_q$,
and the endpoint condition in~(b) gives the reverse inclusion.
The support LPs and spanner construction of
Lemmas~\ref{lem:initiallp} and~\ref{lem:spanner} then take
$\Oh_{d,r}((n_{\mathrm{cell}}+V)\beta)$ bit operations under~(c).

\emph{Extraction at anchors.}
Each accepted child anchor is attached to its cell, and the traversal
is replayed once. The cell's basic optimum at the anchor serves as
$x^0$ and its supporting price for the original costs as $\pi_0$.
Each pivot $a_i$ is chosen from the support of $x_i^0$. Only the at
most $r$ varying factors can require a change, and $a_i=r_i^0$ at
every integral copy.

The fractional copies are omitted. For each displacement bucket we test
$w\in\operatorname{span}S_0$ first and then the spanner norm in
\eqref{eq:g-trim}. Both tests depend only on $w$.
For every passing bucket we read the prefix satisfying
\[
 c_i(s)-c_i(a_i)\le \pi_0 w+g_0/T_{\mathrm{norm}}.
\]
This is the reduced-cost test because each pivot minimizes adjusted
cost at $\pi_0$, and the bucket order refines the order by original cost
difference. Each bucket contains at most one switch per omitted copy,
hence fewer than $R$ such switches, and all other switches examined
pass the test apart from the first entry beyond the bound.
Emitted options are grouped by copy together with their references.
Copies without an emitted option keep just their reference, so their
joint offsets equal the maintained totals less the explicit
contributions and the contributions of copies in $E$.
Finally, the temporary pivot changes are undone. The
bucket sweeps and output work cost $\Oh_{d,r}((V+n_{\mathrm{out}})\beta)$,
as asserted.
\end{proof}

\subsubsection{Traversal windows for the root, phases and coordinate lifts}\label{sec:localwindows}
We now specify which LPs use the local traversal and bound the number
of cells each traversal visits. The working coordinates
of a phase are kept for the following enclosures, even when a product
in a scan has smaller rank. A traversal intersects the open window
with the affine hull of that product, keeping its translation in
the phase coordinate system. For tests at points outside the affine hull the
value is $+\infty$. The resulting bodies are classified in the fixed
phase span as in Section~\ref{sec:g-arrays}.

\begin{proposition}[Local traversal bound]\label{prop:localwindows}
At the initial kernel root one traversal with
$\Oh_{d,\sigma}(Vh^d)$ cells suffices for the pretrim geometry.
Thereafter each phase $P$ needs polylogarithmically many
traversals, each with $\Oh_{d,\sigma}(W_P)$ cells. They suffice for
the LP values for classification and transfer, the clipped support
queries, and the child root solutions and source references.
\end{proposition}
\begin{proof}
\emph{Initial seed.}
We use the lifted basic optimum and dual price of Lemmas~\ref{lem:lift}
and~\ref{lem:kernel} at $t_{\mathrm{orig}}$. The seed uses the
kernel baselines, as required in Lemma~\ref{lem:active}. These agree
with the optimum at integral copies, and at each of the at most $d$
fractional copies the baseline column differs from the LP mean by at
most $2N$. Thus the seed total is within $2dN$ of $t_{\mathrm{orig}}$ in the
infinity norm. At this root $\widehat D\subseteq[-4N,4N]^d$ by
\eqref{eq:anchorclip}. A relatively open box of radius
$(4T+2d+1)N$ about the target contains the seed and all clipped
endpoints. The count \eqref{eq:tilecount} is $O_d((TN)^d)$ since
all cell corners are integral and the denominator is at most $d+1$.
The initial traversal supplies the values and the compressed LP
description of the root geometry. For trimming we retain the prescribed
optimum and price even if a cell selects another optimum, and one sweep
over the $O_d(V^2)$ kernel options then suffices.

\emph{Ordinary scans.}
At fixed $E_t$, one traversal of the full product $P$ serves all
incoming descriptors and marked resets. The surviving entry
references minimize adjusted cost at $\pi_0$ and seed the traversal
at normalized total $y_0$ by \eqref{eq:g-integral}. We use the same
construction for $P_*$ at $E_*$.

The root test puts each normalized target $\bar y=y+w_0(E)$ in
$y_0+3S_0$. Thus $\bar y\pm v_j\in y_0+4S_0$ by
\eqref{eq:g-directions}, independently of the cap used for
classification or transfer. All clipped endpoints needed for
packing lie in $y_0+11S_0$ by \eqref{eq:g-window}.

Take the relative interior of the array parallelotope
$y_0+\mathcal B(32S_0)$ and intersect it with the normalized affine
hull of the product. This window contains the seed and all the
queries above that lie in the hull. Each normalized corner belongs
to $y_0+\Lambda_{\mathrm{ph}}$ by Section~\ref{sec:g-arrays}, so if
$r_P$ denotes the rank of the product being traversed, the
barycentres in \eqref{eq:tilecount} lie in
$y_0+\Lambda_{\mathrm{ph}}/(r_P+1)$. The window enlargement for
the cell count adds at most $r_P D_1\subseteq S_0$ for large $N$.
By \eqref{eq:g-box} all barycentres lie in $y_0+(64R+1)S_0$.
Multiplying their offsets by $r_P+1$ and applying Lemma~\ref{g:fold}
with \eqref{eq:g-W0} gives $O_R(W_P)$ cells, also in lower rank.

\emph{Records sharing a coordinate lift.}
Each lift uses a separate traversal at its frozen set $E_t\cup Z$.
The surviving $b_i$ minimize adjusted cost at price $(\pi_s,0)$ and
form a seed that is zero in departure coordinates. Its normalized old
projection lies in $y_0+16S_0$ by \eqref{eq:c-seed} with $Y=Z$, and we
use the same array parallelotope for the old projection.
By Lemma~\ref{c:strip} the seed and the
clipped endpoints lie in the same strip, including the centres at
displacement zero. The window is the old window intersected with the
open strip obtained by extending both ends of \eqref{eq:c-strip} by one.
The normalized old coordinates and the departure coordinates of the
strip differ by a fixed translation in this scan.

For every lifted difference $(w,t)$ the old projection $w$ belongs
to $D_1$, and \eqref{eq:c-shear} gives $|t-\beta w|\le W_{\mathrm{th}}/h$.
Both bounds extend to the convex hull $D_{P_{\mathrm{lift}}}$.
With $r_P$ now the lifted rank, adding $r_P D_{P_{\mathrm{lift}}}$
to the window in \eqref{eq:tilecount} increases the strip width by
at most $2r_P W_{\mathrm{th}}/h$. Since $r_P D_1\subseteq S_0$,
the old projections of the barycentres remain in $y_0+(64R+1)S_0$
and satisfy the preceding lattice bound.

At each fixed old projection, the new coordinates of the barycentres
lie in $\tfrac{1}{r_P+1}\Z$ because the new row is integral on option
departures. Subtracting $\beta y_{\mathrm{dep}}$ preserves their
spacing, so the enlarged strip contains only $O_{d,\sigma}(1)$
levels per projection. This argument,
which uses the coordinates just after the lift and before any injective
rank restriction, gives $O_{d,\sigma}(W_P)$ cells in total. The strip
is computable from the source LPs before traversing the subdivision,
and for each old lattice target
one can enumerate the possible new integer levels of the centre in
that strip, then impose the current caps and \eqref{eq:g-affine}.

\emph{Order of the queries.}
Each scan first tests the fixed root window. For a
new phase the parent traversal that selected its anchor supplies a
stored auxiliary option set, with its affine embedding and clip, for
testing that root window. Indeed the true clipped endpoints at the
anchor were covered in the parent traversal, so by
Lemma~\ref{lem:tilequeries} the LP for both endpoints on this option
set gives exactly the same clipped body at the anchor. This equality
suffices for membership tests at arbitrary offsets, even when an offset
fails the test. After the span shrinks, sections are taken in the
stored coordinates. The initial traversal starts this induction.

\emph{Queries on the full product.}
For \eqref{eq:g-affine}, one sweep over the active options of each
product computes a Hermite basis of the differences from its
references, and the sum of the references, including singleton offsets,
fixes the affine lattice. At each $E_t$ and at $E_*$ we store
$f_P(y)$, the values at $y\pm v_j$ and their maximum pair mean
$M_P(y)$ for every centre passing the root window and the affine
test on the current product. Only the centre must pass the affine
test. Endpoints outside the affine hull receive $+\infty$, and inside
it we use Lemma~\ref{lem:tilequeries}(a), including on infeasibility.
This rule still applies if deletions lower the rank.

At $E_*$ these values on $P_*$ give the terminal budgets
\eqref{eq:g-transfer}. Within a pass we include even targets where
no incoming descriptor has a LARGE record, since a marked reset
can change the target.

Each descriptor evaluates its cap using its own price, allowance
and surviving references, and the LARGE records are grouped by cell
and counter. For each source, one Hermite sweep over the active
options computes \eqref{eq:c-midpoint}, to which singleton copies
contribute only zero differences.
At a marked reset we test both windows, the two count bounds and
the source congruence \eqref{eq:c-congruence}. Both windows use
the stored body $S_0$, tested at $(\bar y-y_0)/3$ and
$(y-y_s)/\gamma_{\mathrm c}$. The congruence implies
\eqref{eq:g-affine}, so the stored $M_P(y)$ suffices for
the strict comparison with the minimum of the residual budget,
root cap and source cap.

For packing, the positive records passing \eqref{eq:g-affine}
on the same product and clip are processed in nonincreasing order of
LP slack. Only an accepted anchor needs its span, spanner and
parallelotope (Theorem~\ref{g:packing}). The selected visits are
replayed for extraction as in Lemma~\ref{lem:tilequeries}, and each
child keeps its own stored geometry and aggregate offsets.
The traversal also supplies the support of each fractional choice
in a source optimum $x^s$, so the references of
Section~\ref{sec:c-records} require no extra sweep over the options.

\emph{Flat value functions.} A flat LP value function can make $Q_q$ extend beyond the traversal
window. Entry trimming and the displacement test use the spanner of
$S_0$ from \eqref{eq:g-rhosum}, so the clipped endpoints suffice.
The LPs of Lemma~\ref{c:profiles} and the fibre test use the explicit
current option sets a bounded number of times per source. Section~\ref{s:passes} and
Proposition~\ref{prop:horizon} bound the number of scans, sources
and lifts per phase by a polylogarithm.
\end{proof}

\subsubsection{Maintaining the active option sets}\label{sec:active}
The explicit input to a child must be small enough to charge to its
own array. We prove this by counting changes of the minimizing options
from which the traversal measures displacements.

\begin{lemma}[Changes of minimizers and active options]\label{lem:active}
Over one query the traversals and extractions make $\Oh(\mathcal W)$
changes of individual minimizing options. In each prepared phase $P$,
\begin{equation}\label{eq:active}
 p_{\mathrm{act}}(P)=\Oh(\mathcal W W_P).
\end{equation}
The initial pretrim product is charged separately at $O_d(V^2)$ options.
\end{lemma}
\begin{proof}
\emph{Counting changes.}
Propositions~\ref{prop:tilewalk} and~\ref{prop:localwindows} give
$\Oh(\mathcal W)$ changes on polylogarithmically many replays per
traversal. Accepted anchors are attached to their cells and reached
by one replay (Lemma~\ref{lem:tilequeries}). A pass has
polylogarithmically many sources by Proposition~\ref{prop:horizon},
so even one further replay per source keeps the number of replays
polylogarithmic, which this bound tolerates.
Each scan uses at most one basic optimum per target to choose
references for a source or child anchor, and only its varying factors
need changes, fewer than $R$ per solution. Since
Proposition~\ref{prop:horizon} gives $\Oh(W_P)$ scan and target
pairs per phase, there are $\Oh(\mathcal W)$ extra changes overall.

\emph{Candidate switches per displacement.}
The seed choices at the initial root are the kernel baselines.
Every later seed uses surviving choices at a previous cell, including
at most $r$ choices on its varying factors. Thus at any stage the
number of copies outside $E$ whose minimizing option differs from
their kernel baseline is at most the total number of changes just
counted. Now consider a nonzero working displacement
$w$ from a minimizing option in the full phase product. Its image in
original coordinates is fixed and nonzero, since we removed duplicates
within each copy. Among copies still at their initial baseline there
are $O_d(V)$ candidate switches with that image by Lemma~\ref{lem:kernel},
including the at most $d$ fractional copies, and each of the
$\Oh(\mathcal W)$ other copies contributes at most one candidate switch for $w$.
Every such $w$ belongs to $D_1\cap\Lambda_{\mathrm{ph}}\subseteq S_0\cap\Lambda_{\mathrm{ph}}$,
so there are at most $W_P$ choices of $w$ by \eqref{eq:g-W0}.
The number of nonsingleton references is at most the number of
switches away from the references. This gives \eqref{eq:active}
since $\mathcal W\ge V$ and $W_P\ge1$, including in rank zero.

\emph{Writing child option sets.} By Lemma~\ref{lem:tilequeries}, at
child creation we need to write only the extracted switches away from
references. All subsequent products are restrictions of the full phase
product. A copy with a singleton option set in the full product keeps
its fixed root reference as long as it remains outside $E$. Every LP
solution of Lemma~\ref{c:profiles} uses that same option, and its
displacement and root reduced cost vanish, hence it is never marked.
For singleton copies the algorithm retains the identifiers in the
saved reference data and keeps separate sums of working vectors, original
vectors and costs, so a single dot product suffices to evaluate their
total adjusted minimum at a price. When a copy joins $E$, its
contribution is subtracted. We can always translate
the working vectors so that each current reference has vector zero,
shifting targets by the aggregate reference sum. At a coordinate lift
singleton deviations have zero new coordinate, and at a coordinate
restriction their aggregate is transformed by the same linear map. Storing
the root reference offsets in their original phase coordinates
avoids reading implicit singleton copies during root tests.
Listing the actual choice of each such copy on
success costs one sweep over the kernel.
\end{proof}

\subsection{Exact cost tables by witnessed convolution}\label{sec:conv-tables}
We now implement the last row of Table~\ref{tab:bottlenecks}, replacing
direct min-plus updates by one witnessed convolution per group.
A \emph{version} saves one reference per kernel copy and the
dictionaries of differences from these references, and only a reference
change modifies the dictionaries. A marked scan or a rank-zero test
supplies the lists $\mathcal H$ and $E$ when it requests a table.

\begin{lemma}[Maintaining exact cost tables]\label{lem:physical-c}
Suppose the witnessed convolution calls return exact answers and
each table request supplies lists with $|\mathcal H|+|E|=\Oh(h)$.
For $n_{\mathrm{ref}}$ individual reference changes and $A$ tables
built from saved versions, the bit cost, including initialization, is
\[
 \Oh_{d,\sigma,\rho,\kappa_{\mathrm{c}}}\!\left(
 h^2(p+n_{\mathrm{ref}}V)b
 +A h^{4+(d+1)\rho}V^\rho b^{\kappa_{\mathrm{c}}}\right).
\]
Each table gives exact minima and attaining choices for all finite
entries.
\end{lemma}
\begin{proof}
\emph{Reference changes.}
We use the fixed copy numbers and moduli of Lemma~\ref{lem:physical}.
For each modulus $m$, every kernel option $a\in S_i$ is stored once at
the key $(i\bmod m,\,a-b_i)$ in original coordinates, and each
nonempty key keeps a balanced search tree ordered by
$c_i(a)-c_i(b_i)$, copy number and option index.
Restricting $P_i$ leaves all kernel options available for corrections.
When $i$ enters $E$, its reference is frozen on that branch and
its entries stay in place.

All dictionaries are initialized in one sweep over the kernel. A change
of $b_i$ removes and reinserts the $O_d(V)$ options of copy $i$ for
each of the $\Oh(h^2)$ moduli. The references are stored by copy number,
and all trees are made persistent by path copying~\cite{persistent},
so each insertion or deletion copies logarithmically many nodes,
including those needed for rebalancing. Saving the roots lets us
branch from any version. Initialization and reference changes thus
cost $\Oh_{d,\sigma}(h^2(p+n_{\mathrm{ref}}V)b)$ bit operations.
Finite costs use $O(b+\log(p+2))$ bits since each summand is an
original cost or a difference of two such costs.

\emph{Assembling the groups.}
For each table we build a search tree on $\mathcal H\cup E$ for
membership tests, and for each modulus we form the groups of
Lemma~\ref{lem:physical} as follows.
\begin{itemize}
\item For marked copies, scan their kernel options directly.
At each residue and displacement keep the least entry in the order
above.
\item For unmarked copies, scan each key's tree in order up to the
first entry with $i\notin\mathcal H\cup E$. Keep that entry, or omit
the key if there is none.
\item Each $i\in E$ supplies its own mandatory group of full kernel
vectors and costs, with count zero and no skip.
\end{itemize}
In both kinds of optional group each choice counts one, even at zero
displacement, and a separate skip of count and cost zero is included.
For $K=0$ the optional groups are omitted. The attaining copy and
option indices are stored with each minimum.

There are $O_d(mV)$ keys since $a-b_i\in[-2N,2N]^d$, and each key
yields at most one accepted entry, while every skipped entry belongs to
a listed copy and occurs only once for this modulus. Including the
direct scans, we therefore examine
\[
 O_d\bigl((m+|\mathcal H|+|E|)V\bigr)
\]
entries per modulus. The number and size of the moduli are both
$\Oh(h^2)$, so assembly costs $\Oh(h^4Vb)$ per table.

\emph{Witnessed convolution.}
For each partition we start with zero cost at the zero vector and count,
and $+\infty$ elsewhere, and process the marked groups first, then the
unmarked groups, then the mandatory groups. Each update is the
min-plus convolution of the prefix and group arrays.
After each update we keep only entries in the vector box of
Appendix~\ref{sec:physical} and impose the count bound
$\min\{K,\lfloor h/4\rfloor\}$ for marked groups and $K$ thereafter.

A vector coordinate $x$ of either input is encoded as $x+R_E$ with radix
$4R_E+1$, and a single count digit of radix $2K+1$ is used throughout,
omitting coordinates whose range is a singleton. Adding two valid
indices creates no carry between digits, so subtracting $2R_E$
from each vector output digit and keeping
the required entries decodes the result. All unused input indices have
value $+\infty$, so one ordinary witnessed convolution suffices per
group. The least-index encoding in the
\hyperref[par:conv-assumption]{convolution assumption}
makes the attaining split unique using $O(\log M)$ additional bits
for a call of length $M$. This split specifies the predecessor and the
group entry with its actual choice, and these are stored with the
table so that later changes of version have no effect. At each
reachable vector we minimize over final counts and partitions,
retaining an attaining count and partition. Tracing a witness then
takes one step per group.

By \eqref{eq:U}, the total input length per call is at most
\[
 O_d\bigl(U(2K+1)\bigr)=\Oh_{d,\sigma}(Vh^{d+1}).
\]
The bit bound for the entries, including the index encoding, is
$\Oh(b)$, and Lemma~\ref{lem:physical} gives $\Oh(h^2)$ partitions
with $\Oh(h^2)$ groups each. Thus all calls for one table cost
$\Oh(h^{4+(d+1)\rho} V^\rho b^{\kappa_{\mathrm{c}}})$.
Since $\rho,\kappa_{\mathrm c}\ge1$, this also covers group assembly,
array sweeps and witness recovery.
\end{proof}

\paragraph{Which versions to save.}
The algorithm starts with the kernel baselines at the initial root,
saves a version at each traversal seed and follows the reversible
changes of Proposition~\ref{prop:tilewalk}. At a later anchor it uses
a corner of the containing cell agreeing with all integral factors of
the basic solution. At phase entry the fractional copies move to $E$
and the entry version is saved, and in rank zero this version is used
with $\mathcal H=\varnothing$.

Each source saves its minimizing references, including the chosen
support options at fractional copies, and the marked table uses this
version with $\mathcal H$ and $E_t$. A lift starts from the
same version with its own set $E_t\cup Z$ from \eqref{eq:c-liftcopies}.
Copies marked at the source that survive the lift keep their
references and carry no mark into the lift.

In the continuing phase, descriptors keep their own surviving
references, while all traversals at $E_t$ and the final traversal at
$E_*$ start from the same phase-entry version. Transfers change the
table-only list, the reference totals outside $E$ and the geometric
offsets, leaving the saved dictionaries intact.

\subsection{The work bound for the reduction}\label{sec:conv-work}
We now repeat the accounting of Section~\ref{sec:strictwork} with the
traversal, the active option sets and the convolution tables in place.

\begin{proposition}[A bound for one cost-threshold query]\label{prop:strict-c}
Fix $\lambda>0$ and choose the scales in
Proposition~\ref{prop:moments}. On exact convolution replies, one
cost-threshold query with threshold in \eqref{eq:query-range}, including
recovery of an attaining assignment on success, costs
\begin{equation}\label{eq:strict-c}
 \Oh_{d,\lambda,\rho,\kappa_{\mathrm{c}}}
 \bigl(N^{\lambda}V^{1+\rho}b^{\kappa_{\mathrm{c}}}\bigr)
\end{equation}
bit operations.
\end{proposition}
\begin{proof}
\emph{Geometric work.}
We sum over all phases using \eqref{eq:moments}. Since there are
polylogarithmically many scans and structural constructions per phase,
\eqref{eq:active} bounds the total size of their explicit option sets,
including the extracted sets written for each child, by
$\Oh(\mathcal W^2)$. The initial pretrim LP and clip use $O_d(V^2)$
options, and at a lift the clip uses active options only, as singleton
departures vanish. Thus \eqref{eq:structcost}, including failed attempts, and
clip construction together cost at most $\Oh(h\mathcal W^2 b)$.

Propositions~\ref{prop:tilewalk} and~\ref{prop:localwindows} give
traversal cost $\Oh(\mathcal W^2 b)$ since $V\le\mathcal W$.
Every stored auxiliary option set has $\Oh(\mathcal W)$ columns,
so each root-window test costs $\Oh(\mathcal W b)$.
After this test, each traversal of a full product at $E_t$ or $E_*$
needs the centre and $2r$ endpoint values only once per eligible
target. By Lemma~\ref{lem:tilequeries}(a), Proposition~\ref{prop:localwindows}
and \eqref{eq:precision}, these values cost $\Oh(W_P b)$ per target,
hence $\Oh(W_P^2 b)$ per traversal, including at terminal transfer.
The remaining queries to Lemma~\ref{lem:tilequeries} cost
$\Oh(\mathcal W b)$ per scan and target pair apart from extraction
output. With $\Oh(W_P)$ such pairs per phase by
Proposition~\ref{prop:horizon}, the total is $\Oh(\mathcal W^2 b)$.

The active options suffice to find independent differences for
rounding the $v_j$, solve the $2r$ LPs of Lemma~\ref{c:profiles},
evaluate weights and compute the sums of adjusted minima at each
price. They also suffice for the fibre, shear and rounding LPs,
one Hermite sweep per product for \eqref{eq:g-affine} and
one per source for \eqref{eq:c-midpoint}. These sweeps and LPs all fit
$\Oh(N^\lambda V^2 b)$ by \eqref{eq:moments}.
Horizontal packing takes $\Oh(W_P^2)$ fixed-size tests per phase, and
together with array enumeration and lattice reduction these tests
cost $\Oh(N^\lambda V^2 b)$ in total by Appendix~\ref{sec:localLP}.

\emph{Exact cost tables.}
Lemma~\ref{lem:active} gives $\Oh(\mathcal W)$ reference changes.
By Proposition~\ref{prop:horizon}, there are $\Oh(\mathcal W)$
table requests and only polylogarithmically many scans and lifts per
phase. Each pair of lists has size $\Oh(h)$ by \eqref{eq:c-markcount}
and Proposition~\ref{prop:horizon}. Maintaining the lists and
adjusting totals and offsets at transfers thus cost
$\Oh(h\mathcal W b)$ in all. Combining this cost with
Lemma~\ref{lem:physical-c} and using $p=O_d(V^2)$ and $V\le\mathcal W$
gives a total of
\[
 \Oh\left(h^2 V\mathcal W b+
 \mathcal W h^{4+(d+1)\rho} V^\rho b^{\kappa_{\mathrm{c}}}\right).
\]
This fits \eqref{eq:strict-c} by \eqref{eq:moments},
$4+(d+1)\rho\le2d+6$ and $\rho,\kappa_{\mathrm{c}}\ge1$.
A final sweep over the kernel recovers
and verifies the original choices.
\end{proof}

\begin{proposition}[Correctness of cost-threshold queries]\label{prop:correct-c}
Proposition~\ref{prop:correct} holds given exact convolution replies.
\end{proposition}
\begin{proof}
The traversal windows cover the queried points
(Proposition~\ref{prop:localwindows}). Lemma~\ref{lem:tilequeries}
supplies exact LP values, supporting prices and basic solutions there
and extracts the child option sets by \eqref{eq:g-trim}. The reference
differences generate the lattice tested in \eqref{eq:g-affine}.
At each source the differences of options of reduced cost at most
$t_s$ generate the lattice \eqref{eq:c-midpoint} for
the stronger reset test \eqref{eq:c-congruence}.
The remaining LPs are solved exactly on explicit option sets.
At each $E_t$ the shared endpoint values give the strict comparison
$M_P(y)<A$ with each incoming and marked cap, and at $E_*$ the same
calculation on $P_*$ gives \eqref{eq:g-transfer}. With exact
convolution replies, Lemma~\ref{lem:physical-c} gives the exact minima and attaining
witnesses at marked sources and in rank zero.
The deterministic choices follow Section~\ref{sec:algorithm}, with
the least attaining first index for table witnesses by the
\hyperref[par:conv-assumption]{convolution assumption}. Since the proof of
Proposition~\ref{prop:correct} does not depend on which optimum is
chosen, it applies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
On exact replies, Propositions~\ref{prop:correct-c} and~\ref{prop:strict-c}
give a witnessed query with exponents $(\rho,\kappa_{\mathrm{c}})$.
Applying \eqref{eq:opt-transfer} proves \eqref{eq:main}, including
preprocessing and reconstruction.

For a randomized primitive, the algorithm uses the unique index
encoding in the \hyperref[par:conv-assumption]{convolution assumption}.
On call $j\ge1$ over the entire
optimization, it takes $O(\log(j+2))$ independent repetitions and a
strict majority of the whole encoded output vectors, treating a missing
majority as failure.
Conditional on a correct prefix, the call input is fixed and the
probability of error is at most $1/(3j(j+1))$ by the binomial tail
bound, with a sufficiently large constant. Summing over the index of
the first failure bounds the total error probability.
On correct prefixes the logarithm of the number of calls is
$O_{d,\varepsilon}(\log(L+N+b))$, so amplification costs
logarithmic factors. The computation stops on an invalid reply or on
exhausting a deterministic work budget equal to the proved upper bound
for correct replies including amplification, with constants fixed for
the chosen primitive. Either stop counts as failure, and neither occurs
on a fully correct run. This gives the worst-case bound and error
probability in the theorem.
\end{proof}

\subsection{The convolution primitives}\label{sec:rates}
Trying all pairs is a witnessed convolution primitive with
$(\rho,\kappa_{\mathrm{c}})=(2,1)$, and with these values
Theorem~\ref{thm:main} recovers the bound \eqref{eq:direct} of
Theorem~\ref{thm:direct}, which was proved directly in
Section~\ref{sec:ledger}. It remains to instantiate faster primitives.

\begin{proof}[Proof of Corollary~\ref{cor:rates}]
For the faster deterministic bound we detail the dependence on $B$ in
the square blocking reduction of Chen, Mao and Zhang~\cite[Lemma~5.1]{fasterip}.
Chan, Itakura, Ma and Yu~\cite[Section~4, Theorem~4.8 and
Corollary~4.9]{cimy} give a deterministic real minimum-plus matrix
product algorithm of exponent $2.9997$ before the repeated squaring
for shortest paths. In their halving step the operations on input
weights compare sums of two weights or sort differences of two
weights. After the sorting in their Lemma~4.7, the selected-entry
products count paths in graphs defined by ranks and dyadic intervals,
and these counts and indices use logarithmic word lengths. Thus for
$B$-bit integers and matrix side $s\le m$, each weight operation
costs $\Oh(B)$ bits and the remaining word operations cost
$\Oh(1)$ bits. The final minima are sums of input entries.
To ensure distinct pair sums, the reduction numbers the $M'$ matrix
positions, including padding, by $a=1,\ldots,M'$, sets
$u_a=a+(2M'+1)a^2$ and replaces $x_a$ by $(2u_{M'}+1)x_a+u_a$.
The low part of a sum determines the sum and sum of squares of the
indices, which determine their unordered pair, and floor division
recovers the original sum. The encoding uses $O(\log m)$ additional bits.

For arrays of total length $m$, we first encode witnesses as in
Section~\ref{sec:intro} and shift finite entries of both arrays by the
same constant to make them nonnegative. We use a sentinel larger than
twice the largest shifted finite entry (or one if all entries are
infinite) for infinite and out-of-range entries.

Put $s=\lceil\sqrt m\rceil$. For the resulting arrays $F,G$, form
the $s\times s$ matrices
\[
 A_{q,r}=F[qs+r],\qquad D^{(a)}_{r,b}=G[as+b-r],
 \qquad 0\le q,r,a,b<s .
\]
Compute the $s$ min-plus products $C^{(a)}=A\otimes D^{(a)}$,
using the matrix encoding above and decoding the product entries.
For each output index $k=us+b$ with $0\le b<s$, we have
$u<s$ since $k<m\le s^2$. Treating values at least the sentinel
as infinite, we obtain
\[
 (F\oplus G)[k]=\min_{0\le q\le u} C^{(u-q)}_{q,b}.
\]
Indeed, each contributing first index has a unique expression
$i=qs+r$ with $q\le u$ and $0\le r<s$, and its partner is
$k-i=(u-q)s+b-r$. Conversely, every finite candidate on the right
uses two indices summing to $k$. The $s$ square products and
$O(ms)$ additional operations, including undoing the shift and
decoding witnesses, cost $\Oh(s^{3.9997}B)=\Oh(m^{1.99985}B)$ bit operations.
Taking $\varepsilon=10^{-5}d$ in Theorem~\ref{thm:main} proves
the deterministic bound.

For the randomized bound, Zhou~\cite[Lemma~3.6 and Appendix~B]{zhouknap}
gives witnessed integer convolution with
$\rho=1.9601397040925$ and a polynomial factor in $B$ at constant
error probability. The same choice of slack gives the randomized bound.
\end{proof}

\section{Exponent \texorpdfstring{$2d$}{2d} with a factor polynomial in the input length}\label{sec:typed}
Theorems~\ref{thm:direct} and~\ref{thm:main} keep the input length
additive. If a factor polynomial in $L$ is acceptable, the direct
implementation can avoid both the cubic term and the convolution
primitive, and this section shows how. Every term of order $V^3$ in
Proposition~\ref{prop:strict} is of one of two kinds. Either it
multiplies the total array size $\Oh(N^\lambda V)$ by a sweep over the
$p=O_d(V^2)$ kernel options, or it comes from about $\mathcal W$ exact
tables, each with about $V$ vector states and $O_d(V)$ increments per
group of Lemma~\ref{lem:physical}. Most kernel copies, however, are
interchangeable. We therefore store them in batches of identical copies and run the
algorithm of Section~\ref{sec:algorithm} with its free choices resolved
in a particular admissible way. Only terms quadratic in the arrays,
times a factor $Ms_{\max}$ in the tables, remain. This proves
Theorem~\ref{thm:typed}.

Throughout, $s_{\max}$ is taken after merging options with equal
columns as in Section~\ref{sec:kernel}. Merging only lowers $s_{\max}$, so
Theorem~\ref{thm:typed} holds with either definition, and
$Ms_{\max}\le L^2$. For the query analysis we assume the kernel
is nonempty.

\subsection{Twins and their intervals}\label{sec:twins}
This subsection defines the batched storage of identical copies and
shows that the number of batches stays small throughout a query.
Number the kernel copies consecutively from one in the order of
Section~\ref{sec:algorithm}, so that their identifiers lie in $[1,p]$
and remain fixed throughout the query. At the initial root the clip
reference $o_i$ is the kernel baseline, and at a lift it is $o_i=b_i$
as in Section~\ref{sec:c-graphstrip}.

Two copies outside $E$ are \emph{twins} if they agree on all the
following data whenever defined.
\begin{itemize}
\item their input group, their kernel option set and the original
columns and costs on it,
\item their current option set and the working vectors on it,
\item their entry reference $r_i^0$ and clip reference $o_i$,
\item their references for the descriptors and source in use.
\end{itemize}
Partition the copy order into individually listed copies and
\emph{twin intervals}, each a consecutive run of unlisted twins.
We store each interval by its endpoints and one copy of its data, and
we may retain a boundary even when neighbouring intervals agree.
We list individually the copies in $E$, the marks, the reserve, the
deletions $X_{\mathrm{del}}$, the selected exceptions $G_*$,
pending transfers and the fractional copies of retained LP solutions.
Listing a copy changes only its storage, so a mark alone does not
remove a copy from the current product. Write
$\Sigma_{\mathrm{tw}}$ for the sum of the kernel option-list lengths,
counted once per interval and once per individually listed copy.

\begin{lemma}[Twins in the kernel]\label{lem:kerneltwins}
The initial partition has at most $(d+1)M+d$ pieces, with
$\Sigma_{\mathrm{tw}}\le (d+1)Ms_{\max}+ds_{\max}$.
\end{lemma}
\begin{proof}
In the implementation of Section~\ref{sec:kernel}, copy $j$ of the
batch of group $g$ with baseline $s$ has the options
$\{s\}\cup\{a:\text{the run of $a$ retains at least $j$ switches}\}$.
This set changes only when $j$ passes the end of a positive run,
so there are at most $|S_g|-1$ changes. Hence the batch splits into
at most $|S_g|$ intervals, each with at most $|S_g|$ options.
The copies of a batch are consecutive in the copy order, which
sorts integral copies by group, baseline and copy index. There are at
most $d+1$ batches per group by Lemma~\ref{lem:lift}.
The at most $d$ fractional copies are listed individually, each with
at most $s_{\max}$ options.
\end{proof}

\begin{lemma}[Basic optima over twin intervals]\label{lem:twinvertex}
Consider one of the product LPs of
Sections~\ref{sec:geometry}--\ref{sec:local}, with $r'$ aggregate rows
and a bounded number of scalar variables. In each product, give each
participating listed copy its own unit simplex and replace each
participating interval of $m$ copies by one simplex of mass $m$.
Omit copies absent from that product. For two endpoint products,
aggregate each endpoint separately. A basic optimum of this LP lifts
to a basic optimum of the original LP with the same supporting price,
at most $r'$ fractional copy rows and at most $2r'$ new interval
boundaries.
\end{lemma}
\begin{proof}
All copies of an interval have identical columns and costs in the
product, so adding their rows preserves all aggregates and the
objective. Conversely, dividing a mass-$m$ row equally among its $m$
copies preserves them as well. The clip simplex of
\eqref{eq:anchorclip} and the two-option simplices for bounded scalars
remain unchanged.

Let $k_j$ count the positive entries of simplex $j$ in a basic
optimum, including the unchanged simplices in this count. There is
one equality per simplex and there are $r'$ aggregate rows, so
$\sum_j(k_j-1)\le r'$. To lift, we assign for each interval the
integral batches of Lemma~\ref{lem:lift} consecutively in input option
order, then fill the remaining rows greedily and list them
individually. In any convex decomposition, projection fixes every
aggregated row and every unchanged simplex by extremality, and the
greedy filling is then fixed cell by cell as in Lemma~\ref{lem:lift}.
Thus the lift is basic, and
every option used still minimizes adjusted cost at the same price.

For interval $j$ there are $a_j\le k_j$ nonempty integral batches
and $f_j\le k_j-1$ fractional rows, which give at most
$a_j+f_j-1\le2(k_j-1)$ new boundaries. A listed unit simplex
contributes at most $k_j-1$ fractional rows and no new boundaries.
Summing proves both bounds, also for the common refinement of the
two endpoint partitions.

To use Lemma~\ref{lem:initiallp}, represent a mass-$m$ simplex by
a unit simplex with columns and costs multiplied by $m\le p$, which
adds $O(\log(p+1))$ bits per coefficient. With the same row
denominators, the maximum absolute integer column entry grows by a
factor of at most $p$ and the number of columns cannot increase.
For $r'>0$ the determinant bound $J$ and the perturbation parameters
of Appendix~\ref{sec:initiallp} therefore satisfy
\[
 J_{\mathrm{new}}\le p^{r'}J,\qquad
 R_{0,\mathrm{new}}\le p^{r'}R_0,\qquad
 D_{\mathrm{new}}\le p^{r'(2r'+2)}D.
\]
Each new perturbation $q_{j,\mathrm{new}}$ is less than
$D_{\mathrm{new}}$, so the bit-length bounds increase by only
$O_{r'}(\log(p+1))$ and \eqref{eq:precision} still holds since
$p=O_d(V^2)$. For $r'=0$ we simply choose a cheapest option in
each simplex.
\end{proof}

The proofs of Sections~\ref{sec:geometry}--\ref{sec:algcorrect} ask
only for some basic optimum at the entry anchor, at a source, at the
$2r$ points of Lemma~\ref{c:profiles} and in the fibre test of
Lemma~\ref{c:success}. They use optimality, complementary
slackness and the bound on the number of fractional copies. The lifted
optima of Lemma~\ref{lem:twinvertex} are therefore admissible.

\begin{lemma}[Number of twin intervals]\label{lem:twincount}
At any node of one cost-threshold query the partition has at most
$(d+1)M+d+O(T)$ pieces, counting intervals and individually listed
copies. For sufficiently large $N$ there is a constant $C_d$ such that
\[
 \Sigma_{\mathrm{tw}}\le\overline\Sigma:=C_dTMs_{\max}.
\]
\end{lemma}
\begin{proof}
We start from the partition of Lemma~\ref{lem:kerneltwins}. Each
child inherits the partition for its own product, and refinements made
for one child do not affect its siblings. Likewise, we keep the partition of a stored
product, including the pretrim product $P^0$, for all later queries
on that product. A later transfer to $E$ changes only the products
from which that copy is removed.

We count all boundaries retained along one path, even if some could
later be dropped. Trimming \eqref{eq:g-trim} and the cheap sets $L_i$
use the same tests throughout an interval, and the labels
\eqref{eq:c-labels} and the lifted columns depend only on the working
vectors and the source references. A sublattice restriction installs
a descriptor without changing the option sets. Thus none of these
operations introduces boundaries once the references are fixed.

Each entry optimum $x^0$ adds $O(R)$ boundaries by
Lemma~\ref{lem:twinvertex}. At a source the optimum $x^s$, the $2r$
solutions of Lemma~\ref{c:profiles} and the fibre optimum together
add $O(R^2)$ boundaries. Their common refinement suffices for the
weights $w_i$ of \eqref{eq:c-displacementweight}, the references of
any proposed descriptor and the clip of any lift. Retaining an old
descriptor requires no new cuts. For an LP used only for its value,
price or support point, we discard any temporary refinement
immediately, and the entry optimum of a child anchor is retained only
in that child.

Listing an individual copy adds at most two boundaries. At each
source we list $O(K)$ copies in total for the marks, $G_*$,
$X_{\mathrm{del}}$ and the reserve by \eqref{eq:c-markcount},
the table count bound and Proposition~\ref{f:bad}. Only the chosen
table witness needs such a refinement, while the other entries store
predecessors and identifiers. Transfers to $E$ use already listed
copies. Whether a listed copy participates in a later LP or table
depends on its role in that computation.

By Proposition~\ref{prop:horizon} a path has $O(\ell)$ phases,
each with $D_{\mathrm{pass}}=O(\ell^6)$ passes and
$M_{\mathrm{src}}=O(\ell^R)$ sources per pass. The number of new
boundaries is therefore at most
\[
 O\bigl(\ell R+\ell D_{\mathrm{pass}}M_{\mathrm{src}}(R^2+K)\bigr)
 =O_{d,\sigma}(h\ell^{R+13})=o(T).
\]
This also covers cuts from earlier sources whose marks need not enter
the table-only set of a lift, and a temporary LP adds only $O(R)$
more. Since each piece has at most $s_{\max}$ kernel options and
$M\ge1$ for a nonempty kernel, the stated uniform bound follows.
\end{proof}

\subsection{One query on twin intervals}\label{sec:twinquery}
We now bound the cost of one cost-threshold query that works on twin
intervals instead of individual copies, and then prove
Theorem~\ref{thm:typed}.
\begin{proposition}[A query with twin intervals]\label{prop:twinquery}
Fix $\lambda>0$. The bit complexity of a query in
\eqref{eq:query-range}, including witness recovery on success, is
\begin{equation}\label{eq:twinquery}
 \Oh_{d,\lambda}\bigl(N^\lambda V^2\min\{V,Ms_{\max}\}\,b\bigr).
\end{equation}
\end{proposition}
\begin{proof}
If $Ms_{\max}\ge V$, Proposition~\ref{prop:strict} gives the bound.
Otherwise we run the steps of Section~\ref{sec:algorithm} on twin
intervals. By Lemma~\ref{lem:twincount} and \eqref{eq:KT}, for
$N\ge N_0(d,\sigma)$ we have
\[
 \Sigma_{\mathrm{tw}}\le\overline\Sigma=C_dTMs_{\max},\qquad
 C_dh^{d+5}T\le h^{2d+6},
\]
since $T=h\ell^{R+14}$ and $C_d\ell^{R+14}\le h^d$. We now revisit
the four parts of the proof of Proposition~\ref{prop:strict}.

\emph{Sweeps and structural work.} A single sweep of the kernel
initializes the partition of Lemma~\ref{lem:kerneltwins} in
$\Oh(pb)$ bit operations, within \eqref{eq:twinquery} since
$p=O_d(V^2)$. Inside a phase each sweep visits one option list
per twin interval or listed copy. Such sweeps cover entry trimming,
the clip, the active sets, the Hermite sweeps for \eqref{eq:g-affine}
and \eqref{eq:c-midpoint}, and the departures in
\eqref{eq:structcost}. A sum over copies multiplies the contribution
of each interval by its length. A greedy reserve addition takes the
first eligible copy with the chosen label among both listed copies
and intervals, splitting it off if necessary. Each sweep, including
updating the partition, costs $\Oh(\overline\Sigma b)$.
The new exceptions of Section~\ref{s:native} occur only in the
proof and require no interval splits.

\emph{LPs.} The clip \eqref{eq:anchorclip} has at most
$2\overline\Sigma$ columns by the bound at its creation, even when
used with a later partition. Each LP of Lemma~\ref{lem:twinvertex}
therefore has $q=O(\overline\Sigma)$ columns and costs
$\Oh_{d,\sigma}(\overline\Sigma\beta)$ with $\beta=\Oh(b)$, and this
includes the support LPs for spans and spanners
(Lemma~\ref{lem:spanner}). We compute $w_i$ once per piece of the
common refinement of the $2r+1$ source optima and list all marked
copies in the resulting intervals, charging their number to
\eqref{eq:c-markcount}.

By \eqref{eq:structcost} and \eqref{eq:moments}, the sweeps,
structural work and LPs together cost
$\Oh(h\mathcal W\overline\Sigma b+h\mathcal W^2b)
=\Oh(N^\lambda[VMs_{\max}+V^2]b)$, which is within
\eqref{eq:twinquery} since $Ms_{\max}<V$.

\emph{Exact cost tables.} We follow the proof of
Lemma~\ref{lem:physical} with the same moduli, copy identifiers and
processing order. For modulus $m$, an interval of at least $m$ copies
meets every residue class, and a shorter one meets a cyclic interval
of residues. Listed copies are placed individually, using only the
marks of the current source, and each copy in $E$ forms a mandatory
group. For each optional group we take a cheapest choice for each
exceptional increment over all listed copies and intervals meeting the
group. Within an attaining interval we use its first identifier of the
required residue, since all copies there offer the same increments and
costs.

An exceptional choice has count increment one, even at the reference,
while the skip contributes a separate pair $(0,0)$ of vector and count
increments. Hence an optional group has at most
\[
 1+\min\{(4N+1)^d,\Sigma_{\mathrm{tw}}\}
 = O_d(\min\{V,\overline\Sigma\})
\]
distinct pairs. The same asymptotic bound holds for a mandatory group.
The copy identifiers are unchanged, so the separation argument of
Lemma~\ref{lem:physical} applies and the group minima are exact.
An interval meets at most $2m$ groups for modulus $m\le2D$, so
summing over all moduli gives $\Oh(h^4\overline\Sigma b)$ bit
operations to form the groups. With the state bound \eqref{eq:U}
each table costs
\[
 \Oh\bigl((h^4\overline\Sigma
   +h^{d+5}V\min\{V,\overline\Sigma\})b\bigr)
 =\Oh\bigl(C_dh^{d+5}TV\min\{V,Ms_{\max}\}b\bigr),
\]
using $\overline\Sigma=C_dTMs_{\max}$ and $Ms_{\max}<V$.
Each phase builds $\ell^{O(1)}$ tables by
Proposition~\ref{prop:horizon}, so there are $\Oh(\mathcal W)$ tables.
By $C_dh^{d+5}T\le h^{2d+6}$ and \eqref{eq:moments}, the tables cost
$\Oh(N^\lambda V^2\min\{V,Ms_{\max}\}b)$.

\emph{Pairwise tests.} Horizontal packing, lattice reductions and the
enumeration of phase arrays do not depend on the copies, so they cost
$\Oh(N^\lambda V^2b)$ as before.

\emph{Correctness.} The run is an execution of
Section~\ref{sec:algorithm} in which the basic optima, the attaining
table witnesses and the greedy reserve choices are resolved as above.
It may differ from the direct implementation, which can take another
basic optimum or break a tie in a table differently. However,
Propositions~\ref{prop:correct}, \ref{prop:horizon}
and~\ref{prop:moments} use only optimality, complementary slackness,
the bound on fractional copies and the attaining property. They
therefore apply to this run, and so do the bounds above.

\emph{Witness recovery.} On success in Lemma~\ref{c:success}, take
the actual table choices on $E\cup G_*$, the references $b_i$ on
$X_{\mathrm{del}}$, the reserve witness on $\mathcal R$ and the
lifted fibre optimum on $I'$ with fractional rows rounded to $b_i$.
These sets partition the kernel copies by \eqref{eq:c-liftcopies}.
On $G_*$ the references serve only as padding. In rank zero take the
table choices on $E\cup G$ and the entry references elsewhere
(Section~\ref{s:terminal}).
One sweep expands and verifies the kernel witness, and its cost
$\Oh(pb)$ per successful query fits \eqref{eq:twinquery} since $p=O_d(V^2)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:typed}]
We use the preprocessing and reconstruction of
Section~\ref{sec:optimize}.
For a nonempty kernel, Lemma~\ref{lem:witnessopt} uses the recovered
binary witnesses to optimize in $\Oh_d(\min\{b,p\})$ queries.
Choose rational $0<\lambda<\varepsilon$. Summing \eqref{eq:twinquery}
over these queries and adding the one-time cost $\Oh_d(L+pb)$ gives
\[
 \Oh_{d,\varepsilon}\bigl(L+N^{\varepsilon}V^2\min\{V,Ms_{\max}\}b^2\bigr).
\]
Since $V=N^d$, this is the claimed bound, and $Ms_{\max}\le L^2$ gives
the second form. No step uses a convolution primitive.
\end{proof}

The remaining quadratic terms have two sources. Each of about $V$
exact tables is indexed by the full correction box of about $V$
vector states, and horizontal packing compares pairs of records in
each phase array. For bounded integer programming, which is the case of
\eqref{eq:problem} in which every group has the two options $0$ and one
column, Jansen and Schumacher~\cite{js} index their tables by a
neighbourhood of an anchor and group nearby targets by a weighted cover
instead of pairwise packing. Their bound has exponent
$(1+\eta)d$ for every fixed $0<\eta\le1$.

\section{Applications to scheduling and multiple knapsack}\label{sec:applications}
This section applies Theorem~\ref{thm:main} to two problems with a
fixed number of unrelated machines or knapsacks. Each job or item type
$g$ has a binary-encoded multiplicity $t_g$ ($t_g=1$ for explicit
input). We write $L$ for the input bit length, and solutions are
reported as counts by type and destination.
Scheduling uses $m-1$ equalities between padded machine loads, and
knapsack uses one capacity equality per bin.

Both reductions use slack variables. A slack $s\in[0,U]\cap\Z$
with contribution $su$ and cost $cs$ is represented by a group with
prescribed sum $U$ and options $(0,0)$ and $(u,c)$ (column and cost),
where the second option has count $s$. Increasing $U$
affects neither the column bound nor the cost precision.

\subsection{Makespan on unrelated parallel machines}
There are $n$ job types and $m$ machines, and type $g$ consists of
$t_g$ independent jobs available at time zero. Each job of this type takes
a nonnegative integer time $p_{gj}$ on an eligible machine $j$ and
must be assigned to exactly one eligible machine. Each machine
runs its assigned jobs consecutively without preemption. Let $P$ be
the maximum of $1$ and all eligible processing times.

\begin{corollary}\label{cor:unrelated-makespan}
For fixed $m\ge 2$ and $\varepsilon>0$, unrelated-machine makespan
minimization with binary-encoded job multiplicities can be solved deterministically in
\[
 \Oh_{m,\varepsilon}\bigl(L+P^{2.99985(m-1)+\varepsilon}\bigr)
\]
bit operations. With error probability at most $1/3$ the exponent
can be reduced to $2.96014(m-1)+\varepsilon$.
\end{corollary}
\begin{proof}
We discard types with multiplicity zero, and if some remaining type
has no eligible machine, the instance is infeasible. Put $U=P\sum_g t_g$. For any assignment with
loads $z_1,\ldots,z_m$, we introduce $0\le s_j\le U$ and require
\[
 z_j+s_j=z_m+s_m\qquad (1\le j<m).
\]
The smallest feasible common load is then $\max_jz_j$, because every
common load is at least this large and taking $s_j=\max_hz_h-z_j$
attains it.

Take $d=m-1$, target zero and column-cost pairs
$D_j=(e_j,0)$ for $j<m$ and $D_m=(-\mathbf 1,1)$, where $e_j$ is a
coordinate vector and $\mathbf 1$ is the all-ones vector in $\Z^{m-1}$.
Type $g$ gives a group of sum $t_g$ with option $p_{gj}D_j$ for each
eligible machine $j$. The slack group for machine $j$ has sum $U$
and options $(0,0)$ and $D_j$. Their combined column and cost are
\[
 \sum_{j=1}^m(z_j+s_j)D_j
   =\bigl((z_j+s_j-z_m-s_m)_{j<m},\,z_m+s_m\bigr).
\]
Thus one call to Theorem~\ref{thm:main} minimizes the
makespan. The option coordinates and costs have magnitude at most $P$,
so $b=O(\log(P+2))$ and every fixed power of $b$ is absorbed by the
logarithmic factors. The stated bounds follow with the two fast
primitives of Section~\ref{sec:rates} and the specified slack.
Computing $U$ by balanced summation and multiplication, writing the
$m$ slack groups and recovering the schedule as counts take
$\Oh_m(L)$ bit operations.
\end{proof}

Knop and Kouteck\'y~\cite[Theorem~1]{knop-koutecky-scheduling} give an exact
fixed-parameter algorithm for unrelated machines in the maximum
processing time and the number of machine types. Hermelin and
Shabtay~\cite[Theorem~7 and Corollary~1]{hs} obtain additive
dependence on the job count for fixed $m$ when each job takes the
same time on all its eligible machines. For two unrelated machines
and $n$ explicitly listed jobs they give an $\Oh(nP^6)$ time bound.
Corollary~\ref{cor:unrelated-makespan}, by contrast, allows machine-dependent
processing times for any fixed $m$ and has additive dependence on
the length of the input with multiplicities encoded in binary.

\subsection{Multiple knapsack}
There are $n$ item types and $m$ knapsacks with nonnegative integer
capacities $C_j$. Each of the $t_g$ copies of type $g$ may be left
out or assigned to one eligible bin, and assignment to bin $j$ uses a
nonnegative integer weight $w_{gj}$ and earns an integer profit
$r_{gj}$. With $t_g=1$ this is the maximization form of the
generalized assignment problem. Ordinary multiple knapsack is the
special case in which all bins are eligible and each item's weight
and profit are independent of the bin~\cite{ck}. Put
$W=\max(1,\max_{g,j}w_{gj})$ and
$b_r=\lceil\log_2(2+\max_{g,j}|r_{gj}|)\rceil$, with both maxima over
eligible pairs and an empty maximum taken as zero.

\begin{corollary}\label{cor:multiple-knapsack}
For fixed $m\ge 1$ and $\varepsilon>0$, a maximum-profit packing
with binary-encoded item multiplicities can be found deterministically in
\[
 \Oh_{m,\varepsilon}\bigl(L+W^{2.99985m+\varepsilon}b_r^2\bigr)
\]
bit operations. With error probability at most $1/3$ the bound is
$\Oh_{m,\varepsilon}(L+W^{2.96014m+\varepsilon}\operatorname{poly}(b_r))$.
\end{corollary}
\begin{proof}
The instance has $d=m$ and target $(C_1,\ldots,C_m)$. Type $g$ has
prescribed sum $t_g$, with option $(0,0)$ to omit a copy and
$(w_{gj}e_j,-r_{gj})$ to use eligible bin $j$, where $e_j$ is the $j$th
coordinate vector in $\Z^m$. Bin $j$ has a slack group with prescribed
sum $C_j$ and options $(0,0)$ and $(e_j,0)$. In each feasible packing
the unused capacity supplies the slack. Conversely, dropping the
nonnegative slack gives a feasible packing, and the cost equals the
negative of the total profit.

Each capacity occurs twice, in the target and as a group sum, so
encoding and reconstruction take $\Oh_m(L)$ bit operations.
The column bound is $W$ and $b=b_r$ suffices, so
Theorem~\ref{thm:main} with the two primitives of
Section~\ref{sec:rates} gives the stated bounds.
\end{proof}

For unit multiplicities the capacity-indexed dynamic program for ordinary multiple knapsack
uses $O(nm\prod_j(C_j+1))$ state updates~\cite{gurski-rehs-rethmann}.
For bin-dependent weights and profits, G\'alvez et
al.~\cite[Appendix~E.2, proof of Lemma~53]{gap} give the corresponding
recurrence before rounding.
Corollary~\ref{cor:multiple-knapsack} can improve on this dependence
when capacities are large and individual weights are small.
For ordinary multiple knapsack with binary-encoded multiplicities and an
arbitrary number of bins, Jansen, Ohnesorge and
Schumacher~\cite[Theorem~1.4]{jos-multiple-knapsack} give a complementary bound
$w_{\max}^{O(k)}\operatorname{poly}(L)$, where $k$ is the number of
distinct item weights and $w_{\max}$ is the largest one.

For one bin and unit multiplicities, $0$--$1$ knapsack takes
$\Oh(n+W^2)$ time~\cite{bringknap,jinknap}, and for input integers of
magnitude $(n+W+2)^{O(1)}$, Zhou~\cite[Corollary~1.2]{zhouknap}
gives a randomized $\Oh(n+W^{1.961})$ time bound.

\clearpage
\begingroup
\small
\appendix

\section{Implementation of the input reduction}\label{app:input}
This appendix gives the bit-level implementation of the input reduction
of Section~\ref{sec:kernel}. It first shows how to compare long input
integers without charging the full length of a shared operand at
every comparison, and then solves the initial
product LP.

\subsection{Comparisons of long input integers}\label{sec:prefix}
The input reduction uses long costs in two ways. Many candidate switches can share
one baseline, and many LP comparisons can share one price. In either
case, charging the full length of the shared operand at every comparison
could exceed the additive input term.

\begin{lemma}[Constructing the kernel and recovering counts]\label{lem:offers}
Deduplication and sorting the runs in Section~\ref{sec:kernel} take
$\Oh_d(L+M\log N)$ deterministic bit operations. Given the basic
LP solution, the total cost including construction of the explicit
kernel, reconstruction from a kernel solution and verification is
$\Oh_d(L+pb)$.
\end{lemma}
\begin{proof}
Before solving the LP, the algorithm sorts by input group and column and
keeps a cheapest option for each key, using input order to break ties.
A sweep over equal keys compares costs by sign and length first and
reads all digits only for equal lengths, and this reading is charged
to the incoming cost. With the basic solution in hand, the algorithm
computes the batches and fractional copies of Lemma~\ref{lem:lift}.
There are at most $d$ positive entries in excess of one per group, and
their common denominator has $O_d(\log N)$ bits by
Section~\ref{sec:initiallp}. Each truncated batch length is computed once,
and the runs and their displacement keys then use $O_d(M\log(MN+2))$ bits, excluding the cost keys.

The baseline costs are sorted, and each batch receives the rank of its
cost among the distinct values $\beta_1<\cdots<\beta_k$. The algorithm
builds a balanced binary tree over the adjacent gaps, in which each
node spanning gaps $i$ through $j-1$ stores $\beta_j-\beta_i$ and its
bit length. Each difference is computed from its endpoints, and at each
depth the intervals have disjoint interiors, so each endpoint is read at
most twice. The tree takes
$\Oh_d(L)$ bit operations to build and is unnecessary for $k\le1$.

Each run is represented by its displacement, baseline cost rank,
alternative cost index and length, retaining its batch identifier for
ties. The runs are sorted by displacement, then by cost change, then by
the prescribed batch order. For equal displacements, $a-\beta_i$
and $a'-\beta_j$ are compared by comparing $a-a'$ with $\beta_i-\beta_j$, where
$a,a'$ are the alternative costs. The ranks give the sign of the latter
difference. To compare magnitudes, the algorithm decomposes the intervening gaps
into $O(\log(k+1))$ disjoint tree intervals, whose sums are nonnegative.
If any stored length exceeds the bit length of $|a-a'|$, then
$|\beta_i-\beta_j|>|a-a'|$. Otherwise the sums are added until they exceed
$|a-a'|$ or the intervals are exhausted. Thus for signed costs, including
ties, the comparison takes $\Oh(\operatorname{bits}(a)+\operatorname{bits}(a')+1)$
bit operations, where $\operatorname{bits}(a)$ denotes the bit length of $a$.

Both sorts use Batcher's sorting network~\cite{batcher}, each of whose
$O_d(\log^2(M+2))$ layers compares disjoint pairs. Each input cost
enters the baseline sort at most once and occurs as an alternative
in at most $d+1$ runs. Thus all cost comparisons in a layer, including the tree
lookups, take $\Oh_d(L)$ bit operations. The displacement comparisons
add $\Oh_d(M\log N)$ bit operations in total.

Taking the indicated prefixes and collecting the retained options
by copy identifier takes $\Oh_d(M+p)$ operations on short indices.
The copy index within a batch of retained integral copies is at most $K_0$.
Writing the retained columns and costs takes $\Oh_d(pb)$ bit operations.

For each group at most $d+1$ fixed counts need to be stored, each
at most $t_g$, and their binary lengths sum to $O_d(L)$. The fixed vector
and cost are computed by multiplying these counts by their respective
input data once and using balanced summation, with total operand
length $O_d(L)$ before summation. Subtracting the fixed vector
from $t$ gives the kernel target \eqref{eq:kernel-target}.

On success, the algorithm tallies the $O(p)$ chosen indices by input
group and option and adds these tallies to the fixed counts, returning
zeros for all discarded options. The nonnegative tallies sum to at most $p$, so
the total length of the output, including zeros, is $O_d(L+p)$.
It verifies the group sums, the target and the objective on these counts
by one multiplication per input coefficient and balanced summation,
which takes $\Oh_d(L+p)$ bit operations. No step needs to expand a group of sum $t_g$ into $t_g$ copies.
\end{proof}

The next lemma implements the parallel comparison step of parametric
search~\cite{megpar,megiddo,dyersearch}. For multidimensional search
with an oracle for the side of a hyperplane, see also
Matou\v{s}ek and Schwarzkopf~\cite{ms} and the block LP formulation
in~\cite[Theorem~2]{blocklp}. Here we also track the sum of the input lengths
across each layer of a sorting network.

\begin{lemma}[Batched affine comparisons]\label{lem:batch}
Let $m\ge1$ integer affine forms in $k$ variables have total bit
length $S$. Access to a point $x\in\R^k$ is by an oracle giving the
sign, including zero, of any integer affine form at $x$. For fixed $k$
we can determine all $m$ signs deterministically using
$\log^{O_k(1)}(m+2)$ oracle calls and $\Oh_k(S)$ additional bit
operations. Each query has length $O_k(S)$.
\end{lemma}
\begin{proof}
For $k=0$ the signs are those of the constants. Otherwise write
$x=(x',x_k)$ and resolve the forms independent of $x_k$ in one
recursive batch.
Each remaining form has the sign of
\[
       \pm(x_k-f_j(x')), \qquad f_j(u)=\frac{a_j\cdot u+b_j}{e_j},
       \qquad e_j>0,
\]
where the orientation is known. The thresholds $f_j(x')$ are sorted,
with ties broken by index, by Batcher's sorting network~\cite{batcher},
padded to a power of two with formal infinities. The network has
$O(\log^2(m+2))$ layers of disjoint comparisons, and within a layer
comparing two finite thresholds requires the sign of
\[
       e_\ell(a_j\cdot x'+b_j)-e_j(a_\ell\cdot x'+b_\ell).
\]
The entire layer is resolved recursively in $k-1$ variables, and its
oracle queries are lifted by appending a zero coefficient. Once sorted, two
binary searches using the oracle locate the thresholds strictly below
$x_k$ and those at most $x_k$. The two searches resolve all signs, even at ties.

The network permutes the original thresholds. Each enters at most
one comparison per layer, and the length of the displayed form is at
most a constant times the sum of the two input lengths. Thus every
recursive batch has length $O_k(S)$ and takes $\Oh_k(S)$ work to
form. Lengths grow by a constant factor only on descent in dimension,
and the recursion has depth $k$ and polylogarithmic branching, which
gives both bounds.
\end{proof}

\subsection{The initial product LP in near-linear bit time}\label{sec:initiallp}
Here we prove Lemma~\ref{lem:initiallp}, which supplies the optimal
basic solution of \eqref{eq:lp} used at the start of
Section~\ref{sec:kernel}. Its general form, for product LPs with a fixed
number of aggregate rows, is reused for the local product LPs of
Sections~\ref{sec:localLP} and~\ref{sec:traversal}.

Dyer~\cite{dyer} and Zemel~\cite{zemel} give linear-time algorithms
for the multiple-choice knapsack LP, and Zemel also treats its
fixed-dimensional generalization. We use the separation framework of
Norton, Plotkin and Tardos~\cite{npt} as developed for block LPs by
Cslovjecsek et al.~\cite[Section~3]{blocklp}. For a related grouped LP
see~\cite[Appendix~B]{ip}. To obtain the bit bound, we encode a tie
break with short integers and use Lemma~\ref{lem:batch} to avoid a
separate full-precision price evaluation for every option.

\begin{lemma}[A product LP in near-linear input time]\label{lem:initiallp}
For fixed $d$ and positive group sums $t_g$ encoded in binary, an optimal basic feasible
solution of \eqref{eq:lp}, or a correct LP infeasibility report, can
be obtained deterministically in $\Oh_d(L+M\log N)$ bit operations.
An unperturbed supporting dual price can also be recovered. For the
integer input it has $O_d(b+\log N)$-bit coordinates with a common
denominator bounded in terms of the resource coefficients alone.

The following version is used for local LPs. Let a product LP have
$n'$ unit simplices, $q\ge1$ option columns in total, and a fixed
number $r$ of aggregate equality rows.
Let each row, including its right-hand side, and the objective be
represented with a common positive denominator, and suppose these denominators and
the corresponding integer numerators have at most $\beta$ bits.
For total input length $S'$, the same optimality, price recovery and
infeasibility guarantees hold in
$\Oh_r(S'+q\beta)=\Oh_r(q\beta)$ bit operations.
\end{lemma}
We search once with perturbed costs, for which at any price, after
choosing one minimizing option per group, at most $d$ other options tie
across all groups. This bound makes it cheap to locate an optimal
price and to recover both a basic solution and a supporting price
for the original costs.

\paragraph{Integer data and perturbation.}
For the rational formulation, clear the denominator of each row
and of the objective separately, and use the notation of \eqref{eq:lp}
with $d=r$, $M=q$, $n=n'$ and $t_g=1$. In both formulations take
$N=\max\{2,\max_{g,s}\norm{v_g(s)}\}$ for the integer columns.
To undo the scaling, divide the value by the objective denominator
and multiply each price component by its row denominator divided by
the objective denominator. These conversions cost $\Oh_r(S'+q\beta)$
bit operations. For $d=0$ it suffices to assign each group to a
cheapest option, so henceforth $d\ge1$ and $J=d!(2N)^d$.

We adapt the integer perturbation of
Zhou~\cite[Lemma~5.1]{zhouknap}, also used in
\cite[Section~6.2, equation~(6.4)]{fasterip}. A dependence among
$d+1$ differences can involve $2d+2$ option indices.
Give the options distinct indices
$j=j(g,s)\in\{1,\ldots,M\}$ and put
\[
 R_0=1+2(d+1)J M^{2d+1},\qquad D=R_0^{2d+2},\qquad
 q_j=\sum_{a=0}^{2d+1} j^a R_0^a .
\]
Here and in Section~\ref{sec:tiles} we use the perturbed costs
$C'_{gs}=D c_g(s)+q_{j(g,s)}$. Since $2(d+1)Jj^a\le R_0-1$ for
every digit,
\[
 2(d+1)J q_j\le (R_0-1)\sum_{a=0}^{2d+1}R_0^a=D-1.
\]
Thus in any combination of at most $d+1$ cost differences with
coefficients of magnitude at most $J$, the total perturbation has
magnitude less than $D$.

Let $S$ bound the total bit length of the group sums, target,
original and perturbed costs, and resource entries padded to
$O(\log N)$ bits.

\begin{lemma}[Separating ties]\label{lem:lp-ties}\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
\item Fix any price $\pi$. In each group choose one
minimizer of $C'_{gs}-v_g(s)\cdot\pi$ as the pivot. The differences from these
pivots to all other tied minima are linearly independent across
all groups. The independence also holds on any restriction to nonempty option sets.
\item The multipliers and perturbations use $O_d(\log(MN))$ bits each.
Forming the data takes $\Oh_d(S)$ bit operations, with
$S=O_d(L+M\log(MN))$ for \eqref{eq:lp} and
$S=O_r(S'+q(\beta+\log(q+2)))$ in the rational formulation.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Suppose the differences were dependent. Then a minimal dependence
would involve at most $d+1$ difference
columns, and its coefficients can be chosen integral of magnitude at most
$J$ by taking signed maximal minors on independent rows, using
coefficient one for a zero column. Expanding this relation on the
original options gives coefficients $\alpha_j$. At least one option other than
a pivot has a nonzero coefficient, at most $2d+2$ indices occur, and
$\sum_j|\alpha_j|\le2(d+1)J$. Ties cancel the price term and give
\[
 0=D\sum_j\alpha_j c_j+\sum_j\alpha_j q_j ,
\]
where $c_j$ denotes the scaled cost at index $j$. The last sum has
magnitude less than $D$, so it vanishes by integrality. Since each
$\sum_j\alpha_j j^a$ for $0\le a\le2d+1$ has magnitude less than
$R_0$, successive reduction modulo $R_0$ and division by $R_0$
show that all these moments vanish. This is a contradiction, because
the Vandermonde matrix on the distinct indices has full column rank.

(b) The estimates follow from the definitions of $J$, $R_0$, $D$
and $q_j$. In the rational formulation $\log J=O_r(\beta)$.
\end{proof}

For the perturbed costs the dual maximizes
\[
 \varphi(\pi)=t\cdot\pi+
   \sum_g t_g\min_{s\in S_g}\bigl(C'_{gs}-v_g(s)\cdot\pi\bigr).
\]
Write $R_g(\pi)$ for the minimizing options of group $g$.
Given a price, choose a pivot $p_g\in R_g(\pi)$ and put
$w_{gs}=v_g(s)-v_g(p_g)$. Denote cost differences from the pivot by
$\Delta C'_{gs}$ and $\Delta c_{gs}$. A \emph{tie equation} is
$w_{gs}\cdot\pi=\Delta C'_{gs}$ for $s\in R_g(\pi)\setminus\{p_g\}$.

\paragraph{The price box.}
We search in
\[
 \mathcal B=[-D\varrho,D\varrho]^d,\qquad
 \varrho=2d!(2N)^{d-1}\bigl(1+\max_{g,s}|c_g(s)|\bigr).
\]
If the primal is feasible, strong duality gives an optimal price.
Fix a closed orthant containing it and a minimizing pivot in each
group there. The prices in that orthant preserving these minima form
a pointed polyhedron, even if the differences fail to span $\R^d$.
The dual is affine on it and attains its maximum at a vertex.
The vertex equations are ties and coordinate zeros, with coefficients
bounded by $2N$ and right-hand sides bounded by
$2D(1+\max_{g,s}|c_g(s)|)$, so Cramer's rule puts this vertex in
$\mathcal B$. When the primal is infeasible we can still search the
box and detect infeasibility in the final primal solve.

\paragraph{Deciding a sign from one slice.}
On a nonempty section $P$ of $\mathcal B$ defined by independent
slice equations, let $\pi_P$ maximize the tuple
\[
 F(\pi)=\bigl(\varphi(\pi),\pi_1,\ldots,\pi_d\bigr)
\]
in lexicographic order. Compactness gives existence and the price
coordinates give uniqueness. To determine the sign of $a\cdot\pi_P-h$,
we can find the range of $a\cdot\pi$ on $P$ by vertex enumeration.
A constant height or a range missing $h$ settles the sign immediately.
In the remaining case the slice $P_0=P\cap\{\pi:a\cdot\pi=h\}$ is
nonempty and has smaller dimension. The new equation is independent
of the preceding ones since $a\cdot\pi$ varies on $P$.

\begin{lemma}[Choosing a side of a slice]\label{lem:lp-side}
Given $\mu=\pi_{P_0}$ and the minimizing sets $R_g=R_g(\mu)$,
the sign of $a\cdot\pi_P-h$ can be determined by balanced summation
and a linear program with at most $2d$ variables and $O_d(1)$ constraints.
\end{lemma}
\begin{proof}
Choose pivots at $\mu$ and put $B=t-\sum_g t_gv_g(p_g)$ and
$I=\{g:|R_g|>1\}$. Consider directions $u$ with $\norm{u}\le1$
satisfying the homogeneous equations of $P$ and pointing weakly
inwards at each box facet active at $\mu$. We omit the new equality $a\cdot u=0$
so that the step can leave $P_0$. For a sufficiently short positive step
along $u$, only options in $R_g$ can minimize in group $g$. Hence
the right derivative is
\[
 \varphi'(\mu;u)=B\cdot u+\sum_{g\in I}t_g\min_{s\in R_g}(-w_{gs}\cdot u).
\]
For each $g\in I$ introduce $z_g$ and impose
\[
 -2dN\le z_g\le -w_{gs}\cdot u\qquad(s\in R_g).
\]
Maximize $(B\cdot u+\sum_{g\in I}t_gz_g,u_1,\ldots,u_d)$
lexicographically by vertex enumeration. The lower bounds follow
from the unit cube, and $t_g>0$ forces each $z_g$ to equal the
corresponding minimum. Lemma~\ref{lem:lp-ties}(a) gives
$\sum_g(|R_g|-1)\le d$, proving the size bounds.

The zero direction gives the zero tuple, and if this is optimal then
$\mu=\pi_P$. Indeed, a direction towards any point with a larger
$F$, scaled into the unit cube, would give a lexicographically
positive tuple by concavity of $\varphi$ and linearity of the
coordinates. Otherwise the maximizing direction $u$ increases $F$
for every sufficiently short positive step, since $\varphi$ is
piecewise affine. The step must leave $P_0$. Two improvements on
opposite sides would interpolate to an improvement on $P_0$, again
by concavity. Thus $a\cdot u$ has the desired sign, and no step
length is needed.
\end{proof}

\begin{lemma}[Searching for a price]\label{lem:lp-search}
For a section $P$ as above with $O_d(S)$-bit equations, one can find
$\pi_P$ and all $R_g(\pi_P)$ deterministically in $\Oh_d(S)$ bit
operations.
\end{lemma}
\begin{proof}
\emph{Finding the ties.}
Run a balanced minimum tournament in each group at the unknown price
$\pi_P$, applying Lemma~\ref{lem:batch} to each layer of affine
comparisons. Keep one representative per match, and trace back both
children at ties to recover all minimizing options. Querying the
$2d$ box inequalities identifies the active facets.

Each sign query uses the range test above. If the test is
inconclusive, the algorithm recurses on $P_0$ and applies
Lemma~\ref{lem:lp-side} to its answer. Only the incoming equations and the new slice
equation pass to this call. On a point section the range test
answers every query directly.

\emph{Finding the price.}
The normals of the slice equations defining $P$, the active box
facets and the minimizing ties span $\R^d$. Otherwise a short
two-sided segment through $\pi_P$ in a common null direction stays
in $P$ and preserves the ties and all strict inequalities against
the pivots. The tuple $F$ is affine and nonconstant along this
segment, contradicting lexicographic optimality. Thus any $d$
independent rows give $\pi_P$.

\emph{Bit cost.}
Keep the ambient price coordinates throughout. At each tournament
layer the pairs are disjoint, so their forms have total length
$O_d(S)$, independent of the slice equations. Each oracle query
has $O_d(S)$ bits by Lemma~\ref{lem:batch}. Forming $B$ takes
$\Oh_d(S)$ bit operations by balanced summation, since each $t_g$
multiplies just one vector. The range test, the LP of
Lemma~\ref{lem:lp-side} and the final price solve involve fixed-size
systems with $O_d(S)$-bit entries and solutions by Cramer's rule.
There are polylogarithmically many layers and queries per layer,
each query causing at most one recursive call of smaller dimension.
The depth is at most $d$, so the total cost is $\Oh_d(S)$.
\end{proof}

\begin{lemma}[Restoring the original costs]\label{lem:lp-restore}
Suppose a perturbed price $\pi'$ is determined by $d$ independent
equations, each a minimizing tie or an active box equation
$\pi'_i=\pm D\varrho$. Solve the same system with right-hand sides
$\Delta c_{gs}$ and $\pm\varrho$, respectively. At the resulting price
$\pi$ every option in $R_g(\pi')$ minimizes the original adjusted
cost in group $g$. The coordinates of $\pi$ have a common denominator
at most $J$.
\end{lemma}
\begin{proof}
Let $H$ be the coefficient matrix and $m=|\det H|\le J$.
For any option $s$ of group $g$, consider the integer
\[
 L_{gs}=m\bigl(\Delta c_{gs}-w_{gs}\cdot\pi\bigr).
\]
By Cramer's rule the coefficients of the right-hand sides in
$m w_{gs}\cdot\pi$ are, up to sign, determinants obtained by replacing
one row of $H$ by $w_{gs}$, each of magnitude at most $J$.
Thus the error in the scaled slack involves at most $d+1$ perturbed
cost differences with coefficients of magnitude at most $J$, since
the box equations scale exactly. Our perturbation bound gives
\[
 0\le m\bigl(\Delta C'_{gs}-w_{gs}\cdot\pi'\bigr)
   =D L_{gs}+\epsilon_{gs},\qquad |\epsilon_{gs}|<D .
\]
Integrality gives $L_{gs}\ge0$, with equality for every perturbed
minimum, and the price denominator divides $m$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:initiallp}]
Apply Lemma~\ref{lem:lp-search} to $\mathcal B$, obtaining $\pi'$
and its minimizing sets $R_g$. Choose pivots $p_g\in R_g$ and solve
\[
 \sum_g\sum_{s\in R_g\setminus\{p_g\}}w_{gs}x_{gs}
    =t-\sum_g t_gv_g(p_g).
\]
Set all untied masses to zero and give each pivot the remaining
mass of its group. Reject on inconsistency or any negative mass,
including a negative pivot mass. If the primal is feasible then
$\pi'$ is globally optimal for the perturbed dual by the box bound,
and complementary slackness guarantees a feasible solution supported on
the $R_g$. The displayed columns are independent by
Lemma~\ref{lem:lp-ties}(a), so this solution is unique on that
support and the checks pass. Conversely, passing the checks gives
a feasible solution, which is basic by the same independence after
eliminating the pivot masses.

At the root the independent rows determining $\pi'$ consist only
of ties and box equations. Lemma~\ref{lem:lp-restore} therefore gives
a supporting price for the original costs, proving optimality of
the computed solution. For the integer input the price coordinates
have $O_d(b+\log N)$ bits by Cramer's rule and the bound on $\varrho$.
The perturbation is independent of the group sums.

A nonsingular minor on the $k\le d$ displayed columns gives a common
mass denominator at most $k!(2N)^k\le J$, using one if $k=0$.
Each group has at most $d+1$ positive masses, each at most $t_g$.
Forming the right-hand side, solving the fixed-size systems and
writing all masses therefore take $\Oh_d(S)$ bit operations.
Lemma~\ref{lem:lp-ties}(b) and undoing the scalings give both claimed
time bounds.
\end{proof}

\section{The integer fibre test and additive inputs}\label{app:additive}
We first give the lattice rounding argument for Section~\ref{sec:c-fibre}
and then prove the additive results used in Section~\ref{sec:structure}.

\subsection{An integer point or a direction of bounded width}\label{sec:f-oracles}

This subsection shows how to find, in the fibre of
Section~\ref{sec:c-fibre}, an integer point or a nonzero integral
functional of bounded width.
We use the same basis estimate for this rounding and for boxing.
Let $b_1,\ldots,b_k$ be an LLL-reduced basis of a full lattice in
$\mathbb R^k$, with dual rows $\varphi_j$. Replacing $b_j$ by a unit
vector $x$ multiplies the determinant by $\varphi_j x$. Maximizing
the absolute determinant over $x$ and applying Hadamard's inequality gives
\begin{equation}\label{eq:reduced-cofactor}
 \|b_j\|_2\|\varphi_j\|_2
 \le\frac{\prod_i\|b_i\|_2}{|\det[\,b_1\ \cdots\ b_k\,]|}
 \le\omega_k ,
\end{equation}
where $\omega_k$ bounds the orthogonality defect in dimension $k$
\cite{lll}. For rational input we clear one common denominator
before reduction and divide the resulting basis by it afterwards,
and this scaling preserves \eqref{eq:reduced-cofactor}.

We specialize the lattice rounding step of Lenstra's method~\cite{lenstra}
to the fibre \eqref{eq:c-fibre}, following the bounded-width alternative
of~\cite[Lemma~10.1]{ip}. The offset box lets us round the spanner
before lattice reduction while keeping the fibre itself exact.

\begin{lemma}[Integer point or bounded width]\label{f:pointorthin}
Suppose $\Gamma'=\Gamma$ in Section~\ref{sec:c-fibre}. In the fibre
$\mathcal K$ of \eqref{eq:c-fibre} one can find an integer point or
a nonzero integral functional on the kernel lattice whose width on
$\mathcal K$ is bounded in terms of $k=e-r$ alone. This takes
$O_{d,\sigma}(1)$ support LPs and $\Oh_{d,\sigma}(\beta)$ additional
bit operations, with $\beta$ as in \eqref{eq:precision}.
\end{lemma}
\begin{proof}
\emph{Lattice and radii.}
Write $E_0=\ker\Phi$ and $\Lambda_0=E_0\cap\Z^e$.
By \eqref{eq:c-halfcollar} and congruence, the affine hull of
$\mathcal K$ meets $\Z^e$ in a coset $a+\Lambda_0$. In label
coordinates,
\[
 z_0+hB_{E_0}\subseteq\mathcal K\subseteq(p+h)\mathcal C ,
\]
where $B_{E_0}$ is the Euclidean unit ball in $E_0$. Indeed, each
box half-width is at least one, and each point of the fibre is a sum
of at most $p$ mean labels in $\mathcal C$ by \eqref{eq:c-labels}
and an offset in $h\mathcal C$. By $p=O_d(V^2)$, the box count in
Lemma~\ref{f:chart} and \eqref{eq:f-incoming}, the
outer radius is polynomial in $N$. The same holds for the entries of
$\Phi$ by the decoder formula in that lemma and the short working
differences of Appendix~\ref{sec:localLP}. Thus $t_{\mathrm{fib}}=\Phi z_0$
is polynomially bounded and is integral by congruence. Fixed-rank normal forms
give $a$ and a basis of $\Lambda_0$ with $O_{d,\sigma}(\log N)$ bits
per entry. If $k=0$, return $a$.

\emph{Short directions.}
Use opposite support LPs on $\mathcal K$ to obtain a $2$-barycentric
spanner $z_j=x_j-y_j$ of $\mathcal K-\mathcal K$, with
$x_j,y_j\in\mathcal K$ (Lemma~\ref{lem:spanner}). Put
$c=(2k)^{-1}\sum_j(x_j+y_j)$ and $C=\conv\{\pm z_j\}$.
Replacing $x_j$ by $y_j$ or vice versa in this average gives
$c\pm z_j/(2k)\in\mathcal K$. Hence by \eqref{eq:g-spanner},
\[
 C/(2k)\subseteq\mathcal K-c\subseteq\mathcal K-\mathcal K
 \subseteq2kC,\qquad (h/k)B_{E_0}\subseteq C .
\]
Round each $z_j$ to the nearest integer in each label coordinate,
then project orthogonally onto $E_0$ to obtain $q_j$. The projection
$I-F^\top(FF^\top)^{-1}F$, where $F$ consists of a maximal independent
set of rows of $\Phi$, has $O_{d,\sigma}(\log N)$ bits per entry,
and so do the $q_j$. Projection cannot increase the error, so
$\|q_j-z_j\|_2\le\sqrt e/2$. For large $N$, $h\ge k\sqrt e$, so
the error lies in $(h/(2k))B_{E_0}\subseteq C/2$. The support
estimate of Section~\ref{sec:g-bodies} now gives
\[
 C/2\subseteq C'=\conv\{\pm q_j\}\subseteq2C,\qquad
 C'/(4k)\subseteq\mathcal K-c\subseteq4kC'.
\]

\emph{Lattice reduction.}
Let $Q=[q_1\ \cdots\ q_k]$ and $A=4k^2 Q^{-1}$, with the inverse
taken on $E_0$. Since $Q^{-1}C'$ is the unit $\ell_1$ ball,
$A(\mathcal K-c)$ contains the $\ell_1$ ball of radius $k$ and lies
in the $\ell_1$ ball of radius $16k^3$. Thus its Euclidean inner
and outer radii are at least one and at most $16k^3$, respectively.
Reduce a basis of $A\Lambda_0$ by LLL. If $\|b_j\|_2\ge1/k$ for some
reduced basis vector, then $\|\varphi_j\|_2\le k\omega_k$ by
\eqref{eq:reduced-cofactor}. Thus $\varphi_j A$ is nonzero, integral
on $\Lambda_0$ and has width at most $32k^4\omega_k$ on $\mathcal K$,
measured on differences of fibre points.

Otherwise round the coordinates of $-A(a-c)$ in the reduced basis
to the nearest integers. The resulting vector $v\in A\Lambda_0$
satisfies $\|v+A(a-c)\|_2\le\frac12\sum_j\|b_j\|_2<1/2$.
Thus $a+A^{-1}v$ is an integer point of $\mathcal K$.
Only logarithmic-bit data enter normal forms and lattice reduction,
so both take polylogarithmic time in fixed dimension. The remaining
fixed-size arithmetic, including the exact translation by $c$, costs
$\Oh_{d,\sigma}(\beta)$ by Lemma~\ref{lem:spanner} and \eqref{eq:precision}.
\end{proof}

\subsection{Long sumsets, box filling and integer coordinates}\label{sec:f-additive}
Theorem~\ref{f:additive} has two uses. Its first part controls
sumset growth (Lemma~\ref{f:growth}) and bounds the box of the
coordinates we compute in Lemma~\ref{f:scalarlabels}. Its second part fills the
reserve box in Theorem~\ref{f:reserve}.

A centred generalized arithmetic progression (GAP) is
$\rho_{\mathrm{G}}(B\cap\Z^e)$, where $B$ is a symmetric integer box and
$\rho_{\mathrm{G}}:\Z^e\to\Z$ is a homomorphism. It is $t$-proper if $\rho_{\mathrm{G}}$ is
injective on $tB\cap\Z^e$.

\begin{theorem}[Long sumsets and dense-box filling]\label{f:additive}
The following two additive-combinatorial results are used.
\begin{enumerate}
\item For each $\alpha>0$ there are $e_\alpha,c_\alpha>0$ and a
threshold $H_\alpha$ with $c_\alpha H_\alpha^\alpha\ge1$ such that, if
$0\in Z\subseteq[0,H_0]\cap\Z$ and
$s\ge\max\{H_0,H_\alpha\}^\alpha$, a centred GAP $P$ of rank at most
$e_\alpha$ contains $Z$, the dilate $\lfloor c_\alpha s\rfloor P$ is
proper, and a translate of it lies in $sZ$. In particular
$\lfloor c_\alpha s\rfloor\ge1$.
\item For each rank $e$ and density $c>0$ there are constants
$\gamma_{\mathrm{add}}>0$ and $k_0$ with the following property. Let $B$ be an
integer box whose coordinate lengths are at least $k_0$. If $k\ge k_0$
sets $Y_j\subseteq B\cap\Z^e$ satisfy $0\in Y_j$, $\lat(Y_j)=\Z^e$ and
$|Y_j|\ge c|B\cap\Z^e|$, then
\[
 a+(\gamma_{\mathrm{add}}kB\cap\Z^e)\subseteq Y_1+\cdots+Y_k
\]
for some $a\in\Z^e$.
\end{enumerate}
\end{theorem}

Both results are due to Conlon, Fox and Pham
\cite[Lemmas~2.15, 2.22 and Corollary~2.24]{cfp}.
Chen, Mao and Zhang \cite[Theorem~2.A and Lemma~2.D]{cmz} give the
forms stated here. For the first part, in \cite[Corollary~2.24]{cfp}
take $n=\max\{s,H_0+1\}$ and a fixed $\beta>\max\{1,1/\alpha\}$,
so that $n\le s^\beta$ for large $s$. The bounded-rank progression in
that proof has a coefficient box containing zero, which need not be
symmetric \cite[Definition~2.5]{cfp}. Rounding its endpoints inward to
integers gives a box $B_0$, which preserves the integer points and only
shrinks its dilates, and we use the symmetric box $B_0-B_0\supseteq B_0$ instead.
For integral $M$, the box $M(B_0-B_0)$ is an integer translate of
$2MB_0$. Thus halving the dilation constant and rounding down
preserves both properness and the translated inclusion.

In the second part, integer generation implies
the reducedness condition of \cite{cfp} in every finite coordinate
quotient, since a coset containing zero and all generators must be the
whole quotient. Real spanning alone is insufficient.

\begin{lemma}[Doubling the number of summands]\label{f:growth}
For every $\alpha>0$ there is an integer $C_{\mathrm{dbl}}\ge3$ such
that for $H\ge1$, $0\in Z\subseteq[-H,H]\cap\Z$ and
$h\ge F(\alpha)(2H)^\alpha$ we have
\[
 |tZ|\le C_{\mathrm{dbl}}|sZ|
 \quad\text{for integers }\lceil\sqrt h\rceil\le s\le t\le\min\{2s,2h\}.
\]
\end{lemma}
\begin{proof}
Apply the first part of Theorem~\ref{f:additive} to
$Z-\min Z\subseteq[0,2H]$ at scale $s$ with exponent $\alpha/2$.
Since $s\ge\sqrt h$, a sufficiently large $F(\alpha)$ covers the threshold.
If $B$ is the coefficient box of the resulting progression of rank $k$,
properness and the translated inclusion give
\[
 |sZ|\ge |MB\cap\Z^k|,\qquad M=\lfloor c_{\alpha/2}s\rfloor.
\]
Also $|tZ|\le |tB\cap\Z^k|$. Since $t\le2s$, the ratio $t/M$ and
the rank $k$ are bounded in terms of $\alpha$. Comparing the numbers
of integer points in each coordinate proves the claim.
\end{proof}

The next lemma constructs the box for the labels in
Lemma~\ref{f:scalarlabels}.

\begin{lemma}[Boxing in the entire lattice]\label{f:boxing}
If an origin-symmetric rational body $\mathcal K$ contains $e$ independent
points of a full lattice $\Lambda$, a basis box $\mathcal C$ of the entire
lattice can be constructed with integer half-widths at least one and
\[
 \mathcal K\subseteq \mathcal C\subseteq F(e)\mathcal K.
\]
For a finite convex hull given by its vertices or a rational
optimization oracle, the construction uses a barycentric spanner
(Lemma~\ref{lem:spanner}), one lattice reduction, and rounding.
\end{lemma}
\begin{proof}
The case $e=0$ is immediate. In spanner coordinates scaled by $e$,
$\mathcal K$ contains the unit ball and lies in a ball of radius
$2e^2$ by \eqref{eq:g-spanner}. Reduce a basis $b_j$ of the
transformed lattice and let $\varphi_j$ be the dual rows. The support
$s_j=\max_{x\in\mathcal K}\varphi_j x$ is at least one, since
$\mathcal K$ is symmetric and contains independent lattice points on
which $\varphi_j$ takes integer values, some nonzero. Thus
$\lceil s_j\rceil\le2s_j\le4e^2\|\varphi_j\|_2$.
The basis box with these rounded half-widths contains $\mathcal K$.
By \eqref{eq:reduced-cofactor} its radius is at most
\[
 \sum_j\lceil s_j\rceil\|b_j\|_2\le4e^3\omega_e .
\]
The inner ball gives the second inclusion after undoing the change
of coordinates.
\end{proof}

\begin{lemma}[Integer coordinates from short sums]\label{f:scalarlabels}
Fix $\alpha>0$. Let $H\ge1$, $0\in Z=-Z\subseteq[-H,H]\cap\Z$ and
$h\ge F(\alpha)(2H)^\alpha$ as in Lemma~\ref{f:growth}.
In $\Oh_\alpha(h|hZ|^2)$ bit operations on short integers one can
construct labels $u(z)\in\Z^e$ and
a box $\mathcal C=\prod_{j=1}^e[-n_j,n_j]$ with integer $n_j\ge1$ such that
\[
 \lat u(Z)=\Z^e,\qquad u(0)=0,\qquad
 2\conv u(Z)\subseteq\mathcal C\subseteq F(e)\,2\conv u(Z),
\]
with $F(e)$ from Lemma~\ref{f:boxing}.
Here $e\le F(\alpha)$ and $|h\mathcal C\cap\Z^e|\le F(\alpha)|hZ|$.
Let $\mathcal F$ be the space of functions $f:Z\to\Q$ with $f(0)=0$
that preserve equalities of sums of at most $2h$ elements of $Z$ on
each side. Every coordinate of $u$ lies in $\mathcal F$, and every
$f\in\mathcal F$ has the form $f(z)=\lambda\cdot u(z)$ for some
$\lambda\in\Q^e$.
\end{lemma}
\begin{proof}
We build the labels by adjoining one pair $\pm z$ at a time.
First we prove a box bound for \emph{any} integer labels generating
$\Z^e$ whose coordinates form a basis of $\mathcal F$, and applying it
after each pair will keep the coordinates short. For $Z=\{0\}$ take
$e=0$ and the zero-dimensional box. Assume henceforth that $Z\ne\{0\}$.

\emph{A progression at scale $h$.}
We apply the first part of Theorem~\ref{f:additive} at scale $h$ to
$Z-\min Z\subseteq[0,2H]$. The hypothesis $h\ge F(\alpha)(2H)^\alpha$
covers its threshold, and we may assume $M:=\lfloor c_\alpha h\rfloor\ge2$.
Write $B$ for the symmetric coefficient box in dimension $k\le e_\alpha$
and $\rho_{\mathrm{G}}$ for the progression map. Subtracting the
coordinates of $-\min Z$ from those of $z-\min Z$ gives
$b_z\in2B\cap\Z^k$ with $\rho_{\mathrm{G}} b_z=z$ and $b_0=0$. Undoing the
shift, $\rho_{\mathrm{G}}$ is injective on $MB\cap\Z^k$ and
$a+\rho_{\mathrm{G}}(MB\cap\Z^k)\subseteq hZ$ for some integer $a$.

\emph{Linearity on the progression.}
Take $f\in\mathcal F$. Summing $f$ along any
representation of a point in $hZ$ by $h$ terms gives a well-defined function
$\bar f$ on $hZ$. On the grid $MB\cap\Z^k$ the function
$v\mapsto\bar f(a+\rho_{\mathrm{G}}v)$ is affine. Indeed, cross-adding
the endpoints of two parallel unit steps gives equal sums of at most
$2h$ terms on each side, so the two increments agree. Since
$b_z\in2B\subseteq MB$ and a representation of $a$ followed by $z$
uses $h+1\le2h$ terms, we have
\[
 f(z)=\bar f(a+\rho_{\mathrm{G}}b_z)-\bar f(a).
\]
Thus $f(z)$ is a linear form in $b_z$, so $e=\dim\mathcal F\le k$.

\emph{A uniform bound on the box.}
Fix such a labelling $u$ and write $u(z)=Lb_z$ for a linear map
$L:W\to\Q^e$ on $W=\operatorname{span}_{\Q}\{b_z:z\in Z\}$.
For each defining equality of $\mathcal F$, subtract the corresponding
sums of $b_z$. Choose a basis $r_1,\ldots,r_s$ of the span of these
differences from among them, so $r_i\in8hB\cap\Z^k$. We have
\[
 \ker L=\operatorname{span}_{\Q}\{r_1,\ldots,r_s\}.
\]
Indeed, a linear form on $W$ vanishes on all $r_i$ exactly when its
values on the $b_z$ define a function in $\mathcal F$, since $b_0=0$.
Such forms are precisely the linear combinations of the rows of $L$,
as the $b_z$ span $W$.

The labels are odd by the relations $z+(-z)=0$ and generate $\Z^e$.
Apply Lemma~\ref{f:boxing} to $2\conv u(Z)$ in $\Z^e$, and express
the labels and $L$ in the resulting lattice basis. This preserves
the kernel and gives a box $\mathcal C$ as in the statement.

Fix $x\in h\mathcal C\cap\Z^e$. We seek a small integral preimage
of $x$ under $L$. Since the labels generate $\Z^e$, write
$x=\sum_z n_z u(z)$ with $n_z\in\Z$, giving an integral preimage
$w_0=\sum_z n_z b_z$. Since $x\in 2F(e)h\conv u(Z)$ and $b_z\in2B$,
the same construction with a scaled convex combination gives a
real preimage $w\in4F(e)hB$. Over the reals the $r_i$ still span
the kernel, so we can write
$w_0-w=\sum_i\lambda_i r_i$ and round to obtain
\[
 w'=w_0-\sum_i\operatorname{round}(\lambda_i)r_i
 \in (4F(e)+4s)hB\cap\Z^k,\qquad Lw'=x.
\]
Distinct $x$ give distinct $w'$. Since $k,s,e$ and $h/M$ are
bounded in terms of $\alpha$, comparison of the integer points in
each coordinate and properness on $MB$ give
\[
 |h\mathcal C\cap\Z^e|\le F(\alpha)|MB\cap\Z^k|
 \le F(\alpha)|hZ|.
\]

\emph{Adjoining one pair.}
For $0\in A=-A\subseteq Z$, let $\mathcal F_A$ be the function space
with the same $2h$ limit on $A$. Maintain labels $u_A$ generating
$\Z^e$ whose coordinates form a basis of $\mathcal F_A$, where $e$
now denotes its dimension. In an ordered dictionary store for each
$x\in(2h)A$ the minimum number $d_A(x)$ of summands and the sum
$Y_x$ of their labels. This sum is independent of the representation
of length at most $2h$. Start with $A=\{0\}$, $d_A(0)=0$ and the
empty label vector.

To adjoin $\pm z$ with $z\in Z\setminus A$, give the old elements
provisional labels $(u_A(a),0)$ and the new elements
$\pm\mathbf e_{e+1}$, viewed as columns.
For each old key $x$ and each integer $q$ with
$d_A(x)+|q|\le2h$, send to the new key $s=x+qz$ the candidate
\[
 \text{length } d_A(x)+|q|,\qquad
 V_{x,q}=\begin{pmatrix}Y_x\\ q\end{pmatrix}.
\]
Process the candidates in one pass, starting with an empty matrix
$D$ and keeping at each key a shortest candidate $V_s$ seen so far.
When another candidate arrives there, append $V_{x,q}-V_s$ to $D$
if it is independent of the current columns, and then replace $V_s$
if the new candidate is shorter.

Every function in $\mathcal F_{A\cup\{\pm z\}}$ has the form
$\lambda u_A$ on $A$ and takes values $\pm t$ at $\pm z$.
For such proposed values the exact condition is
\[
 (\lambda,t)D=0.
\]
Indeed, the comparisons connect all candidates at each key, even
when the shortest candidate changes, and each candidate represents an
allowed sum. Conversely, in any allowed sum cancel opposite new
terms and replace the old terms by a shortest representation of
their sum. This preserves the key and the sum of proposed values
without increasing the length. Thus the comparisons impose all
required equalities and the stored lengths are minimal.

\emph{Updating the integer labels.}
Let $r=\rank D$. Use unimodular row operations to clear all but
the first $r$ rows of $D$.
If $P$ consists of the last $e+1-r$ rows of the transformation
matrix, then
\[
 \operatorname{row}_{\Q}P=\{\mu:\mu D=0\},\qquad
 P\Z^{e+1}=\Z^{e+1-r}.
\]
The first equality follows by dimension and the second by
unimodularity. Applying $P$ to the provisional labels gives labels
whose coordinates form a basis of the new function space.
These labels generate $\Z^{e+1-r}$ because the provisional labels
generate $\Z^{e+1}$. Store $PV_s$ as the new label sum at each key.

After each pair apply Lemma~\ref{f:boxing} in the new integer lattice
and express all labels and stored sums in the resulting basis.
At $A=Z$ this gives $u$ and $\mathcal C$. Counting keys with
$d_Z(x)\le h$ also gives $|hZ|$.

\emph{Bit lengths and work.}
Each intermediate $A$ satisfies the hypotheses with the same $h,H$,
so the dimension and box bounds apply at every stage.
Since $|hA|\le2hH+1$, each integer half-width, each label coordinate
and each sum of at most $2h$ labels has $O_\alpha(\log(hH+2))$ bits
after the basis change. Independence is tested by fixed-size minors,
keeping the original difference columns, and entries below each
pivot are cleared by two-row extended Euclidean operations. There are only
$O_\alpha(1)$ such row transformations, each increasing bit lengths
by at most a constant factor, so the inputs to the next box
construction are short as well.

By Lemma~\ref{f:growth} there are at most
$|(2h)Z|\le C_{\mathrm{dbl}}|hZ|$ keys at each stage. Each support
query scans the labels, so the box construction and change of all
coordinates cost $\Oh_\alpha(|hZ|)$ per stage. There are at most
$|Z|\le|hZ|$ stages and at most $4h+1$ candidates per old key,
which gives $\Oh_\alpha(h|hZ|^2)$ bit operations in total.
\end{proof}

For the passage to working vectors, fix the exponent
\begin{equation}\label{eq:f-alpha}
 \alpha=\frac{1}{4R^2}.
\end{equation}

\begin{corollary}[Short sums of working vectors]\label{f:vectorlabels}
Let $Z$ be a finite set of integer vectors of rank $r<R$ with $0\in Z$ and
$\Psi(Z)\le d!(2N)^d$. For $h=\lceil N^\sigma\rceil$ and sufficiently
large $N$, the doubling bound of Lemma~\ref{f:growth} holds for $Z$
with $C_{\mathrm{dbl}}$ depending only on $d$ and $\sigma$.
If $Z=-Z$, the structural conclusions of Lemma~\ref{f:scalarlabels} hold with
$\mathcal F$ defined by equalities of vector sums. In particular,
for vectors with $O_{d,\sigma}(1)$ entries of $O_{d,\sigma}(\log N)$ bits,
the construction takes $\Oh_{d,\sigma}(h|hZ|^2)$ bit operations.
\end{corollary}
\begin{proof}
Rank zero is immediate. In a basis of $\lat Z$, let $D_{\mathrm{col}}$ consist of
any $r$ independent columns of $Z$. The map $T=\operatorname{adj}(D_{\mathrm{col}})$
is injective, and each entry of $Tz$ for $z\in Z$ is a column
replacement determinant of absolute value at most $\Psi(Z)$.
Set
\[
 B_{\mathrm{dig}}=4h\,d!(2N)^d+1,\qquad
 \chi(z)=\sum_{j=1}^r (Tz)_j B_{\mathrm{dig}}^{j-1},\qquad H=B_{\mathrm{dig}}^r .
\]
In sums of up to $2h$ vectors, all digits lie in
$[-(B_{\mathrm{dig}}-1)/2,(B_{\mathrm{dig}}-1)/2]$, so successive reduction modulo $B_{\mathrm{dig}}$ recovers
them uniquely. Thus $\chi$ is injective on $(2h)Z$ and
$\chi(Z)\subseteq[-H,H]$. With $\alpha$ from \eqref{eq:f-alpha},
$r(1+d/\sigma)<R^2$ gives
\[
 F(\alpha)(2H)^\alpha
 =O_{d,\sigma}\bigl(h^{\alpha r(1+d/\sigma)}\bigr)
 =O_{d,\sigma}(h^{1/4})\le h
\]
for large $N$. Apply both scalar lemmas to $\chi(Z)$, the second
when $Z$ is symmetric. All sumset sizes up to $2h$ and all defining
equalities of $\mathcal F$ are preserved in both directions.
The construction can therefore use vector sums directly as dictionary
keys, with the same bit bound.
\end{proof}

\section{Computing the exact cost table by dynamic programming}\label{sec:physical}
At a marked source and in rank zero, both implementations use the
choices, count bounds and lookup \eqref{eq:f-key} of
Section~\ref{sec:f-roles}, and in rank zero the marked set is empty.
This appendix describes the separating partitions and the dynamic
program that compute the table, while Section~\ref{sec:conv-tables}
performs the same updates by witnessed convolution.

\paragraph{One counter for both bounds.}
Process the marked copies first, then the unmarked copies outside
$E$, then the mandatory copies in $E$. Count one for every exceptional
choice, even if $a_i=b_i$, and zero for a skip or a mandatory choice.
While processing marked copies, the count is $|G\cap\mathcal H|$
for the prefix, so bound it by $\min\{K,\lfloor h/4\rfloor\}$.
No later group can add a marked exception, and the same counter
then continues with bound $K$ to enforce $|G|\le K$.

A mandatory column has norm at most $N$, and an exceptional choice
adds a difference of norm at most $2N$.
Thus every retained prefix has norm at most
$N|E|+2NK\le R_E:=2N(|E|+K)$. By Proposition~\ref{prop:horizon},
$|E|+K\le T$, so the number of vector states satisfies
\begin{equation}\label{eq:U}
 (2R_E+1)^d\le U:=(4NT+1)^d=\Oh_{d,\sigma}(Vh^d).
\end{equation}
Including the counter gives at most
$U(K+1)=\Oh_{d,\sigma}(Vh^{d+1})$ states.
The table always uses original columns, even in descendants of a
lift. A lookup outside the vector box returns $+\infty$.

\paragraph{Separating partitions.}
We use colour-coding~\cite{ayz} to give the copies in any small
exception set distinct colours in at least one partition. For general
deterministic families of separating partitions,
see the splitters of Naor, Schulman and Srinivasan~\cite{nss}.
Related applications separate summands in subset
sum~\cite[Lemma~3.1]{bringmann} and active blocks in $n$-fold
augmentation~\cite{jlr}. Here every option of a copy receives the
same colour, and we take the minimum for each cell over a deterministic
family of partitions. The residue construction uses the product of
differences argument of Fredman, Koml\'os, and Szemer\'edi~\cite[Lemma~2]{fks}
with all small moduli in place of primes.

\begin{lemma}[Computing the exact cost table]\label{lem:physical}
For fixed $E$, references, marks and count bounds,
the complete table and attaining witnesses can be computed deterministically in
\[
 \Oh_{d,\sigma}\bigl((h^2p+h^{d+5}V^2)b\bigr)
\]
bit operations.
\end{lemma}
\begin{proof}
The kernel copies receive distinct numbers in $[1,p]$ once and keep
them as $E$ changes, and each copy in $E$ forms its own mandatory group.
For $K=0$ these are the only groups. Otherwise put
\[
 D=1+\binom K2\lceil\log_2(p+1)\rceil .
\]
For each modulus $m=1,\ldots,2D$, group the copies outside $E$ by
their residue modulo $m$ and whether they are marked. This gives
at most $2m$ optional groups, and in each the algorithm either skips
the group or chooses one exceptional option.

Every set of at most $K$ such copies lies in distinct groups for
some modulus. Indeed, the product of the absolute differences of
their indices over all unordered pairs is positive and less than
$2^D$, with empty product one. If a collision occurred for every
modulus, the product would be divisible by
\[
 \operatorname{lcm}(1,\ldots,2D)\ \ge\ \binom{2D}{D}\ \ge\ 2^D .
\]
For the first inequality, the binomial coefficient divides the least
common multiple. For each prime $q$ its exponent in the binomial
coefficient is the sum over $j\ge1$ of
$\lfloor 2D/q^j\rfloor-2\lfloor D/q^j\rfloor$, each term at most one
and zero for $q^j>2D$. The second inequality follows by multiplying
$(D+j)/j\ge2$ for $1\le j\le D$.

\emph{Group updates.}
Within each group retain a cheapest choice for each vector increment
$w$ and count increment $\Delta$, storing its cost $c$ and its copy
and option indices. Include the skip $(0,0,0)$ only in optional groups.
For each partition start with zero cost at $(0,0)$ and $+\infty$
elsewhere, and process the groups in the order above. Each group updates
the prefix minima by
\[
 F_{\mathrm{new}}(v,j)=\min_{(w,\Delta,c)}
      \bigl(F_{\mathrm{old}}(v-w,j-\Delta)+c\bigr)
\]
within the vector box and the current count bound, treating missing
entries as $+\infty$. Store an attaining predecessor and choice,
breaking ties by first occurrence.

At each step, prefixes with the same vector and count admit the
same continuations. Indeed, the remaining groups use disjoint copies,
and once the marked groups are processed the marked count cannot
increase. Thus the recurrence keeps a cheapest feasible prefix at
each state, and every final witness is admissible. Conversely, fix
an optimum at any reachable vector. A partition separating its
exceptional copies permits all its choices, and replacing them by
group minima preserves the vector and count without increasing cost.
Minimizing over partitions and final counts therefore gives the exact
table, and keeping an attaining partition and count recovers the witness.

There are $\Oh(h^2)$ partitions with $\Oh(h^2)$ groups each,
including the $|E|\le T$ mandatory groups. Forming the groups costs
$\Oh(h^2p b)$ in total. Each group has $O_d(V)$ distinct increments
since $\|w\|_\infty\le 2N$ and $\Delta\in\{0,1\}$. Each cost uses
$O(b+\log(p+2))$ bits. Multiplying the state count by the number of
increments and groups over all partitions gives $\Oh(h^{d+5}V^2b)$
bit operations, including witness recovery.
\end{proof}

\section{Bit precision of local LPs and lattice calls}\label{sec:localLP}
This appendix bounds the bit length of the local scalar data, which
gives \eqref{eq:precision}, and then explains how the local LPs and
lattice calls work at that precision.
Let $\beta$ be the bit length of local scalar data.
By \eqref{eq:query-range} in Section~\ref{sec:algcorrect}, the
thresholds $\Theta$ have $O(b+\log(p+2))$ bits.
Permanent differences are stored in short integer coordinates.
One scan of the departures from the chosen references gives a basis
of the difference lattice and independent columns $D$, since
$\lat A_I=\lat U_I$. In this lattice basis, the coordinates
$\operatorname{adj}(D)x$ of each difference $x$ have absolute value
at most $\Psi(U)\le d!(2N)^d$ by Proposition~\ref{f:rankledger},
so the stored columns have $O_{d,\sigma}(\log N)$ bits.
We retain the image lattice and the inverse map for decoding.

For the LP values entering budget updates, translate one column per
copy to zero and adjust the integral target accordingly. At these
targets the basic masses and original prices have denominators of
logarithmic geometric height and $\Oh(b)$-bit numerators. Their
determinants use short within-copy differences and,
for prices, possibly unit rows from the box (Lemma~\ref{lem:lp-restore}).

The updates to a budget
add original-cost affine terms, take an attaining minimum or maximum,
and multiply a previous budget by a prescribed cost-independent
scale. They do not multiply two inherited cost budgets.
The number of passes and ordinary edges on a path is polylogarithmic,
and the number of coordinate lifts is bounded. The prescribed scales
in Sections~\ref{sec:geometry}--\ref{sec:scheduler}, such as
$\gamma_{\mathrm c}$, $\xi_{\mathrm s}$, $(2-k/(2J))/\tau$ for $0\le k\le J$
and $1/T_{\mathrm{norm}}$, are fixed rational constants or ratios of
integers of size $N^{O(1)}$.
These scales and the Cramer denominators have $O(\ell)$
bits, and denominator lengths add along the sequence of updates.
By \eqref{eq:s-allowance} and Section~\ref{s:passes} a budget passes
from a descriptor allowance $B_a$ to an incoming cap $A_q$, then to
$B_{s,q}$ and $B_0$, then to the marked cap and $B_*$, and finally
to a new allowance $B_a$ in step~4(c), to a lift cap or to a
terminal cap, each of which can lead to a child root cap. Besides
the initial root budget, $\Theta$ enters through
$\Theta-d_{\mathrm{act}}$ in the marked cap. Along a path there are
$O(\ell)$ phases, $D_{\mathrm{pass}}$ passes per phase and $O(1)$
steps per pass. Each step adds $O(1)$ denominators of $O(\ell)$
bits, from Cramer's rule or the scales, so the total additional
length is $\ell^{O(1)}$. Thus local data have
\begin{equation}\label{eq:precision}
 \beta=\Oh_{d,\lambda}(b).
\end{equation}
Temporary spanners and fibres have bounded construction depth in the
working rank. A new phase uses its own product and scalar caps.
The resulting bound is the numerical invariant used for all scalar data in
Sections~\ref{sec:structure}--\ref{sec:scheduler}. The bit bound
for integer labels follows from \eqref{eq:f-box} and \eqref{eq:f-incoming}.

A local support LP has a fixed number of aggregate rows, simplex
constraints for individual copies and a fixed number of global
variables. Symmetric displacement bodies use two instances of the
product LP. The clip \eqref{eq:anchorclip} uses a simplex
of distinct doubled signed departures, with $O_d(V)$ columns by
Proposition~\ref{f:rankledger}.
Each original-cost LP of Lemma~\ref{c:profiles} uses a rational
target and has at most $r$ fractional copies in a basic optimum.
Evaluating their mean displacements in the entry spanner takes
a bounded number of rational operations per such copy. The
thresholds $\theta_{j+1}(B_*)$ and $t_s$ in \eqref{eq:c-cheap}
and \eqref{eq:c-midpoint} multiply an attaining budget or allowance
by a scale of $O(\ell)$ bits, so both have $\Oh(\beta)$ bits. Each aggregate
row and the objective evaluate fixed rational forms on integer vectors
and original costs. Within-copy minima used in reduced costs share
the price denominator. Thus each row and the objective can be cleared
separately, including any rational target, with $\Oh(\beta)$-bit
denominators and integer numerators.

A bounded scalar in $[a^-,a^+]$ is represented
by a two-option simplex with endpoints $a^-,a^+$. In particular, an aggregate
inequality uses a slack whose upper bound can be found from the row's
per-factor extrema. For the fibre \eqref{eq:c-fibre}, the box
$h\mathcal C$ adds $e$ bounded scalars of zero reduced cost,
one for each basis vector of $\mathcal C$. The only row added to the
old target equations limits the total reduced cost. As all reduced
costs are nonnegative, a slack in $[0,B_*/8+1]$ suffices, and its upper
bound is inactive at every feasible point. A support direction on the
fibre evaluates $z(x)+\xi$ in \eqref{eq:c-fibre}. To optimize
on $\mathcal K-\mathcal K$, solve this LP with opposite objectives.

With $q$ columns and $r$ aggregate rows after these reductions,
the single search of Lemma~\ref{lem:initiallp} detects infeasibility
or recovers an optimal basic solution and a supporting price for
the original data in $\Oh_r(q\beta)$ bit operations.

\begin{lemma}[Spans and barycentric spanners]\label{lem:spanner}
For an origin-symmetric rational body in ambient dimension $r$, given
by the preceding support LPs, one can compute its span and then a
$2$-barycentric spanner in that span with $O_r(1)$ support calls and
$\Oh_r(\beta)$ extra work.
\end{lemma}
\begin{proof}
Starting with an empty list of points of the body $\mathcal K$,
maximize each vector of a rational basis of the orthogonal complement
of their span. By symmetry, if all supports vanish then $\mathcal K$
lies in that span. Otherwise append a maximizer of positive support.
Each addition increases the dimension, so after at most $r$ additions
we have a basis of $\operatorname{span}\mathcal K$.

In rank zero the empty list suffices and in rank one we take a
segment endpoint. In rank $k\ge2$ use the basis coordinates and apply
Awerbuch and Kleinberg~\cite[Proposition~2.4]{ak} to the compact
spanning set $\mathcal K$ with approximation factor two. This gives
a $2$-barycentric spanner in $O(k^2\log k)$ optimization calls.
The cofactor directions are rational, and a fixed-size solve extends
each to the ambient space. All oracle outputs have $O_r(\beta)$-bit
coordinates. The determinants, cofactor directions and basis changes
therefore have $O_r(\beta)$-bit entries and cost $\Oh_r(\beta)$
in total.
\end{proof}

For horizontal packing, store the spanner of $S_e$ when $e$
becomes an anchor. For rank $k>0$ the assignment test of
Theorem~\ref{g:packing} checks that $y_q-y_e$ lies in the span
and that each spanner coordinate has absolute value at most
$2\gamma/C_{\mathrm{box}}(k)=\gamma/k$. Rank zero requires equality
of targets. These are fixed-size rational tests. Source grouping
uses the fixed spanner of the section $S_0$ in the phase span.

Rounding the scaled spanner vectors in Section~\ref{sec:g-arrays}
uses a fixed-size rational solve and integer rounding once per phase.
The resulting $v_j$ are integral combinations of working differences
and lie in $S_0\subseteq T\widehat D$, so their coordinates have
logarithmic geometric height. Thus the matrix $D_v$, its Hermite
form and the reduced coset representatives have $O_{d,\sigma}(\log N)$
bits per entry. Only the test against the original parallelotope
needs full LP precision. Listing the array after computing the
directions costs $\Oh_{d,\sigma}(W_0\beta)$ bit operations.

The endpoint test \eqref{eq:g-endpoints} uses $2r$ original-cost LP
values at the same integral offsets $\pm v_j$ for incoming records,
marked resets and terminal transfer. An endpoint outside the affine hull has value
$+\infty$, while within that hull the LP can be feasible even outside the
affine lattice. Each finite endpoint mean has a denominator of
logarithmic geometric height. The maximum in \eqref{eq:g-endpoints}
and the minimum in \eqref{eq:g-transfer} preserve \eqref{eq:precision}.

For the fibre, Lemma~\ref{f:pointorthin} needs $O_{d,\sigma}(1)$
support LPs and $\Oh_{d,\sigma}(\beta)$ extra bit operations, since
$e<R$ by Proposition~\ref{f:rankledger}. Extending a returned
functional to $\Lambda$ uses the same short normal forms for the
saturated kernel lattice. The support LPs and the supporting price
of Lemma~\ref{c:second} use the original fibre \eqref{eq:c-fibre}.

\clearpage

\section{Index of terms and notation}\label{app:index}
The terms below recur throughout the proof. Each entry gives an
informal meaning and the place of the formal definition.

\begin{description}[leftmargin=1.2em,itemsep=2pt]
\item[Group, option and copy.] In \eqref{eq:problem}, group $g$ has option set $S_g$
and prescribed sum $t_g$. Each option $s$ has
column $v_g(s)$ and cost $c_g(s)$. The expanded problem has $t_g$
copies of this set, each selecting one option. A copy $i$ is
\emph{integral} in an LP solution if one option has mass one, and
\emph{fractional} otherwise (Lemma~\ref{lem:lift}).

\item[Kernel and baseline.] The kernel is the equivalent instance of
Lemma~\ref{lem:kernel} with $p=O_d(V^2)$ options. Only surviving copies
are listed explicitly. A candidate switch is measured from the fixed
baseline in Section~\ref{sec:kernel} and from the pivot option during
the LP traversal in Section~\ref{sec:traversal}. The kernel target
\eqref{eq:kernel-target} accounts for the fixed copies.

\item[Cost-threshold query.] Given $\Theta\in\Z$, find a kernel
assignment of cost strictly less than $\Theta$ or prove none exists
(Section~\ref{sec:algcorrect}). Using the returned witnesses,
Lemma~\ref{lem:witnessopt} finds an optimum or proves infeasibility
in $\Oh_d(\min\{b,p\})$ queries.

\item[Product and LP relaxation.] A product $P$ specifies one set of
options $P_i$ per copy. Its LP has one probability simplex per copy
and linking equations with target $y$. Its minimum cost is $f_P(y)$
(Section~\ref{sec:g-bodies}). The reduced cost $\bar c_i(s)$ is the
adjusted cost $c_i(s)-\pi v_i(s)$ minus its minimum $m_i$ over $P_i$.

\item[Ordinary, exceptional and table-only copies.] An ordinary copy
uses its selected option in the LP. At an exceptional copy $i\in G$,
the LP uses a reference $b_i$ and the table records the differences
in column and cost, even if both are zero. A table-only copy $i\in E$
contributes its full column and cost to the table and has no factor
in the current LP. The algorithm knows $E$, which can only grow
within a phase. The exception set $G$ depends on the assignment and
its representation (Figure~\ref{fig:roles}, Section~\ref{s:roles}).

\item[Exact cost table.] For each reachable vector sum in the original
coordinates, the table minimizes the full costs on $E$ plus the signed
cost differences on $G$ subject to both count bounds. It stores one
attaining choice. Only marked scans and rank-zero phases need
the minimum $d_{\mathrm{act}}(y)$ at the key \eqref{eq:f-key}.
Processing the marked groups first lets a single counter enforce
both bounds.
Appendix~\ref{sec:physical} uses dynamic programming and
Section~\ref{sec:conv-tables} uses convolution.

\item[Record and slack.] A positive record $q=(y_q,A_q)$ has target
$y_q$, cost budget $A_q$ and positive LP slack $g_q=A_q-f_P(y_q)$.
Its symmetric displacement body $Q_q$ consists of vectors $u$ for
which the LP values at $y_q+u$ and $y_q-u$ average at most $A_q$.
The clipped body is $S_q=Q_q\cap T\widehat D$
(Section~\ref{sec:g-bodies}).

\item[Anchor, phase and array.] Each anchor chosen by
Theorem~\ref{g:packing} starts a phase. Its bodies $Q_0,S_0$ stay
fixed. The phase array consists of $W_P$ candidate lattice points
around its target (Section~\ref{sec:g-arrays}, Figure~\ref{fig:geometry}).
The sums of $W_P$ and $W_P^2$ over the recursion tree control the
running time (Section~\ref{sec:moments}).

\item[LARGE and SMALL.] Let $M_P(y)$ be the maximum over $j$ of the
mean LP value at $y\pm v_j$. Both incoming and marked scans call
$(y,A)$ LARGE if $M_P(y)<A$ and SMALL otherwise
(Definition~\ref{def:large}). A single scan on the final product
$P_*$ covers SMALL exits from either test and packs all positive
terminal records together
(Sections~\ref{sec:g-transfer} and~\ref{sec:g-contraction}).

\item[Source and local completion.] A source represents LARGE records
in one grid cell with the same counter (Proposition~\ref{c:sources}).
The marked scan requires the reset target to agree with the new
reference total modulo the common lattice $\Gamma$
\eqref{eq:c-congruence}. If any LARGE records survive, the algorithm
maximizes the reduced-cost budget over them. At a maximizer, local
completion finds an improvement, proposes a proper sublattice
restriction or lifts the product by one coordinate
(Section~\ref{sec:local}).

\item[Pass and marked copies.] During source processing $E$ stays
fixed (Section~\ref{s:passes}). A representation can use the new
references if at most $\lfloor h/4\rfloor$ of its exceptional copies
are marked (Definition~\ref{def:hit}, Section~\ref{sec:c-protect}).
Step~4(b) of Section~\ref{s:passes} also keeps the old references for
every active descriptor. Each failure
moves more than $h/4$ exceptional copies of the tracked assignment
into $E$, limiting the number of passes (Proposition~\ref{prop:horizon}).

\item[Scan.] One computation of records for a fixed table-only set
$E$, product and budget rule. A pass scans incoming descriptors
and then runs one marked scan per source (Section~\ref{s:passes}).
Lifts and terminal transfer have separate scans (Section~\ref{s:terminal}).

\item[Branch.] At the end of a pass every active descriptor keeps a branch
with its old references, and each proposed sublattice restriction
forms a separate branch (step~4 of Section~\ref{s:passes}). All
branches of a phase use the same set $E$ and the same pass bound. A
query rejects only if all branches reject (Section~\ref{sec:algorithm}).

\item[Record budget and caps.] In \eqref{eq:s-allowance} each scan
takes the minimum of the root cap and one further geometric cap.
An incoming descriptor uses $\pi_a y+m_P(\pi_a)+B_a$, a source
uses \eqref{eq:s-sourcecap0}, a lift uses \eqref{eq:c-sourcecap}
and terminal transfer uses $M_{P_*}(y)$ as in \eqref{eq:g-transfer}.
Only the marked scan also imposes $\Theta-d_{\mathrm{act}}(y)$.

\item[Descriptor and counter.]
A descriptor $a$ fixes a price $\pi_a$, allowance $B_a$, minimizing
references $b_i^a$ on the surviving copies and a counter $j_a$
of restrictions (Definition~\ref{c:canonical}). It is active in
a pass if it has a LARGE incoming record. Section~\ref{s:native}
bounds its counter and ensures \eqref{eq:c-ordinary} before the
incoming scan. All descriptors use the same LP product $P$.

\item[Tracked assignment and padded solution.] A tracked assignment is a
fixed integer assignment of cost below the threshold, followed with its
changing representation through the completeness proof. Its padded
solution uses $b_i$ at each exceptional copy and the selected option
at each ordinary copy, and omits $E$ (Section~\ref{sec:f-roles}).
The proof follows this padding even in scans without a table.

\item[Pivot option and version.] In the LP traversal, each copy has a
pivot option, one minimizing option at the current price from which
candidate switches are measured (Section~\ref{sec:tiles}). A version
saves the references and their cost-table dictionaries. A table
request supplies the marks and table-only set separately
(Section~\ref{sec:conv-tables}).

\item[Auxiliary coordinates, deletions and reserves.]
Short sums are equal exactly when their auxiliary labels are
(Lemma~\ref{f:chart}). An attempt to build a reserve tests the copies
it leaves unused. A failure yields a deletion that reduces the number
of short sums (Definition~\ref{def:goodbad}). A reserve is a small set of copies
whose attainable sums fill a translate of a full-lattice box
(Theorem~\ref{f:reserve}). An attainable sum uses one option per copy,
whereas the repeated sumset $hA$ allows repetitions
(Section~\ref{sec:f-additive}).
\end{description}

\newpage
\begin{remark}[Notation]\label{rem:notation}
The table lists the main symbols. We use $g$ for an input group,
$i$ for a copy, $q$ for a record and $a$ for a descriptor or index
when the context is clear. A subscripted symbol such as
$T_{\mathrm{norm}}$ is defined separately from $T$. Indices, weights,
auxiliary points and constants introduced within a statement or proof
are local to it. In the setup of
Lemma~\ref{lem:lp-ties} in Appendix~\ref{sec:initiallp}, $D$ and
$J$ are perturbation and determinant constants. Constants written $F(\cdot)$
depend only on the listed parameters and may change from one occurrence
to the next.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
$n$, $d$, $N$, $V=N^d$ & input groups, dimension, coefficient bound, volume scale\\
$M$, $L$, $b$, $p$ & input options, input length, cost precision, kernel options\\
$t_g$, $t$, $x_{gs}$ & sum prescribed for group $g$, linking target, count of option $s$\\
$S_g$, $v_g(s)$, $c_g(s)$ & option set, column and cost in group $g$\\
$t_{\mathrm{orig}}$ & kernel target after removing fixed copies \eqref{eq:kernel-target}\\
$v_i(a)$, $v_i^{\mathrm{orig}}(a)$ & working vector and original column at copy $i$ (from Section~\ref{sec:structure})\\
$h=\lceil N^\sigma\rceil$, $m_I=|hA_I|$ & short-sum scale (Section~\ref{sec:parameters}) and number of sums \eqref{eq:anchored-generators}\\
$\ell=\lceil\log_2 N\rceil$ & integer logarithmic scale\\
$R$ & strict upper bound on working and auxiliary ranks\\
$\mathcal R$, $a_{\mathcal R}$ & reserve and its centre (Theorem~\ref{f:reserve}, Section~\ref{sec:c-archive})\\
$K$, $T$, $T_{\mathrm{norm}}$, $\tau$ & exception, clipping, norm and reduced-cost scales \eqref{eq:KT}\\
$P$, $P_*$ & full phase product outside $E$ and final product outside $E_*$ (Section~\ref{s:roles})\\
$E$, $G$, $I$ & table-only set, exception set, set of copies\\
$E_*$, $A_{\mathrm{root}}(y;E)$ & final table-only set and root cap \eqref{eq:g-rootinv}\\
$G_*$, $Z$, $G^+$ & attaining exception set, copies transferred at a lift, lifted exceptions\\
$\mathcal H$ & copies marked at the source of a scan (Definition~\ref{def:hit})\\
$b_i$, $r_i^0$ & current and root references at copy $i$\\
$\pi$, $m_i$, $\bar c_i(s)$, $\bar c(x)$ & dual price, minimum adjusted cost, individual and total reduced cost\\
$f_P$, $D_P$, $\Lambda_P$ & LP value function, within-copy difference body, difference lattice\\
$j_a$, $H_a(P)$ & restriction counter and lattice used to bound it (Lemma~\ref{c:schedule})\\
$\Gamma$, $\Gamma'$ & source lattice \eqref{eq:c-midpoint} and image $\Phi\Lambda$\\
$\theta_k(B)$, $t_s$ & reduced-cost thresholds \eqref{eq:c-threshold} and source midpoint \eqref{eq:c-midpoint}\\
$q=(y_q,A_q)$, $g_q$, $B_q$ & record, LP slack, reduced-cost budget at the source\\
$\widehat B$, $B_0$, $B_*$ & maximum allowance and largest budgets before and after the reset\\
$Q_q$, $S_q$ & symmetric displacement body and its clipped version \eqref{eq:g-record}\\
$k$, $r$ & entry spanner dimension and phase rank after trimming (Sections~\ref{sec:g-prep}--\ref{sec:g-arrays})\\
$v_j$, $C_v$ & integral test directions and their symmetric convex hull \eqref{eq:g-directions}\\
$M_P(y)$ & maximum endpoint mean \eqref{eq:g-endpoints}\\
$\Theta$, $d_{\mathrm{act}}(y)$ & strict query threshold and minimum table contribution at $k(y)$\\
$\mathcal C$, $\Phi$, $D_{\mathrm{orig}}$ & full-lattice box, maps to working and original coordinates\\
$\Psi$, $W_P$, $\mathcal W$, $U$ & largest lattice determinant, phase and total array sizes, vector state bound\\
$\hat x$ & padded LP solution of a tracked assignment\\
\midrule
$q_{\mathrm{res}}$ & reserve size (Theorem~\ref{f:reserve})\\
$\beta$ & lift price (Lemma~\ref{c:second}) or local bit length (Appendix~\ref{sec:localLP})\\
$\eta_{\mathrm b}$, $C_{\mathrm{dbl}}$ & sumset reduction and doubling constants (Section~\ref{sec:f-reserves})\\
$\gamma_{\mathrm c}$ & source radius and reference corrections (Sections~\ref{sec:c-records}, \ref{sec:c-protect})\\
$J$, $\xi_{\mathrm s}$ & number of counter values and source grid parameter (Section~\ref{sec:c-canonical})\\
$M_{\mathrm{src}}$, $D_{\mathrm{pass}}$ & sources and passes (Propositions~\ref{c:sources}, \ref{prop:horizon})\\
$1+\sigma$ & moment exponent (Sections~\ref{sec:parameters} and~\ref{sec:moments})\\
$\rho$, $\kappa_{\mathrm{c}}$ & exponents in the \hyperref[par:conv-assumption]{convolution assumption} (Section~\ref{sec:intro})\\
$p_{\mathrm{act}}$ & one plus the number of options in active sets (Section~\ref{sec:f-chart})\\
$s_{\max}$, $\Sigma_{\mathrm{tw}}$ & largest group size and total kernel list length over all pieces (Section~\ref{sec:twins})\\
\bottomrule
\end{tabular}
\end{center}
For a fractional solution $x$ we use linear extensions, so $v_i(x_i)$
is the mean vector at copy $i$, and $v(x)$, $c(x)$ and $\bar c(x)$
are the aggregate vector, cost and total reduced cost.
\end{remark}

\endgroup
\end{document}